\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ph}{\mathbf{e}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathfrak{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cG}{\mathcal{G}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bI}{\mathbf{I}}

\newcommand{\APs}{\mathrm{AP}^{*}_{3}}

\newcommand{\VS}{\mathrm{VS}}
\newcommand{\LD}{\mathrm{LD}_3}
\newcommand{\LDv}{\mathrm{LD}^{v}_3}

\newcommand{\odd}{\mathrm{odd}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\begin{document}

\title[Carmichael numbers with no small witness]{Carmichael numbers with no small Miller--Rabin witness}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 4 January 2027; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25939804}{10.5281/zenodo.25939804}}


\begin{abstract}
For an odd composite $n$ let $w(n)$ be its least Miller--Rabin witness: the least positive integer $a$, not divisible
by $n$, to which $n$ is not a strong probable prime. Alford, Granville and Pomerance proved in 1994 that
$w(n)>(\log n)^{1/(3\log\log\log n)}$ for infinitely many Carmichael numbers $n$, and that a uniform conjecture on prime
triplets gives $w(n)>\alpha\log n$ infinitely often. We prove that a conjecture of Montgomery on primes in arithmetic
progressions, in the corrected form of Friedlander and Granville, implies the following: for every $c<\frac12$, every
$C>0$, every $\eps>0$ and all large $x$, every set $W$ of at most $(\log x)^{c}$ nonzero integers, each of absolute value at most
$\exp((\log x)^{C})$, leaves at least $x^{1-c-\eps}$ Carmichael numbers $n\le x$ that are strong pseudoprimes to every
base in $W$. So $w(n)>(\log n)^{c}$ for that many Carmichael numbers, a set of bases in $[1,x]$ that decides primality
up to $x$ has more than $(\log x)^{1/2-\eps}$ elements, and the least strong pseudoprime $\psi_m$ to the first $m$ prime
bases satisfies $\log\psi_m\le m^{2+o(1)}$. The same lower bound for $w(n)$ holds under the generalised Riemann
hypothesis (GRH) and a one-sided hypothesis on primes $p\equiv3\pmod 4$ in progressions to moduli that divide
$\lcm\{1,\dots,\lfloor(\log Y)^{B}\rfloor\}$, with $c<1-1/(2\theta)$ at level $\theta$, and so does the statement for sets of bases, with $x^{\theta(1-c)-\eps}$ in
place of $x^{1-c-\eps}$. Under GRH alone we prove a
level of distribution $\frac12+2\varpi$ with a power saving for moduli without large prime factors, by the argument of
Polymath with a device of Drappeau in place of Zhang's removal of small prime factors, and deduce
$w(n)>(\log n)^{c}$ infinitely often for every $c<1/250$. Unconditionally, the bound of Fan and Pollack for the maximal
order of the number of shifted primes dividing an integer gives, through the construction of Alford, Granville and
Pomerance, $w(n)>(\log n)^{0.4669/\log\log\log n}$ infinitely often, and any constant below
$\log\frac{1+\sqrt5}{2}$ under GRH. The method is the construction of Granville with Claude, in the form of earlier papers of the author, run on primes
whose Legendre symbols at the given bases are prescribed, where a criterion of Alford, Granville and Pomerance decides
the strong liars. We show that it cannot certify a range of bases beyond $(\log n)^{1/2+o(1)}$. A companion paper treats
the strong Lucas test and the Baillie--PSW test. We also compute $w(n)$ for the
$308{,}279{,}939$ Carmichael numbers below $10^{24}$; its largest value there is $37$.
\end{abstract}

\maketitle

%===========================================================================================
\section{Introduction}\label{sec:intro}

\subsection{The least witness}\label{ss:question}

Let $n>1$ be an odd integer, and write $n-1=2^{s}t$ with $t$ odd. For an integer $a$, the integer $n$ is a
\emph{strong probable prime to the base $a$} if
\begin{equation}\label{eq:spsp}
a^{t}\equiv1\pmod n\qquad\text{or}\qquad a^{2^{r}t}\equiv-1\pmod n\ \text{ for some }0\le r<s .
\end{equation}
The condition depends only on the class of $a$ modulo $n$, and an odd prime is a strong probable prime to every base
prime to it. This is the test of Miller \cite{Mil} and Rabin \cite{Rab}. For an odd composite $n$, an integer $a$ with
$n\nmid a$ is a \emph{witness} for $n$ if \eqref{eq:spsp} fails, and a \emph{strong liar} for $n$ otherwise; in the
second case $n$ is a \emph{strong pseudoprime to the base $a$}. An integer $a$ with $\gcd(a,n)>1$ and $n\nmid a$ is a
witness, since neither congruence in \eqref{eq:spsp} can then hold; so every base that shares a factor with $n$ is a
witness, and the strong liars are the classes prime to $n$ for which \eqref{eq:spsp} holds. Following Alford, Granville
and Pomerance \cite[p.~2]{AGP94}, we write $w(n)$ for the \emph{least witness} of an odd composite $n$: the least
positive integer $a$ with $n\nmid a$ that is a witness for $n$. It is at most the least prime factor of $n$.

For composite $n\ne9$ at most $\varphi(n)/4$ of the classes modulo $n$ are strong liars, by the theorem of Rabin
\cite{Rab} and Monier \cite{Mon} (as stated by Arnault \cite[Theorem~1.1, p.~869]{Arn97}); so a few random bases
expose a composite number with high probability. The number of such liars was studied by Erd\H{o}s and Pomerance
\cite{EP86}, and Pomerance \cite{Pom26} treats a related family of subgroups of the multiplicative group modulo $n$. The question is how many bases, and which, are needed for a
deterministic test. Under the extended Riemann hypothesis, Bach proved that every composite $m$ has a witness ``that is
at most $2\log^{2}m$'' \cite[pp.~372--373]{Bach}, and asymptotically $(1+o(1))\log^{2}m$ \cite[Theorem~1,
p.~364]{Bach}; this sharpens earlier results of Miller, Ankeny, Weinberger and Oesterl\'e, as \cite[(3), p.~2]{AGP94}
records. So under GRH the bases $a\le2\log^{2}x$ decide primality up to $x$.

In the other direction Alford, Granville and Pomerance \cite[pp.~3--4]{AGP94} proved the following.

\begin{quote}
``Theorem 1. There are infinitely many Carmichael numbers $n$ with least witness larger than
$(\log n)^{1/(3\log\log\log n)}$. In fact, there are at least $x^{1/(35\log\log\log x)}$ such $n$ up to $x$, once $x$ is
sufficiently large.''

``Theorem 2. Suppose that the `Uniform prime triplets conjecture' is true (that is for $k=3$). There exists a constant
$\alpha>0$ such that there are infinitely many Carmichael numbers $n$ whose least witness is larger than $\alpha\log n$.
Moreover there are at least $x^{\beta}$ such $n$ up to $x$, once $x$ is sufficiently large, for some constant
$\beta>0$.''

``Theorem 3. For all sufficiently large numbers $x$ and for any set $\mathcal W$ of at most
$(\log x)^{1/(3\log\log\log x)}$ integers, there are more than $x^{1/(35\log\log\log x)}$ Carmichael numbers $n\le x$
with no witness in the set $\mathcal W$.''

``Theorem 4. For any fixed $\delta$, $0<\delta<1$, there exists a constant $c_\delta>0$, such that for any set
$\mathcal W$ of $\le \ee^{c_\delta(\log\log x)^{(1-\delta)}}$ integers, there are more than $x^{3\delta/25}$ Carmichael
numbers $n\le x$ with no witness in the set $\mathcal W$.''
\end{quote}

They note that ``$\frac13$'' in Theorem~1 can be improved to any number smaller than $\frac{10}{17}\log2=0.4077\ldots$
\cite[p.~9]{AGP94}; that the proof of Theorem~2 gives $\alpha=1/(9A_3+4)$, where $A_3$ is the exponent of their
uniform prime-triplets conjecture \cite[p.~12]{AGP94}; that Theorem~3 implies that any set of integers that contains a
witness for every odd composite number up to $x$ ``contains more than $(\log x)^{1/(3\log\log\log x)}$ numbers''
\cite[p.~4]{AGP94}; and that some set of at most $\frac65\log x$ integers up to $x$ does contain such a witness
\cite[Proposition~3.1, p.~11]{AGP94}. They expect the maximal order of $w(n)$ to be of size $\log n\log\log n$, and
conjecture that every odd composite $n$ has a witness at most $(1/\log4+o(1))\log n\log\log n$
\cite[pp.~12--13]{AGP94}. Their Theorems~1, 3 and~4 are unconditional; Theorem~2 rests on a hypothesis on the
simultaneous primality of three linear forms. We have not found a later improvement of any of them (Section~\ref{ss:credit}).

Call a set $W$ of integers \emph{reliable for $x$} if every odd composite $n\le x$ has a witness in $W$, and let
$\psi_m$ be the least strong pseudoprime to each of the first $m$ prime bases (the least odd composite $n$ that is a
strong pseudoprime to the bases $2,3,5,\dots,p_m$, with $p_m$ the $m$th prime). Appendix~\ref{sec:bounds} lists the
bounds for $w(n)$, for reliable sets and for $\psi_m$ that we know of, with those of this paper.

\subsection{Hypotheses}\label{ss:hyp}

Throughout, \textbf{GRH} denotes the statement: for every Dirichlet character $\chi$ (the trivial character modulo $1$
included), $L(s,\chi)\ne0$ for $\re s>\frac12$. It is the hypothesis of the earlier papers \cite{MelQ,MelP,MelK} whose
results we use. With $\psi(x;q,a):=\sum_{n\le x,\ n\equiv a\ (q)}\Lambda(n)$, $\Lambda$ the von Mangoldt function, we
use a conjecture of Montgomery in the corrected form that Friedlander and Granville formulated \cite{FG}, as
Kandhil, Languasco and Moree state it \cite[Conjecture~3, p.~9]{KLM}:
\begin{quote}
Hypothesis M. ``For any $\eps>0$, $(a,q)=1$, uniformly for $1\le q<x$ we have
\[
\psi(x;q,a)-\frac{x}{\varphi(q)}\ll\sqrt{\frac xq}\,x^{\eps}."
\]
\end{quote}
Hypothesis~M implies GRH (Lemma~\ref{lem:MGRH}). We use it only as a lower bound, for moduli $q\le x^{(1+\theta)/2}$ with
a fixed $\theta<1$, in classes $a$ that need not be $1$.

For a real $y\ge1$ put $L_y:=\lcm\{1,2,\dots,\lfloor y\rfloor\}$, and write $L_y^{\odd}$ for its largest odd divisor. The
weaker hypotheses of Theorems~\ref{thm:BL} and~\ref{thm:setsBL} concern primes $p\equiv3\pmod4$ with $p\equiv1\pmod d$ for moduli $d$ that
divide $L_{(\log Y)^{B}}$.

\begin{definition}\label{def:APs}
Let $\frac12<\theta<1$ and $B>1$. We say that $\APs(\theta;B)$ holds if for every $\eps>0$ there is $Y_{\theta,B}(\eps)$
such that for every real $Y\ge Y_{\theta,B}(\eps)$, with $T:=Y^{\theta}$,
\begin{gather*}
\cD:=\{d\ \text{odd}:\ d\mid L_{(\log Y)^{B}},\ T^{1-\eps}<d\le T\}\quad\text{and}\quad\\
\cR_d:=\{p\ \text{prime}:\ \sqrt Y<p\le Y,\ p\equiv1\!\!\!\pmod d,\ p\equiv3\!\!\!\pmod4\},
\end{gather*}
we have
\[
\sum_{d\in\cD}|\cR_d|\ \ge\ Y^{-\eps}\sum_{d\in\cD}\frac Yd .
\]
We say that $\VS_3(B)$ holds if for every $c>0$ and all large $Y$,
\[
\#\{p\ \text{prime}:\ \sqrt Y<p\le Y,\ p\equiv3\!\!\!\pmod4,\ p-1\mid L_{(\log Y)^{B}}\}\ \ge\ Y^{1-1/B-c},
\]
and we write $\mathrm{U}_3$ for the statement that $\VS_3(B)$ holds for every $B>2$.
\end{definition}

$\APs(\theta;B)$ is the hypothesis $\mathrm{AP}^{*}(\theta;B)$ of \cite[Definition~1.2]{MelK} with the one extra
condition $p\equiv3\pmod4$ and the moduli restricted to odd $d$. Hypothesis~M implies it for every $\theta<1$ and
$B>\max(1,2\theta)$ (Lemma~\ref{lem:M3}). $\VS_3(B)$ is the hypothesis $\VS(B)$ of \cite[Definition~1.1]{MelK} for
primes $p\equiv3\pmod4$. Pollack's Hypothesis~U \cite[p.~3]{Pol} (quoted in \cite[Section~1.2]{MelK}) is an asymptotic for the
number of primes $p\le x$ with $p-1$ free of prime powers above $y$; the same statement for primes $p\equiv3\pmod4$
implies $\mathrm{U}_3$, by the proof of \cite[Proposition~5.2]{MelK}. We know of no proof of $\VS_3(B)$ for any $B$.

\subsection{Results}\label{ss:results}

For a nonzero integer $w$ and a prime $p\nmid 2w$ we write $(w/p)$ for the Legendre symbol. A base $w\in\Z$ is used
through its class modulo $n$, as in \eqref{eq:spsp}.

\begin{theorem}[Sets of bases]\label{thm:sets}
Assume Hypothesis~M. Let $0<c<\frac12$, $C>0$ and $\eps>0$. There is $x_0$ such that for every $x\ge x_0$ and every set
$W$ of at most $(\log x)^{c}$ nonzero integers, each of absolute value at most $\exp((\log x)^{C})$, there are at least
$x^{1-c-\eps}$ Carmichael numbers $n\le x$ such that every $w\in W$ is prime to $n$ and $n$ is a strong pseudoprime to
the base $w$. These $n$ have an even number of prime factors, all $\equiv3\pmod4$.
\end{theorem}

\begin{corollary}[The least witness]\label{cor:least}
Assume Hypothesis~M. For every $0<c<\frac12$ and $\eps>0$ and all large $x$ there are at least $x^{1-c-\eps}$ Carmichael
numbers $n\le x$ that are strong pseudoprimes, and Euler pseudoprimes, to every base $a$ with $1\le a\le(\log n)^{c}$;
in particular $w(n)>(\log n)^{c}$ for each of them.
\end{corollary}

\begin{corollary}[Reliable sets]\label{cor:reliable}
Assume Hypothesis~M. For every $0<\eps<\frac12$ and all large $x$, every set $W\subseteq[1,x]$ of integers that is
reliable for $x$ has more than $(\log x)^{1/2-\eps}$ elements.
\end{corollary}

\begin{corollary}[The least strong pseudoprime to the first $m$ prime bases]\label{cor:psi}
Assume Hypothesis~M. Then $\log\psi_m\le m^{2+o(1)}$ as $m\to\infty$.
\end{corollary}

Under GRH alone, $\log\psi_m>(p_m/2)^{1/2}$, which follows at once from Bach's bound for the least Solovay--Strassen
\cite{SoSt} witness \cite[pp.~372--373]{Bach} (Remark~\ref{rem:psilower}); Sorenson and Webster state $\psi_m\ge\exp(\sqrt{m/2})$ under the extended
Riemann hypothesis, from Bach's work \cite[p.~2]{SW}. So Hypothesis~M places $\log\log\psi_m/\log m$ between $\frac12$
and $2$. Sharper constants in the lower bound are in Remark~\ref{rem:psilower}.

The next theorem replaces Hypothesis~M by GRH and the one-sided hypotheses of Definition~\ref{def:APs}.

\begin{theorem}[Weaker hypotheses]\label{thm:BL}
Assume GRH and $\APs(\theta;B)$ for some $\frac12<\theta<1$ and $B$ with $\theta(1-1/B)>\frac12$. Let $\eps>0$. There is
$c_1>0$, depending only on $\theta$, $B$ and $\eps$, such that for all large $x$ at least $x^{\theta(1-1/B)-\eps}$
Carmichael numbers $n\le x$ are strong pseudoprimes, and Euler pseudoprimes, to every base $a$ with
$1\le a\le c_1(\log n)^{1/B}\log\log n$; in particular $w(n)>(\log n)^{1/B}$ for each of them, for large $x$. If
$\APs(\theta;B)$ holds for every $B>2\theta/(2\theta-1)$, then $w(n)>(\log n)^{c}$ for infinitely many Carmichael
numbers $n$, for every $c<1-1/(2\theta)$.
\end{theorem}

\begin{corollary}\label{cor:U3}
Assume GRH.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\VS_3(B)$ holds for some $B>2$, then the conclusion of Theorem~\ref{thm:BL} holds with $\theta(1-1/B)$
replaced by $1-1/B$.
\item If $\mathrm{U}_3$ holds, then for every $0<c<\frac12$ and $\eps>0$ and all large $x$ there are at least
$x^{1-c-\eps}$ Carmichael numbers $n\le x$ that are strong pseudoprimes to every base $a$ with $1\le a\le(\log n)^{c}$.
\end{enumerate}
\end{corollary}

The proof of Theorem~\ref{thm:sets} uses Hypothesis~M only to obtain GRH and $\APs$, so it also runs under the
hypotheses of Theorem~\ref{thm:BL}, with a smaller range for $|W|$ and a smaller count (Section~\ref{ss:setsBL}): under
GRH and $\APs(\theta;B)$, for some $\frac12<\theta<1$ and every $B>2\theta/(2\theta-1)$, the conclusion of
Theorem~\ref{thm:sets} holds for every $0<c<1-1/(2\theta)$ with $x^{\theta(1-c)-\eps}$ in place of $x^{1-c-\eps}$
(Theorem~\ref{thm:setsBL}(b)), and, for all large $x$, a set $W\subseteq[1,x]$ that is reliable for $x$ has more than
$(\log x)^{1-1/(2\theta)-\eps}$ elements (Corollary~\ref{cor:reliableBL}(ii)); under GRH and $\mathrm U_3$ the
conclusion of Theorem~\ref{thm:sets} holds as it stands (Theorem~\ref{thm:setsBL}(c)).

Under GRH alone we prove a level of distribution beyond $\frac12$ with a power saving for moduli without large prime
factors, and deduce a fixed power of $\log n$.

\begin{theorem}[GRH alone]\label{thm:GRH}
Assume GRH. For every $c<1/250$ there are infinitely many Carmichael numbers $n$ that are strong pseudoprimes, and
Euler pseudoprimes, to every base $a$ with $1\le a\le(\log n)^{c}$; in particular $w(n)>(\log n)^{c}$. Moreover, for
every such $c$ there is $\beta>\frac12$ such that for all large $x$ at least $x^{\beta}$ of these $n$ are at most $x$.
\end{theorem}

For $\xi\in\{1,\chi_4\}$, $\chi_4$ the non-principal character modulo $4$, a function $v$ and an integer $d\ge1$ put
\[
\Delta_\xi(v;x;d):=\sum_{n\equiv1\ (d)}\Lambda(n)\xi(n)v(n/x)-\frac1{\varphi(d)}\sum_{(n,d)=1}\Lambda(n)\xi(n)v(n/x).
\]

\begin{theorem}[A power saving beyond $\frac12$ for smooth moduli]\label{thm:level}
Assume GRH. Let $0<\varpi<\frac1{168}$ and $0<\sigma<(\frac13-56\varpi)/138$. There is $\delta>0$ such that for every
fixed smooth function $v$ supported in $[1,2]$ and for $\xi\in\{1,\chi_4\}$,
\[
\sum_{\substack{d\le x^{1/2+2\varpi}\\ d\ \text{odd, squarefree},\ p\mid d\Rightarrow p\le x^{\delta}}}
\bigl|\Delta_\xi(v;x;d)\bigr|\ \ll\ x^{1-\sigma},
\]
the implied constant depending on $\varpi$, $\sigma$ and $v$ only.
\end{theorem}

Theorem~\ref{thm:level} is a special case of Theorem~\ref{thm:levelfull}, which is the estimate of Polymath
\cite[Theorem~2.4(ii)]{Poly} for doubly densely divisible moduli, with a power saving in place of a saving of a power
of $\log x$, a smooth weight and the twist by $\chi_4$. At $\varpi=1/996$ it allows every $\sigma<1/498$, and it is
what gives the constant $1/250$ in Theorem~\ref{thm:GRH}. Its level $\frac12+2\varpi<\frac12+\frac1{84}$ is that of the
doubly densely divisible case; with a saving of a power of $\log x$, Polymath reach $\frac12+\frac7{300}$ for smooth
moduli \cite[Theorem~1.1]{Poly} and Stadlmann $\frac12+\frac1{40}$ \cite{Sta}, and in a preprint R.~Li claims the level
$\frac{10}{19}-\eps$ with absolute values for moduli $q_1q_2$ with divisors of convenient sizes \cite{LiR}. For the
absolute-value form beyond $\frac12$ see also Maynard \cite{May1,May3}, for smooth numbers in place of primes Pascadi
\cite{Pas25}, and for the structure of multiply densely divisible integers Sarajian and Weingartner \cite{SarWe}.

Unconditionally we improve the constant of Theorem~1 of \cite{AGP94}. Let $\omega^{*}(\Lambda)$ be the number of primes
$q$ with $q-1\mid\Lambda$.

\begin{theorem}[Unconditional]\label{thm:uncond}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $c>0$ and suppose that $\omega^{*}(\Lambda)>\exp(c\log\Lambda/\log\log\Lambda)$ for infinitely many integers
$\Lambda$. Then for every $\eps>0$ there are arbitrarily large $Y$ with the following property: for every set $W$ of at
most $(\log Y)^{(c-\eps)/\log\log\log Y}$ integers there is a Carmichael number $M\le Y$, all of whose prime factors are
$\equiv3\pmod4$, with no witness in $W$. In particular $w(M)>(\log M)^{(c-\eps)/\log\log\log M}$ for infinitely many
Carmichael numbers $M$.
\item Consequently $w(M)>(\log M)^{0.4669/\log\log\log M}$ for infinitely many Carmichael numbers $M$. Under GRH,
$w(M)>(\log M)^{(\log\phi-\eps)/\log\log\log M}$ for infinitely many Carmichael numbers $M$, for every $\eps>0$, where
$\phi=(1+\sqrt5)/2$ and $\log\phi=0.48121\ldots$.
\end{enumerate}
\end{theorem}

Part~(b) is part~(a) with the bounds of Fan and Pollack for $\omega^{*}$ \cite[Theorem~1.1, p.~3]{FP}:
$\omega^{*}(\Lambda)>\exp(0.6736\log2\cdot\log\Lambda/\log\log\Lambda)$ for infinitely many $\Lambda$, and, under GRH,
$\omega^{*}(\Lambda)>\exp((\log\phi+o(1))\log\Lambda/\log\log\Lambda)$; and $0.6736\log2=0.46690\ldots$. The unconditional
constant rests on a theorem of Harman \cite[Theorem~1.2, p.~243]{Har08} on primes in progressions to smooth moduli.

The companion paper \cite{MelB} runs the same engine for the strong Lucas test: under Hypothesis~M, and in weaker forms
under GRH with a one-sided hypothesis and under GRH alone, it gives Lucas--Carmichael numbers that are strong Lucas
pseudoprimes for every pair $(P,Q)$ with $QD$ composed of primes up to a power of $\log n$ and $(D/n)=-1$, and it says
which variants of the Baillie--PSW test the integers of both papers pass.

\subsection{What is proved, and what is not}\label{ss:notproved}

\begin{enumerate}[label=(\arabic*)]
\item Every theorem other than Theorem~\ref{thm:uncond} assumes GRH or Hypothesis~M, and says so; Hypothesis~M is a
conjecture, and so are $\APs$, $\VS_3$ and $\mathrm{U}_3$. Theorem~\ref{thm:GRH} needs no hypothesis beyond GRH,
which gives both the level of distribution of Theorem~\ref{thm:level} and the character bounds of the engine.
Theorem~\ref{thm:uncond}(a) assumes only a lower bound for $\omega^{*}$, which \cite{FP} proves, so
the first statement of Theorem~\ref{thm:uncond}(b) is unconditional.
\item The lower bounds for $w(n)$ are of the form $(\log n)^{c}$ with $c<\frac12$, far below the upper bound
$2\log^{2}n$ under GRH and below the $\alpha\log n$ of \cite[Theorem~2]{AGP94}. Those are hypotheses of another kind:
\cite[Theorem~2]{AGP94} assumes that three linear forms are simultaneously prime at a small argument, and our
hypotheses concern primes in arithmetic progressions. Neither is known to imply the other. The exponent $\frac12$ is a
limit of the method: no run of the construction certifies, through the criterion of Alford, Granville and Pomerance
(Lemma~\ref{lem:agp}) on a box of Legendre symbols, a range of liars beyond $(\log n)^{1/2+o(1)}$, whatever hypothesis
supplies the primes (Proposition~\ref{prop:ceiling}). This bounds the range that the construction certifies, not $w(n)$
of the integers it produces, which under GRH only satisfy $w(n)\le(\log n)^{1+o(1)}$ (Proposition~\ref{prop:nonres}).
Single integers go beyond the exponent $\frac12$, though they say nothing about an exponent as $n\to\infty$: by their
published sizes, the Carmichael number of Boltnev \cite{Bol} (as its zbMATH summary describes it), a strong pseudoprime to
every base below $2{,}371$ with $3{,}055$ digits, has $w(n)>(\log n)^{0.877}$, and that of Grantham, Shallue and Webster
\cite{GSW} (a preprint), an Euler pseudoprime to every base up to $1{,}172{,}819$ with $160{,}558{,}499$ digits, has no
Euler witness up to $(\log n)^{0.708}$.
The count $x^{1-c-\eps}$ is the most that one run of the construction gives (Proposition~\ref{prop:count}).
\item The proofs use the engine of \cite{MelK} (the construction of Granville with Claude \cite{GC} with the number of
prime factors prescribed and a Cauchy bound) and the setting of \cite{MelQ}, whose lemmas we quote in
Section~\ref{sec:quoted} and use as stated. Those papers are preprints and are not refereed. The new pieces are
Lemma~\ref{lem:boxmean} (character means over a box of Legendre symbols, under GRH), the Fourier step with a group of
characters that are constant on the box (Proposition~\ref{prop:fourierbox}), the engine on the box
(Proposition~\ref{prop:ctrlbox}), the supplies of Section~\ref{sec:supply}, and Theorem~\ref{thm:levelfull}.
\item Theorem~\ref{thm:levelfull} is proved by listing the changes to the proof of \cite[Theorem~2.4(ii)]{Poly}: the
log-power losses of that proof are located and removed, the Siegel--Walfisz and Bombieri--Vinogradov inputs are replaced by
their forms under GRH, and Zhang's removal of the small prime factors of the moduli, which GRH does not help and which is
empty for moduli without large prime factors, is replaced by an evaluation of the terms it treats, by a device of
Drappeau \cite[Sections~5.4--5.6]{Dra}. The exponential-sum estimates of \cite[Sections~4 and~5]{Poly} are used as
stated. We checked that the rest of the proof does not use that the moduli are free of small prime factors by reading
\cite[Sections~2, 3 and~5]{Poly} in full; Sections~4, 6, 7 and~8 there were used as stated and not read line by line
(parts of Section~7 were read; Section~8, the Type~I$^{(4)}$ estimates, is not needed on the route used here).
\item Theorem~\ref{thm:uncond}(b) rests on Theorem~1.1 of Fan and Pollack \cite{FP}, now published, and, through it, on \cite[Theorem~1.2]{Har08}, whose statement we read and checked against the use
that \cite{FP} make of it, but whose proof we have not read; in their removal of the moduli divisible by an exceptional
conductor, \cite[pp.~8--9]{FP} also use Harman's argument \cite[pp.~647--648]{Har05}, a lemma of Landau and Page and a
zero-density estimate of Montgomery, as they cite them. Part~(a) uses \cite{FP} only through its statement on
$\omega^{*}$. Without \cite{Har08}, the levels below $\frac5{12}$ that \cite[Theorem~2.1]{AGP} gives would, in the
argument of \cite{FP}, give about $0.4345$ in place of $0.4669$; we have not written that argument out, and we do not
claim it.
\item Theorem~\ref{thm:GRH}'s count exceeds $x^{1/2}$. Harman wrote that with the Alford--Granville--Pomerance
construction ``we have no methods that will give $\beta>1/2$, even if we assume the Generalised Riemann Hypothesis''
\cite[pp.~641--642]{Har05}, for the exponent $\beta$ of the number of Carmichael numbers up to $x$; he adds that
\cite[Theorem~4]{AGP} gives the conjectured exponent, ``assuming a very strong hypothesis on primes in arithmetic
progressions'' \cite[p.~642]{Har05}. Our count passes
$\frac12$ only through the level $\frac12+2\varpi>\frac12$ of Theorem~\ref{thm:level}, an average over the moduli; for
each run it is at most $x^{\theta+o(1)}$ at level $\theta$ (Section~\ref{ss:countcontext}). Counts of Carmichael numbers
above $x^{1/2}$ under GRH are known: \cite[Theorem~1.3(iii)]{MelQ} gives $x^{0.7039-\eps}$ and $x^{0.7156-\eps}$, by the
engine of \cite{GC} and the theorems of Baker and Harman \cite{BH} and of Lichtman \cite{Lic} on shifted primes without large
prime factors. What Theorem~\ref{thm:GRH} adds is a count of Carmichael numbers with $w(n)>(\log n)^{c}$.
\item The constant $1/250$ is small, and it is limited by the bookkeeping of the Type~I estimate of \cite{Poly}
(Section~\ref{ss:eps}), not by the method of Sections~\ref{sec:box}--\ref{sec:weaker}.
\item The following statements have proofs in Lean~4 (version~4.33.1, with Mathlib) that use only the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}: Lemma~\ref{lem:agp} for bases prime to $n$, the last
statement of Lemma~\ref{lem:divbox}, and the formula for $w(n)$ in Proposition~\ref{prop:nonres}. Sessions that had not written them checked that they say what the text says. The engine is formalised in
Lean on the Prove2Me platform \cite{P2M}, with GRH and the supply of primes, or $\APs$, as hypotheses: Proposition~\ref{prop:engine},
the form of Theorem~\ref{thm:setsBL}(a) with the supply as its hypothesis, both statements of Theorem~\ref{thm:BL} and
Theorem~\ref{thm:setsBL}(a), with Lemmas~\ref{lem:agp} and~\ref{lem:euler}, the last statement of Lemma~\ref{lem:divbox},
Lemma~\ref{lem:boxcorr}, Propositions~\ref{prop:fourierbox} and~\ref{prop:ctrlbox}, Lemma~\ref{lem:D3} and the formula of
Proposition~\ref{prop:nonres} among the steps, and results of \cite{MelQ,MelK} formalised earlier as its references. Related
formalisations, which we know from descriptions of their sources and have not compiled: the bound of Rabin and Monier in
Lean \cite{HZmr}; a Lean proof that for every bound $B$ there are arbitrarily large Carmichael numbers that are strong
pseudoprimes to every base up to $B$ \cite{PPL}; Bach's bound in Lean \cite{AmR}; Korselt's criterion \cite{DMfp}; the
Isabelle/HOL entry of St\"uwe and Eberl on probabilistic prime tests \cite{AFP19}; and Hurd's HOL4 verification of the
Miller--Rabin test \cite{Hur03}. Each of the repositories \cite{PPL} and \cite{AmR} has a part that relies on an
unrefereed claimed proof of GRH; we would cite their results that depend on GRH only in the forms that take GRH as a
hypothesis. The repository of formal statements \cite{FC}, whose definition of a witness is used in the Lean form of
Lemma~\ref{lem:agp} (Section~\ref{sec:liars}), states the maximal order of $w(n)$ as an open problem. The algebraic lemmas on the Baillie--PSW test that are formalised
are listed in \cite{MelB}. The other results of this paper, Theorem~\ref{thm:levelfull} among them, are not formalised.
\end{enumerate}

\subsection{Credit, and what is new}\label{ss:credit}

The criterion that decides the strong liars of a Carmichael number whose prime factors are all $\equiv3\pmod4$
(Lemma~\ref{lem:agp}) is Corollary~1.2 of Alford, Granville and Pomerance \cite[p.~5]{AGP94}, and so is the idea of
making the Legendre symbols of the bases constant on the prime factors: by pigeonholing the vector of symbols
\cite[Corollary~1.4, p.~6]{AGP94}, or by a congruence that fixes them, as in their proof of Theorem~2
\cite[p.~12]{AGP94}. Composite numbers, Carmichael numbers among them, that are strong pseudoprimes to several chosen
bases were built by Arnault \cite{Arn95a,Arn95b} and Jaeschke \cite{Jae93} (as cited in \cite[p.~869]{Arn97}; not seen), and
recently by Boltnev \cite{Bol}, whose Carmichael number of $3{,}055$ digits is a strong pseudoprime to every base below
$2{,}371$ (we know this paper from its zbMATH summary only).
The construction of the Carmichael numbers is that of Granville with Claude \cite[Section~2]{GC}, who
rework the formal proof of Kohlmeyer, Kruer, Howe and Huffman \cite{KKHH} and use ideas of Larsen \cite{Lar23}: products
of random subsets of a set of primes, the characters biased on the set counted under GRH and removed by correction
primes. We use it in the form of \cite{MelQ} (the setting with an admissible set of classes, and the bound for the
number of exceptional characters) and of \cite{MelK} (a prescribed number of prime factors, after \cite{MelP}, and a
Cauchy bound in the variable that counts them, with an exceptional threshold that is a negative power of the scale).
The supply of primes $dh+1$ with one multiplier $h$ is the construction of Alford, Granville and Pomerance \cite{AGP}.
Hypothesis~M is Montgomery's conjecture in the form of Friedlander and Granville \cite{FG}, as stated in \cite{KLM};
Hypothesis~U is Pollack's \cite{Pol}. The upper bound under GRH and the subgroup theorem behind it are Bach's \cite{Bach},
after Ankeny, Montgomery and, for number fields, Lagarias, Montgomery and Odlyzko, as \cite[pp.~355, 358]{Bach} describes.

Theorem~\ref{thm:uncond} transfers to witnesses a result on Prachar's problem, the maximal order of $\omega^{*}$
\cite{Pra}: Adleman, Pomerance and Rumely proved that for every $x>10$ some squarefree $\Lambda<x^{2}$ has
$\omega^{*}(\Lambda)>\exp(c_7\log x/\log\log x)$ \cite[Proposition~10, p.~201]{APR}, so that
$\omega^{*}(\Lambda)>\exp(c\log\Lambda/\log\log\Lambda)$ for some $c>0$ and infinitely many $\Lambda$, and conjectured the constant $\log2$ for primorials
\cite[Remark~6.2, p.~202]{APR}; the constants $0.6736\log2$ and $\log\phi$ are Fan and Pollack's \cite[Theorem~1.1]{FP},
and the level $0.4736$ behind the first is Harman's \cite[Theorem~1.2]{Har08}; in their removal of the moduli
divisible by an exceptional conductor, Fan and Pollack also use Harman's argument \cite[pp.~647--648]{Har05}, a lemma of
Landau and Page and a zero-density estimate of Montgomery \cite[pp.~8--9]{FP}. The transfer takes the primes $q$ with
$q-1\mid\Lambda$ in place of the primes with which the construction of \cite{AGP94} starts, and uses the statements of
\cite[Section~1]{AGP94} without change; the improvement over $\frac13$ and $\frac{10}{17}\log2$ comes entirely from
\cite{FP}.

In Theorem~\ref{thm:levelfull}, the estimate and its proof are Polymath's \cite{Poly}, after Zhang \cite{Zha}; the
Bombieri--Vinogradov and Barban--Davenport--Halberstam inputs are \cite[Theorem~0]{BFI}; the bound for $1/L(s,\chi)$ under
GRH is \cite[p.~116]{IK}. The device that replaces Zhang's removal of small prime factors is Drappeau's
\cite[Sections~5.4--5.6, pp.~28--32]{Dra}: keep the pairs of moduli with a small common factor $q_0>1$, bound those with
a large $q_0$ trivially, and bound the difference of the main terms of the former with the large sieve. Drappeau names the same two
obstructions to a power saving, the Siegel--Walfisz theorem and the preliminary sieve by small primes \cite[pp.~3, 6]{Dra},
and the principle that GRH, with that sieve removed, gives a power saving in the dispersion method is his. He used it, under GRH, to
obtain a power saving in the dispersion method for the Titchmarsh divisor problem, and his Theorem~6.2 \cite[p.~32]{Dra}
is a level beyond $\frac12$ with a power saving for primes in one residue class, summed over all moduli without absolute
values. What is new in Theorem~\ref{thm:levelfull}, as far as we have found, is its use inside the Type~I and Type~II estimates of \cite{Poly}
over densely divisible moduli, with absolute values, where the Weil bound already allows every $q_0$ in the terms with
non-zero frequency, so that only the zero-frequency terms need it; and the explicit exponents. The twist by $\chi_4$ is
not new in kind: for odd $d$ it is a statement about progressions modulo $4d$; and Bombieri--Vinogradov theorems with an
exponential or a nilsequence twist are known with a saving of a power of $\log x$, at level $\frac13$ with absolute values for a fixed twist
and at level $\frac12$ with a well-factorable weight and a fixed residue class \cite[Theorems~1.4 and~1.6]{ST21}, the
latter for an exponential twist by Matom\"aki \cite{Mat09}, as \cite[p.~6]{ST21} records; what we have not found is the
twisted estimate with a power saving beyond $\frac12$.

We have not found in the literature a lower bound of the form $w(n)>(\log n)^{c}$, for a fixed $c>0$ and infinitely many
$n$, under any hypothesis on primes in arithmetic progressions, nor under GRH alone; nor a lower bound of the form
$(\log x)^{c}$ for the size of a reliable set; nor an improvement of the constants $\frac13$ and $\frac{10}{17}\log2$ of
\cite[Theorem~1]{AGP94}; nor a form of the estimates of Zhang, Polymath or Stadlmann \cite{Sta} with a power saving
under GRH. The nearest item we found to the last of these is a preprint of Pouly \cite{Pou}, which the
preprint server labels as primarily generated by AI and which has not been refereed: a power saving for convolutions over
densely divisible moduli at a level $\frac12+h$ with $h\le0.00022$, after the characters of small conductor are subtracted; we have
not checked it, and it does not give Theorem~\ref{thm:level}. For the $k$-fold divisor functions, Nguyen \cite{Ngu} obtains by
Zhang's method a power saving beyond $x^{1/2}$ for moduli with few very small prime factors (a condition that excludes the
moduli of Theorem~\ref{thm:level}), and under the generalised Lindel\"of hypothesis a saving uniform in $k$; this concerns
$\tau_k$, not primes. The search behind this paragraph was limited and was made
between 31 December 2026 and 3 January 2027: the works listed as citing \cite{AGP94} by OpenAlex (thirty in one pass and
thirty-one in another), by Semantic Scholar (thirty-five) and by zbMATH Open (thirteen, read through their reviews, summaries and keywords), the newest being \cite{LEL24}; the works that OpenAlex lists as citing \cite{FP} (five), \cite{Poly} (one hundred and sixty-three),
\cite{Sta} (twenty-nine) and \cite{Dra} (ninety-nine), with the abstracts of the recent ones; generic searches of arXiv, of
the Hexagon and Zenodo preprint servers and of the web; and the repository of formal statements \cite{FC}, in which the
maximal order of $w(n)$ is listed as an open problem. We did not search MathSciNet or Google Scholar or read the full texts
of the citing works; a result stated inside a proof on another subject would not have been found. The transfer in
Theorem~\ref{thm:uncond} is short once \cite{FP} is known, and we would not be surprised to learn that it has been
observed.

\subsection{Plan, and notation}\label{ss:plan}

Section~\ref{sec:liars} treats strong and Euler liars of Carmichael numbers whose prime factors are $\equiv3\pmod4$.
Section~\ref{sec:quoted} states what we use from \cite{MelQ,MelK}. Section~\ref{sec:box} runs the engine on a box of
Legendre symbols. Section~\ref{sec:supply} gives the supplies, Section~\ref{sec:sets} proves Theorem~\ref{thm:sets} and
its corollaries, and Section~\ref{sec:weaker} Theorem~\ref{thm:BL}, Corollary~\ref{cor:U3}, a form of
Theorem~\ref{thm:BL} under a level of distribution with a power saving, and Theorem~\ref{thm:setsBL} and
Corollary~\ref{cor:reliableBL}, the forms of Theorem~\ref{thm:sets} and its corollaries under the hypotheses of
Theorem~\ref{thm:BL}. Section~\ref{sec:grh} proves Theorems~\ref{thm:level} and~\ref{thm:GRH},
and Section~\ref{sec:uncond} Theorem~\ref{thm:uncond}. Section~\ref{sec:limits} explains where
the arguments stop. Section~\ref{sec:checks} lists the numerical checks and gives the least witness of every Carmichael number below $2^{64}$ and below $10^{24}$, and Appendix~\ref{sec:bounds} is a table of known bounds.

The letters $p$, $q$, $r$, $\ell$, $b$ denote primes unless said otherwise. $P^{+}(n)$ and $P^{-}(n)$ are the largest and
least prime factors of $n$, $\omega(n)$ the number of its distinct prime factors, $\tau(n)$ the number of its divisors,
$\varphi$ Euler's function, and $\log$ the natural logarithm. For a real $t$, $\ph(t):=\exp(2\pi it)$. For a polynomial $G$,
$[w^{R}]G$ is its coefficient of $w^{R}$. $J(a\mid m)$ is the Jacobi symbol; for a prime $p$ we write $(a/p)$. A
Dirichlet character $\chi$ modulo $q$ is extended by $0$ to the integers not prime to $q$; every character $\vartheta$
of $(\Z/L\Z)^{\times}$ is induced by exactly one primitive character $\chi_\vartheta$, whose conductor divides $L$, the
map $\vartheta\mapsto\chi_\vartheta$ is injective, and $\vartheta(r)=\chi_\vartheta(r)$ for every $r$ prime to $L$.
$\chi_4$ is the non-principal character modulo $4$, and for an integer $a\ne0$ we write $a'$ for the odd part of $|a|$.
Probabilities and expectations are over finite sets. In Sections~\ref{sec:quoted}--\ref{sec:weaker},
$\theta$ is either the phase variable of the Fourier analysis or the level of a hypothesis; the context says which. An
Euler liar for an odd composite $n$ is an integer $a$ prime to $n$ with $a^{(n-1)/2}\equiv J(a\mid n)\pmod n$; $n$ is then an
Euler pseudoprime to the base $a$.

%===========================================================================================
\section{Strong liars of Carmichael numbers with prime factors \texorpdfstring{$\equiv3\pmod4$}{3 mod 4}}\label{sec:liars}

\begin{lemma}[Alford, Granville and Pomerance {\cite[Corollary~1.2, p.~5]{AGP94}}]\label{lem:agp}
Let $n>1$ be a squarefree integer such that every prime factor $p$ of $n$ satisfies $p\equiv3\pmod4$ and
$p-1\mid n-1$, and let $a$ be an integer prime to $n$. Then $n$ is a strong probable prime to the base $a$ if and only if
$(a/p)$ takes the same value at every prime $p\mid n$.
\end{lemma}

In \cite{AGP94} the statement is: ``Suppose that $n$ is a Carmichael number, and that every prime factor of $n$ is
$\equiv 3\bmod 4$. Then $a$ is not a witness for $n$ if and only if the quadratic residue symbol $(a/p)$ takes the same
value for each prime divisor $p$ of $n$. In particular, the least witness for $n$ is prime.'' We give the short proof,
since we use the lemma at integers that need not be Carmichael numbers (for $n$ prime both sides hold).

\begin{proof}
Write $n-1=2^{s}t$ with $t$ odd; $s\ge1$, as $n$ is odd. For $p\mid n$ we have $p-1=2m_p$ with $m_p$ odd, and
$m_p\mid n-1$, so $m_p\mid t$ and $t/m_p$ is odd. By Euler's criterion $a^{m_p}\equiv(a/p)\pmod p$, so
$a^{t}=(a^{m_p})^{t/m_p}\equiv(a/p)\pmod p$, and $a^{2t}\equiv1\pmod p$. As $n$ is squarefree, $a^{t}\equiv1\pmod n$ if and
only if $(a/p)=1$ for every $p\mid n$, $a^{t}\equiv-1\pmod n$ if and only if $(a/p)=-1$ for every $p\mid n$, and
$a^{2^{r}t}\equiv1\not\equiv-1\pmod n$ for $1\le r<s$. So \eqref{eq:spsp} holds if and only if $(a/p)$ is constant on the
prime factors of $n$.
\end{proof}

The proof uses only Korselt's condition $p-1\mid n-1$ \cite{Kor}, squarefreeness and $p\equiv3\pmod4$. For bases prime to
$n$, Lemma~\ref{lem:agp} has a proof in Lean~4 with Mathlib, in the form: for a natural number $n>1$ that is squarefree,
with $p-1\mid n-1$ and $p\equiv3\pmod4$ for every prime $p\mid n$, and a natural number $a$ prime to $n$, the
condition~\eqref{eq:spsp} holds if and only if $J(a\mid p)=J(a\mid q)$ for all primes $p,q\mid n$; \eqref{eq:spsp} is
there the condition of the definition of a witness in the formal-conjectures repository \cite{FC}, whose equivalence with the
negation of being a witness for $n$, for bases prime to $n$, was also proved in Lean.

\begin{lemma}\label{lem:euler}
Every strong liar of an odd composite $n$ is an Euler liar of $n$. So the least Euler witness of $n$ (the least positive
$a$ with $n\nmid a$ that is not an Euler liar) is at least $w(n)$.
\end{lemma}

This is well known; we include a proof.

\begin{proof}
Let $n-1=2^{s}t$ with $t$ odd, and let $a$ be a strong liar; then $\gcd(a,n)=1$. If $a^{t}\equiv1\pmod n$, then
$J(a\mid n)=J(a\mid n)^{t}=J(a^{t}\mid n)=1$ and $a^{(n-1)/2}=(a^{t})^{2^{s-1}}\equiv1$. Otherwise $a^{2^{r}t}\equiv-1\pmod
n$ for some $0\le r<s$. Write $n=\prod p$ (with multiplicity) and $p-1=2^{s_p}t_p$ with $t_p$ odd. The order of $a$
modulo $p$ divides $2^{r+1}t$ but not $2^{r}t$, so it is $2^{r+1}$ times an odd divisor of $t$; as it divides $p-1$, we
have $r+1\le s_p$, and $a^{(p-1)/2}\equiv1\pmod p$ if and only if $r+1\le s_p-1$. So $(a/p)=-1$ if $s_p=r+1$ and $(a/p)=1$ if
$s_p>r+1$. Let $k$ be the number of prime factors of $n$, with multiplicity, with $s_p=r+1$; then $J(a\mid n)=(-1)^{k}$.
Modulo $2^{r+2}$ these factors are $\equiv1+2^{r+1}$ and the others $\equiv1$, so $n\equiv1+k2^{r+1}\pmod{2^{r+2}}$. If
$r=s-1$, then $v_2(n-1)=r+1$, so $k$ is odd, and $J(a\mid n)=-1\equiv a^{2^{s-1}t}=a^{(n-1)/2}$. If $r<s-1$, then
$2^{r+2}\mid n-1$, so $k$ is even, and $J(a\mid n)=1\equiv(a^{2^{r}t})^{2^{s-1-r}}=a^{(n-1)/2}$.
\end{proof}

\begin{proposition}[Euler liars]\label{prop:euler}
Let $n$ be a Carmichael number all of whose prime factors are $\equiv3\pmod4$, let $R:=\omega(n)$, and let $a$ be prime
to $n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $R$ is odd, then $a$ is an Euler liar if and only if it is a strong liar, if and only if $(a/p)$ is constant on
the prime factors $p$ of $n$.
\item If $R$ is even, then $a^{(n-1)/2}\equiv1\pmod n$, so the Euler liars are exactly the $a$ with $J(a\mid n)=1$, a
subgroup of index $2$ of $(\Z/n\Z)^{\times}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Carmichael numbers are squarefree, so $n\equiv3^{R}\pmod4$; write $n-1=2^{s}t$ with $t$ odd, and $p-1=2m_p$ with $m_p$
odd, $m_p\mid t$, as in the proof of Lemma~\ref{lem:agp}. (i) If $R$ is odd, then $n\equiv3\pmod4$, $s=1$, $(n-1)/2=t$ and
$a^{t}\equiv(a/p)\pmod p$ for every $p\mid n$. So $a^{(n-1)/2}\equiv J(a\mid n)=\prod_{p'\mid n}(a/p')\pmod n$ if and only if
$(a/p)=\prod_{p'}(a/p')$ for every $p\mid n$. If the $(a/p)$ all equal one sign $\eps$, the product is $\eps^{R}=\eps$; if
not, the product is one sign, which differs from some $(a/p)$. With Lemma~\ref{lem:agp} this proves (i). (ii) If $R$ is
even, then $s\ge2$, so $p-1=2m_p\mid2t\mid2^{s-1}t=(n-1)/2$ and $a^{(n-1)/2}\equiv1\pmod p$ for every $p\mid n$. As $n$ is
squarefree and not $1$, $J(\cdot\mid n)$ is a non-trivial character of $(\Z/n\Z)^{\times}$.
\end{proof}

So the least Euler witness of such an $n$ with $R$ even is $\min(P^{-}(n),\ \min\{a\ge1:J(a\mid n)=-1\})$.
Proposition~\ref{prop:euler} is not new in substance; we record it because the integers of Theorem~\ref{thm:sets} have $R$
even, and then the bases of $W$ are liars for both tests while the Euler witnesses are governed by $J(\cdot\mid n)$.

The congruence device of \cite[p.~12]{AGP94} gives a box of primes on which the Legendre symbols of all small bases are
fixed. No proof in this paper uses it (Sections~\ref{sec:sets} and~\ref{sec:limits} compare it with the box of
Section~\ref{sec:box}); its form for the Lucas test is used in the companion paper \cite{MelB}.

\begin{lemma}[A divisibility box]\label{lem:divbox}
Let $B_0\ge2$, and let $p$ be a prime with $p\equiv7\pmod8$ and $p\equiv1\pmod b$ for every prime $3\le b\le B_0$. Then
$(a/p)=\chi_4(a')$ for every positive integer $a$ composed of primes at most $B_0$, in particular for $1\le a\le B_0$. So
$(a/p)=(a/p^{*})$ for any two such primes $p$, $p^{*}$ and $1\le a\le B_0$.
\end{lemma}

\begin{proof}
$(2/p)=1$ as $p\equiv7\pmod8$. For an odd prime $b\le B_0$, $(p-1)/2$ is odd, so quadratic reciprocity gives
$(b/p)=(-1)^{(b-1)/2}(p/b)=\chi_4(b)(1/b)=\chi_4(b)$. By multiplicativity $(a/p)=\chi_4(a')$.
\end{proof}

The last statement of Lemma~\ref{lem:divbox} has a proof in Lean~4 with Mathlib, with the same three axioms.

\begin{lemma}\label{lem:MGRH}
Hypothesis~M implies GRH.
\end{lemma}

\begin{proof}
Let $q\ge1$ and let $\chi$ be a non-principal character modulo $q$. As $\sum_{a\bmod q}\chi(a)=0$,
\[
\psi(x,\chi):=\sum_{n\le x}\Lambda(n)\chi(n)=\sum_{\substack{a\bmod q\\(a,q)=1}}\chi(a)\Bigl(\psi(x;q,a)-\frac{x}{\varphi(q)}\Bigr),
\]
and Hypothesis~M, for this fixed $q$ and $x>q$, gives $\psi(x,\chi)\ll_{q,\eps}x^{1/2+\eps}$ for every $\eps>0$. So
$-L'(s,\chi)/L(s,\chi)=s\int_1^{\infty}\psi(x,\chi)x^{-s-1}\,dx$ is holomorphic on $\re s>\frac12$, and $L(s,\chi)$ has no
zero there. With $q=1$, Hypothesis~M gives $\psi(x)-x\ll x^{1/2+\eps}$, so
$-\zeta'(s)/\zeta(s)-s/(s-1)=s\int_1^{\infty}(\psi(x)-x)x^{-s-1}\,dx$ is holomorphic on $\re s>\frac12$, and $\zeta$ has no
zero there. For a principal character $\chi_0$ modulo $q$, $L(s,\chi_0)=\zeta(s)\prod_{p\mid q}(1-p^{-s})$, and the
factors $1-p^{-s}$ have no zero on $\re s>0$.
\end{proof}

%===========================================================================================
\section{Results used from earlier papers}\label{sec:quoted}

We quote the statements we use from \cite{MelK}, with its numbering; the first lemmas and the setting are results of
\cite{MelQ} and \cite{MelP}, as \cite[Section~2]{MelK} records. Their proofs are not repeated.

\begin{lemma}[{\cite[Lemma~2.1]{MelK}}]\label{lem:grh}
There are two fixed smooth functions $u_0,u_1:(0,\infty)\to[0,1]$ with $u_0=1$ on $[\frac13,1]$,
$\operatorname{supp}u_0\subset[\frac14,2]$, $u_1=1$ on $[0.6,0.9]$, $\operatorname{supp}u_1\subset[0.55,0.95]$, an absolute
constant $C_1\ge1$ and an absolute $Y_0\ge\ee^{4}$ such that, under GRH, for all $Y\ge Y_0$, all integers $q\ge1$, every
non-principal Dirichlet character $\xi$ modulo $q$ and $i\in\{0,1\}$,
\begin{equation}\label{eq:G1}
\Bigl|\sum_pu_i(p/Y)(\log p)\,\xi(p)\Bigr|\le C_1\sqrt Y(\log Y)^{2}\log(3q),
\end{equation}
\begin{equation}\label{eq:G2}
\sum_pu_1(p/Y)\log p\ \ge\ 0.3\,Y-C_1\sqrt Y(\log Y)^{2},\qquad\sum_pu_0(p/Y)\log p\ \le\ 2Y.
\end{equation}
\end{lemma}

\subsection{The setting}\label{ss:setting}
This is \cite[Section~2.1]{MelK}, after \cite[Section~4.1]{MelQ}. Let $X\ge X_0$, where $X_0$ is a sufficiently large
absolute constant (at least the $Y_0$ of Lemma~\ref{lem:grh}). Let $k_0\ge1$ be an integer and $\cA$ a non-empty subset
of $(\Z/k_0\Z)^{\times}$; a prime $p$ is \emph{admissible} if $p\nmid k_0$ and $p\bmod k_0\in\cA$. Let $\cP$ be a set of
$N$ admissible primes in $(\sqrt X,X]$, and $\cQ$ the set of \emph{all} admissible primes in $(0.55X,0.95X)$. Let $D\ge X$
and $0<\eta\le\frac13$, and put
\[
E=\sqrt X(\log X)^{2}\log(3Dk_0),\qquad K=\frac{15X}{\eta^{2}N\log X}.
\]
We assume
\begin{equation}\label{eq:hyp}
10^{4}\,C_1\,\varphi(k_0)\,E\ \le\ \eta^{2}N .
\end{equation}
Let $\cX$ be the set of primitive Dirichlet characters $\chi$ of conductor at most $D$ with
$|\sum_{p\in\cP}\chi(p)|\ge\eta N$ (the \emph{exceptional} characters); it contains the trivial character. Put
$w_1(q):=u_1(q/X)\log q$ and $W:=\sum_{q\in\cQ}w_1(q)$.

\begin{lemma}[Few exceptional characters; {\cite[Lemma~2.2]{MelK}, \cite[Lemma~4.1]{MelQ}}]\label{lem:few}
Assume GRH and \eqref{eq:hyp}. Then $|\cX|\le K$.
\end{lemma}

Its proof \cite[proof of Lemma~4.1]{MelQ} uses of $\cP$ only that it is a set of $N$ primes in $(\sqrt X,X]$, and of
\eqref{eq:hyp} only the consequence $12C_1E/\log X\le\eta^{2}N/2$; it does not use that the primes of $\cP$ are
admissible. So Lemma~\ref{lem:few} with $k_0=1$ holds for every set $\cP$ of $N$ primes in $(\sqrt X,X]$ with
$10^{4}C_1\sqrt X(\log X)^{2}\log(3D)\le\eta^{2}N$.

\begin{lemma}[{\cite[Lemmas~2.3 and~2.4]{MelK}}]\label{lem:binommean}
\textup{(i)} For all integers $1\le m<n$, with $\rho:=m/n$, $\binom nm\rho^{m}(1-\rho)^{n-m}\ge3/(20\sqrt m)$; and for every
integer $k\ge0$, $\binom{k}{\lfloor k/2\rfloor}\ge2^{k}/(k+1)$. \textup{(ii)} Let $N\ge1$, $0<\rho\le\frac12$ and
$z_1,\dots,z_N\in\mathbb C$ with $|z_i|\le1$. Then
$\int_0^1\prod_{i=1}^{N}|1-\rho+\rho z_i\,\ph(\theta)|\,d\theta\le(\pi/(8\rho(1-\rho)N))^{1/2}$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~2.6]{MelK}}]\label{lem:Qmean}
Assume GRH and \eqref{eq:hyp}.
\textup{(i)} $\varphi(k_0)C_1E\le X/(9\cdot10^{4})$, and every prime dividing $k_0$ is less than $0.55X$.
\textup{(ii)} $W\ge0.2999\,(|\cA|/\varphi(k_0))\,X>0$.
\textup{(iii)} $0\le w_1(q)\le\log X$ for $q\in\cQ$, and $w_1(q)=0$ for every admissible prime $q\notin\cQ$.
\textup{(iv)} For every primitive $\chi$ of conductor $f\le D$ with $f\nmid k_0$,
$|\sum_{q\in\cQ}w_1(q)\chi(q)|\le W/2999$.
\end{lemma}

\begin{lemma}[Correction primes; {\cite[Lemma~2.7]{MelK}}]\label{lem:corrF}
Assume GRH and \eqref{eq:hyp}. Let $\kappa\ge1$ be an integer and $F$ a finite set of primes with
$18\kappa^{2}\varphi(k_0)\log X\le X$ and $61\kappa|F|\varphi(k_0)\log X\le X$. Let $\cX'$ be the set of $\chi\in\cX$
whose conductor does not divide $k_0$, and for $\chi\in\cX'$ let $w_\chi:[0,1]\to[0,\infty)$ be continuous. Then there are
distinct primes $q_1,\dots,q_\kappa\in\cQ\setminus F$ such that
\begin{equation}\label{eq:corr}
\sum_{\chi\in\cX'}\int_0^1w_\chi(\theta)\prod_{j=1}^{\kappa}\Bigl|\frac{1+\chi(q_j)\ph(\theta)}{2}\Bigr|\,d\theta
\ \le\ \frac32\,(0.71)^{\kappa}\sum_{\chi\in\cX'}\int_0^1w_\chi(\theta)\,d\theta .
\end{equation}
\end{lemma}

(In \cite{MelK} the lemma also allows the correction primes to avoid a symmetric relation; we use it with the empty
relation.) Its proof chooses $q_1,\dots,q_\kappa$ independently with the law $\Prob[q]=w_1(q)/W$ and uses of $\cQ$ and
$\cX'$ only $W>0$, the bound $|W^{-1}\sum_{q}w_1(q)\chi(q)|\le1/2999$ for $\chi\in\cX'$, and
$\max_q\Prob[q]\le\varphi(k_0)\log X/(0.2999X)$ \cite[proof of Lemma~2.7]{MelK}.

\begin{lemma}[A Cauchy bound; {\cite[Lemma~3.1]{MelK}}]\label{lem:cauchy}
Let $0<\eta\le\frac13$, let $n'\ge1$ and $\kappa\ge0$ be integers, and let $z_1,\dots,z_{n'}$ and
$\zeta_1,\dots,\zeta_\kappa$ be complex numbers of absolute value at most $1$ with $|\sum_iz_i|\le3\eta n'$. Let
$0<\rho\le\min(\eta,\frac14)$ be such that $m:=\rho n'$ is an integer, and put $R:=m+\lfloor\kappa/2\rfloor$ and
$G(w):=\prod_{i=1}^{n'}(1-\rho+\rho z_iw)\prod_{j=1}^{\kappa}(1+\zeta_jw)/2$. Then
$|[w^{R}]G|\le(3\eta)^{m-\lceil\kappa/2\rceil}\exp(\frac43\rho m+m^{2}/(5\eta^{2}n'))$.
\end{lemma}

\begin{proposition}[Subset products with a prescribed number of factors; {\cite[Proposition~4.1]{MelK}}]\label{prop:fourier}
Let $\cP$ be a finite non-empty set of primes, $N:=|\cP|$, $\cP'\subseteq\cP$, $n':=|\cP'|$; let $\kappa\ge0$ and
$q_1,\dots,q_\kappa$ distinct primes not in $\cP'$; let $L'\ge1$ be an integer prime to every prime of
$\cP'\cup\{q_1,\dots,q_\kappa\}$, and $D\ge L'$; let $\eta>0$, and $\cX$ the set of primitive characters $\chi$ of
conductor at most $D$ with $|\sum_{p\in\cP}\chi(p)|\ge\eta N$; let $1\le m<n'$, $\rho:=m/n'$, $R:=m+\lfloor\kappa/2\rfloor$;
and suppose $\eta\le\frac13$, $\rho\le\min(\eta,\frac14)$ and $\eta N+|\cP\setminus\cP'|\le3\eta n'$. Let $\bB$ be a random
subset of $\cP'$ containing each element independently with probability $\rho$, and $\bI$ a random subset of
$\{1,\dots,\kappa\}$ containing each index independently with probability $\frac12$, independent of $\bB$; put
$n_{\bB,\bI}:=\prod_{p\in\bB}p\prod_{j\in\bI}q_j$ and $\Phi_\chi(\theta):=\prod_{p\in\cP}|1-\rho+\rho\chi(p)\ph(\theta)|$. Let
$\cX^{*}$ be the set of non-trivial $\chi\in\cX$ whose conductor divides $L'$, and
\[
\tau_1:=\sum_{\chi\in\cX^{*}}\int_0^1\Phi_\chi(\theta)\prod_{j=1}^{\kappa}\Bigl|\frac{1+\chi(q_j)\ph(\theta)}2\Bigr|\,d\theta,\qquad
\tau_2:=(3\eta)^{m-\lceil\kappa/2\rceil}\exp\Bigl(\frac43\rho m+\frac{m^{2}}{5\eta^{2}n'}\Bigr).
\]
Then for every integer $g$ prime to $L'$,
\[
\Prob\bigl[n_{\bB,\bI}\equiv g\!\!\!\pmod{L'},\ |\bB|+|\bI|=R\bigr]\ \ge\
\frac{1}{\varphi(L')}\Bigl(\frac{3}{20(\kappa+1)\sqrt m}-(1-2\rho)^{-|\cP\setminus\cP'|}\tau_1-\varphi(L')\tau_2\Bigr).
\]
\end{proposition}

The proof \cite[proof of Proposition~4.1]{MelK} writes, with $H:=(\Z/L'\Z)^{\times}$ and $S:=|\bB|+|\bI|$,
\begin{equation}\label{eq:fourier}
\Prob[n_{\bB,\bI}\equiv g,\ S=R]=\frac1{|H|}\sum_{\vartheta}\overline\vartheta(g)\,[w^{R}]G_\vartheta,\qquad
G_\vartheta(w):=\prod_{p\in\cP'}(1-\rho+\rho\vartheta(p)w)\prod_{j=1}^{\kappa}\frac{1+\vartheta(q_j)w}2,
\end{equation}
the sum over the characters $\vartheta$ of $H$, and splits them into three classes: (a) the trivial character, whose
term is $\Prob[S=R]\ge3/(20(\kappa+1)\sqrt m)$ by Lemma~\ref{lem:binommean}(i); (b) the non-trivial $\vartheta$ with
$\chi_\vartheta\notin\cX$, for which $|\sum_{p\in\cP'}\vartheta(p)|<3\eta n'$ and Lemma~\ref{lem:cauchy} gives
$|[w^{R}]G_\vartheta|\le\tau_2$; and (c) the non-trivial $\vartheta$ with $\chi_\vartheta\in\cX$, whose total is at most
$(1-2\rho)^{-|\cP\setminus\cP'|}\tau_1$ in absolute value. We use this proof with other classes in Proposition~\ref{prop:fourierbox}; the companion paper \cite{MelB} uses it at the
target $-1$.

\begin{lemma}[{\cite[Lemma~5.4]{MelK}}]\label{lem:divint}
Let $1<b_-\le b_+$ and $0<\eps<1$. For $T\ge3$ and $y\ge1$ put $b:=\log y/\log\log T$. Then
$\#\{d\mid L_y:\ T^{1-\eps}<d\le T\}\ge T^{1-1/b-o(1)}$ as $T\to\infty$, uniformly for $b\in[b_-,b_+]$.
\end{lemma}

\begin{lemma}[One multiplier; {\cite[Lemma~5.7]{MelK}}]\label{lem:pigeon}
Let $Y\ge2$ and $1\le T_0<Y$, let $\cD$ be a finite set of integers $d\ge T_0$, and for every $d\in\cD$ let $\cR_d$ be a
set of primes $p\le Y$ with $p\equiv1\pmod d$. Then there is an integer $1\le h\le Y/T_0$ with
$\#\{d\in\cD:\ dh+1\in\cR_d\}\ge(T_0/Y)\sum_{d\in\cD}|\cR_d|$.
\end{lemma}

The device of one multiplier is that of Alford, Granville and Pomerance \cite{AGP}, as \cite[Section~1.5]{MelK} records.
Let $C_\pi\ge1$ be an absolute constant with $\pi(t)\le C_\pi t/\log t$ for $t\ge2$; then $\log L_y\le\pi(y)\log y\le C_\pi y$
for $y\ge2$ \cite[Lemma~5.1(b)]{MelK}.

\begin{proposition}[A prescribed class from a set of controllers; {\cite[Proposition~8.1]{MelK}}]\label{prop:ctrl}
Assume GRH. Let $Y\ge\max(X_0,16)$, $\lambda:=\log Y$ and $0<\eta\le\frac14$. Let $\cP$ be a set of $N\ge1$ primes in
$(\sqrt Y,Y]$ and $M\ge1$ an integer with $p-1\mid M$ for every $p\in\cP$. Put
\begin{gather*}
K:=\frac{15Y}{\eta^{2}N\lambda},\quad K^{+}:=\max(K,1),\quad\kappa:=\lceil6\log(300K^{+})\rceil,\quad D:=MY^{\kappa},\quad\\
\omega_0:=\Bigl\lfloor\frac{2\log M}{\lambda}\Bigr\rfloor,\quad n':=N-3\kappa-\omega_0,
\end{gather*}
and let $R$ be an integer. Assume:
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item $3\kappa+\omega_0\le\eta N$;
\item $10^{4}C_1\sqrt Y\lambda^{2}\log(3D)\le\eta^{2}N$, $18\kappa^{2}\lambda\le Y$ and $61\kappa\omega_0\lambda\le Y$;
\item $2\kappa\le R\le\eta n'$, $4(3\kappa+\omega_0)R\le0.18\,n'$ and $R^{2}\le5\eta^{2}n'$;
\item $\log(40\ee^{2}(\kappa+1))+\log D+\frac12\log R\le(\frac34R-\frac\kappa2-1)(\log(1/\eta)-\log3)$.
\end{enumerate}
Then there are distinct primes $q_1,\dots,q_\kappa\in(0.55Y,0.95Y)$, none dividing $M$, and a set
$\cP'\subseteq\cP\setminus\{q_1,\dots,q_\kappa\}$ with exactly $n'$ elements, such that, with
$L':=\lcm(M,q_1-1,\dots,q_\kappa-1)$: \textup{(a)} $L'\le D$, and every $r\in\cP'\cup\{q_1,\dots,q_\kappa\}$ is prime to $L'$
and satisfies $r-1\mid L'$; \textup{(b)} for every integer $g$ prime to $L'$, the number of pairs $(B,I)$ with
$B\subseteq\cP'$, $I\subseteq\{1,\dots,\kappa\}$, $|B|+|I|=R$ and $\prod_{p\in B}p\prod_{j\in I}q_j\equiv g\pmod{L'}$ is at
least $(n'/R)^{R-\kappa}/(10D(\kappa+1)\sqrt R)$.
\end{proposition}

Two facts from its proof are used below: $\kappa\ge35$, and $(\kappa+1)K(0.71)^{\kappa}\le1/100$, which uses only
$\kappa\ge6\log(300K^{+})$ \cite[proof of Lemma~6.4(d)]{MelK}; and if $K\le15Y$, then $\kappa\le6\log(4500Y)+1\le7\lambda$
for $\lambda\ge52$ \cite[(6.1)]{MelK}.

\begin{proposition}[{\cite[Propositions~10.1 and~10.2]{MelK}}]\label{prop:rankin}
\textup{(i)} Let $A>1$, $C\ge1$ and $\eps>0$. For all large $Y$ and every integer $L\ge1$ with $\log L\le C(\log Y)^{A}$,
$\#\{d\mid L:\ d\le Y\}\le Y^{1-1/A+\eps}$. \textup{(ii)} Let $Y,T>1$, let $\cP$ be a set of primes in $(\sqrt Y,Y]$ and
$L'\ge1$ an integer divisible by $p-1$ for every $p\in\cP$. If some integer $n$ with $1<n\le T$ satisfies
$n\equiv1\pmod{L'}$, then $L'<T$ and $|\cP|\le\#\{d\mid L':\ d\le Y\}$.
\end{proposition}

%===========================================================================================
\section{The engine on a box of Legendre symbols}\label{sec:box}

\subsection{The box}\label{ss:boxdef}

Let $W=\{w_1,\dots,w_\ell\}$ be a set of $\ell\ge0$ nonzero integers, put $m_W:=4\prod_{i=1}^{\ell}|w_i|$, and let
$\cG:=(g_0,g_1,\dots,g_\ell):=(-1,w_1,\dots,w_\ell)$, a list of $\ell':=\ell+1$ integers. For $g\in\cG$ let $\chi_g$ be the
function on the integers with $\chi_g(q):=J(g\mid q^{+})$ for $q$ prime to $m_W$, where $q^{+}$ is any positive integer
$\equiv q\pmod{m_W}$, and $\chi_g(q):=0$ for $q$ not prime to $m_W$. It is a Dirichlet character modulo $m_W$: on odd
positive integers $J(g\mid\cdot)$ is completely multiplicative and periodic modulo $4|g|$ (by the reciprocity laws for the
Jacobi symbol), $4|g|$ divides $m_W$, and the integers prime to $m_W$ are odd. For a prime $q\nmid m_W$,
$\chi_{-1}(q)=(-1/q)$ and $\chi_w(q)=(w/q)$.

For $\eps\in\{\pm1\}^{W}$ put $e_0:=-1$ and $e_i:=\eps_{w_i}$ for $1\le i\le\ell$ (indexed by $i$, so that nothing is ambiguous
when $-1\in W$), and define the \emph{box}
\begin{gather*}
\cB=\cB(W,\eps):=\{q\ \text{prime}:\ q\nmid m_W,\ q\equiv3\!\!\!\pmod4,\ (w/q)=\eps_w\ \text{for every }w\in W\}\\
=\{q\ \text{prime}:\ q\nmid m_W,\ \chi_{g_i}(q)=e_i\ \text{for }0\le i\le\ell\}.
\end{gather*}
For $S\subseteq\{0,1,\dots,\ell\}$ put $\psi_S:=\prod_{i\in S}\chi_{g_i}$, a real character modulo $m_W$ ($\psi_\emptyset$ is
the principal one), and $\eps_S:=\prod_{i\in S}e_i$.

\begin{lemma}\label{lem:boxid}
For every prime $q$, $\sum_{S}\eps_S\psi_S(q)=2^{\ell'}\mathbf 1_{\cB}(q)$, the sum over all subsets $S$ of
$\{0,\dots,\ell\}$.
\end{lemma}

\begin{proof}
If $q\mid m_W$, every $\psi_S(q)$ vanishes ($\psi_\emptyset$ included), and $q\notin\cB$. If $q\nmid m_W$, the left side
is $\prod_{i=0}^{\ell}(1+e_i\chi_{g_i}(q))$, and each factor is $2$ if $\chi_{g_i}(q)=e_i$ and $0$ otherwise.
\end{proof}

(The product $\prod_i(1+e_i\chi_{g_i}(q))/2$ is not $\mathbf 1_\cB(q)$ at the primes $q\mid m_W$, where it equals $1$; only
the sum over $S$ is used.) Let $Z:=\{S:\ \psi_S\text{ is principal}\}$, so that $\emptyset\in Z$, and let $\Gamma$ be the set
of the primitive characters $\psi_S^{*}$ inducing the $\psi_S$. Suppose $\cB\ne\emptyset$. For $S\in Z$ we have $\eps_S=1$
(evaluate $\psi_S$ at a prime of $\cB$). If $\psi_S^{*}=\psi_{S'}^{*}$, then $\psi_S\psi_{S'}$, which is $\psi$ of the
symmetric difference of $S$ and $S'$ since the $\chi_g$ are real, is principal, so $\eps_S\eps_{S'}=1$. Hence every
$\chi\in\Gamma$ takes one value $\sigma_\chi\in\{\pm1\}$ on all of $\cB$: for $\chi=\psi_S^{*}$ and $q\in\cB$,
$\chi(q)=\psi_S(q)=\eps_S$. The trivial character lies in $\Gamma$.

\subsection{Character means over the box}\label{ss:boxmean}

We use the setting of Section~\ref{ss:setting} with $k_0=1$ for the set $\cP$, but with another set $\cQ$. Let $X\ge X_0$,
let $W$ and $\eps$ be as above with $\cB\ne\emptyset$, let $\cP\subseteq\cB\cap(\sqrt X,X]$ with $N:=|\cP|\ge1$, and put
$\cQ:=\cB\cap(0.55X,0.95X)$. Let $D\ge X$ and $0<\eta\le\frac13$, let $w_1(q):=u_1(q/X)\log q$ and
$W_\cQ:=\sum_{q\in\cQ}w_1(q)$, and put $E_W:=\sqrt X(\log X)^{2}\log(3Dm_W)$. We assume
\begin{equation}\label{eq:hypW}
10^{4}C_1\,2^{\ell+1}E_W\ \le\ \eta^{2}N .
\end{equation}
Since $\log(3Dm_W)\ge\log(3D)$, \eqref{eq:hypW} implies the hypothesis of Lemma~\ref{lem:few} with $k_0=1$, so the set
$\cX$ of exceptional characters (primitive, of conductor at most $D$, with $|\sum_{p\in\cP}\chi(p)|\ge\eta N$) has at most
$K=15X/(\eta^{2}N\log X)$ elements.

\begin{lemma}\label{lem:boxmean}
Assume GRH and \eqref{eq:hypW}. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $2^{\ell+1}C_1E_W\le X/(9\cdot10^{4})$;
\item $W_\cQ\ge0.2999\,|Z|\,X/2^{\ell+1}>0$;
\item $0\le w_1(q)\le\log X$ for $q\in\cQ$, and $w_1(q)=0$ for $q\in\cB\setminus\cQ$;
\item for every primitive character $\chi$ of conductor $f\le D$ with $\chi\notin\Gamma$,
$|\sum_{q\in\cQ}w_1(q)\chi(q)|\le W_\cQ/2999$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As $N\le X$ and $\eta\le\frac13$, $2^{\ell+1}C_1E_W\le\eta^{2}N/10^{4}\le X/(9\cdot10^{4})$. (iii) is clear, since
$u_1$ vanishes outside $(0.55,0.95)$ and $0\le u_1\le1$.

For every Dirichlet character $\chi$ of conductor $f$, Lemma~\ref{lem:boxid} and the support of $u_1$ give
\begin{equation}\label{eq:boxexp}
\sum_{q\in\cQ}w_1(q)\chi(q)=2^{-\ell'}\sum_{S}\eps_S\sum_qw_1(q)\,\xi_S(q),\qquad\xi_S:=\chi\psi_S,
\end{equation}
with $\xi_S$ a character modulo $\lcm(f,m_W)\le fm_W$. If $\xi_S$ is non-principal, \eqref{eq:G1} gives
$|\sum_qw_1(q)\xi_S(q)|\le C_1\sqrt X(\log X)^{2}\log(3fm_W)\le C_1E_W$ when $f\le D$. If $\xi_S$ is principal,
$\sum_qw_1(q)\xi_S(q)=\sum_{q\nmid fm_W}w_1(q)\ge\sum_qw_1(q)-\omega(fm_W)\log X$.

(ii) Take $\chi$ trivial, so $\xi_S=\psi_S$. We have $\omega(m_W)\le\log_2m_W\le1.45\log(3Dm_W)$, and
$\sqrt X\log X\ge4\ee^{2}>29$ for $X\ge\ee^{4}$, so $\omega(m_W)\log X\le E_W/20$. For $S\in Z$, $\eps_S=1$ and, by
\eqref{eq:G2}, the inner sum is at least $0.3X-C_1\sqrt X(\log X)^{2}-C_1E_W/20\ge0.3X-2C_1E_W$; for $S\notin Z$ it is at
most $C_1E_W$ in absolute value. Hence, with (i) and $|Z|\ge1$,
\[
W_\cQ\ \ge\ 2^{-\ell'}\bigl(|Z|\cdot0.3X-2^{\ell'}\cdot2C_1E_W\bigr)\ \ge\ \frac{|Z|}{2^{\ell'}}\Bigl(0.3-\frac{2}{9\cdot10^{4}}\Bigr)X
\ \ge\ \frac{0.2999\,|Z|\,X}{2^{\ell'}} .
\]

(iv) Let $\chi$ be primitive of conductor $f\le D$ with $\chi\notin\Gamma$. No $\xi_S$ is principal: otherwise
$\chi(q)=\psi_S(q)$ for every $q$ prime to $fm_W$ ($\psi_S$ is real), so $\chi$ and $\psi_S^{*}$ induce the same character
modulo $\lcm(f,m_W)$, and two primitive characters that induce the same character are equal, whence $\chi=\psi_S^{*}\in\Gamma$.
So by \eqref{eq:boxexp}, (i) and (ii),
$|\sum_{q\in\cQ}w_1(q)\chi(q)|\le C_1E_W\le X/(9\cdot10^{4}\cdot2^{\ell'})\le W_\cQ/(0.2999\cdot9\cdot10^{4}\,|Z|)\le W_\cQ/2999$.
\end{proof}

Characters of conductor up to $D\,m_W\le D\cdot4\max_w|w|^{\ell}$ enter only through $\log(3Dm_W)$, and the box costs a
factor $2^{\ell+1}$ in \eqref{eq:hypW}, where the setting of Section~\ref{ss:setting} has $\varphi(k_0)$.

\begin{lemma}[Correction primes in the box]\label{lem:boxcorr}
Assume GRH and \eqref{eq:hypW}. Let $\kappa\ge1$ and let $F$ be a finite set of primes with
$18\kappa^{2}2^{\ell+1}\log X\le X$ and $61\kappa|F|2^{\ell+1}\log X\le X$. Let $\cX^{\Gamma}:=\cX\setminus\Gamma$, and for
$\chi\in\cX^{\Gamma}$ let $w_\chi:[0,1]\to[0,\infty)$ be continuous. Then there are distinct primes
$q_1,\dots,q_\kappa\in\cQ\setminus F$ with
\[
\sum_{\chi\in\cX^{\Gamma}}\int_0^1w_\chi(\theta)\prod_{j=1}^{\kappa}\Bigl|\frac{1+\chi(q_j)\ph(\theta)}{2}\Bigr|\,d\theta
\ \le\ \frac32\,(0.71)^{\kappa}\sum_{\chi\in\cX^{\Gamma}}\int_0^1w_\chi(\theta)\,d\theta .
\]
\end{lemma}

\begin{proof}
This is the proof of Lemma~\ref{lem:corrF} \cite[proof of Lemma~2.7]{MelK}, with $\cX'$ replaced by $\cX^{\Gamma}$,
Lemma~\ref{lem:Qmean} by Lemma~\ref{lem:boxmean}, and $\varphi(k_0)$ by $2^{\ell+1}$; we write it out. $\cX^{\Gamma}$ is
finite, as $|\cX|\le K$. By Lemma~\ref{lem:boxmean}(ii), $W_\cQ>0$; choose $q_1,\dots,q_\kappa$ independently in $\cQ$, each
with the law $\Prob[q]:=w_1(q)/W_\cQ$. For $\chi\in\cX^{\Gamma}$ put $M_\chi:=W_\cQ^{-1}\sum_{q\in\cQ}w_1(q)\chi(q)$; by
Lemma~\ref{lem:boxmean}(iv), $|M_\chi|\le1/2999$. For $|z|\le1$, $|\frac{1+z}2|^{2}\le\frac12(1+\re z)$, so
$\Ex|\frac{1+\chi(q_j)\ph(\theta)}2|^{2}\le\frac12+\frac12\re(\ph(\theta)M_\chi)\le0.5002$ for every $\theta$, and by
independence and the Cauchy--Schwarz inequality $\Ex\prod_j|\frac{1+\chi(q_j)\ph(\theta)}2|\le(0.5002)^{\kappa/2}\le(0.71)^{\kappa}$.
So the expectation of the left side, $Z_0$ say, is at most $(0.71)^{\kappa}S_0$, where $S_0$ is the sum on the right
without the factor $\frac32(0.71)^\kappa$. By Lemma~\ref{lem:boxmean}(ii), (iii) and $|Z|\ge1$,
$\max_q\Prob[q]\le\log X/W_\cQ\le2^{\ell+1}\log X/(0.2999X)$. So the probability that two entries of the tuple coincide is
at most $\binom\kappa2\cdot3\max_q\Prob[q]\le\frac{3/2}{18\cdot0.2999}=0.2778\ldots$ (the factor $3$ is that of
\cite{MelK}, where it also covers a relation on $\cQ$; here it is generous), and the probability that some entry
lies in $F$ is at most $\kappa|F|\max_q\Prob[q]\le\frac1{61\cdot0.2999}=0.0546\ldots$; their sum is less than $\frac13$. With
probability at least $\frac23$ the tuple has distinct entries, none in $F$, and $\Ex[Z_0\mathbf 1_{\text{good}}]\le
(0.71)^{\kappa}S_0$; so some good tuple has $Z_0\le\frac32(0.71)^{\kappa}S_0$.
\end{proof}

\subsection{The parity of the number of factors, and the Fourier step}

\begin{lemma}\label{lem:Reven}
Let $L'\ge1$, let $\chi$ be a character whose conductor divides $L'$, and let $r_1,\dots,r_R$ be primes prime to $L'$ with
$\chi(r_i)=-1$ for every $i$. If $r_1\cdots r_R\equiv1\pmod{L'}$, then $R$ is even.
\end{lemma}

\begin{proof}
$\chi$ induces a character $\chi'$ modulo $L'$ with $\chi'(r_i)=-1$, and $(-1)^{R}=\chi'(r_1\cdots r_R)=\chi'(1)=1$.
\end{proof}

In the constructions below $3\mid L'$ (as $3\mid L_y$). For a prime $p\equiv3\pmod4$, $p\ne3$, reciprocity gives
$(p/3)=(-3/p)=-(3/p)$; so if $(3/p)=+1$ on the box, the character $(\cdot/3)$, of conductor $3$, takes the value $-1$ at every
prime used, and by Lemma~\ref{lem:Reven} an odd number of prime factors is impossible. This is why the number of prime
factors is taken even.

\begin{proposition}[The Fourier step with a group of characters constant on the primes]\label{prop:fourierbox}
Let the hypotheses of Proposition~\ref{prop:fourier} hold, and let $\Gamma$ be a set of primitive characters containing the
trivial one such that every $\chi\in\Gamma$ whose conductor divides $L'$ takes one value $\sigma_\chi\in\{\pm1\}$ on all of
$\cP'\cup\{q_1,\dots,q_\kappa\}$. Assume that $R$ is even. Put
\[
\tau_1^{\Gamma}:=\sum_{\substack{\chi\in\cX\setminus\Gamma\\ \cond\chi\mid L'}}\int_0^1\Phi_\chi(\theta)\prod_{j=1}^{\kappa}
\Bigl|\frac{1+\chi(q_j)\ph(\theta)}2\Bigr|\,d\theta .
\]
Then
\[
\Prob\bigl[n_{\bB,\bI}\equiv1\!\!\!\pmod{L'},\ |\bB|+|\bI|=R\bigr]\ \ge\
\frac1{\varphi(L')}\Bigl(\frac{3}{20(\kappa+1)\sqrt m}-(1-2\rho)^{-|\cP\setminus\cP'|}\tau_1^{\Gamma}-\varphi(L')\tau_2\Bigr).
\]
\end{proposition}

\begin{proof}
In \eqref{eq:fourier} with $g=1$ we split the characters $\vartheta$ of $H=(\Z/L'\Z)^{\times}$ into three classes:
\textup{(a$^{+}$)} $\chi_\vartheta\in\Gamma$; \textup{(b)} $\chi_\vartheta\notin\Gamma\cup\cX$; \textup{(c)}
$\chi_\vartheta\in\cX\setminus\Gamma$. They are disjoint and cover the dual of $H$, and the trivial character is in (a$^{+}$),
so (b) and (c) contain only non-trivial characters. (a$^{+}$): the conductor of $\chi_\vartheta$ divides $L'$, so for
$r\in\cP'\cup\{q_j\}$ we have $\vartheta(r)=\chi_\vartheta(r)=\sigma:=\sigma_{\chi_\vartheta}$; hence
$G_\vartheta(w)=G_1(\sigma w)$ and $[w^{R}]G_\vartheta=\sigma^{R}[w^{R}]G_1=\Prob[S=R]$, as $R$ is even. These characters
contribute $(1/|H|)\cdot\#(\mathrm{a}^{+})\cdot\Prob[S=R]\ge\Prob[S=R]/|H|\ge3/(20(\kappa+1)\sqrt m\,|H|)$. (b): as in class (b)
of Proposition~\ref{prop:fourier}, $|[w^{R}]G_\vartheta|\le\tau_2$, and the total is at most $\varphi(L')\tau_2/|H|$. (c): as in
class (c) there, the characters $\chi_\vartheta$ now lying in $\cX\setminus\Gamma$ with conductor dividing $L'$, and
$\vartheta\mapsto\chi_\vartheta$ injective, the total is at most $(1-2\rho)^{-|\cP\setminus\cP'|}\tau_1^{\Gamma}/|H|$.
\end{proof}

Without the condition that $R$ is even, the characters of (a$^{+}$) contribute $\Prob[S=R]\sum_\vartheta\sigma_{\chi_\vartheta}^{R}/|H|$,
which vanishes as soon as one $\sigma$ is $-1$ (Lemma~\ref{lem:Reven}).

\subsection{The engine on the box}

\begin{proposition}[Proposition~\ref{prop:ctrl} on a box]\label{prop:ctrlbox}
Assume GRH. Let $Y\ge\max(X_0,16)$, $\lambda:=\log Y$ and $0<\eta\le\frac14$. Let $W$, $\eps$, $m_W$, $\cB$ be as in
Section~\ref{ss:boxdef}, let $\cP\subseteq\cB\cap(\sqrt Y,Y]$ be a set of $N\ge1$ primes, and let $M\ge1$ be an integer with
$p-1\mid M$ for every $p\in\cP$. Let $K$, $K^{+}$, $\kappa$, $D$, $\omega_0$ and $n'$ be as in Proposition~\ref{prop:ctrl}, and
let $R$ be an \emph{even} integer. Assume \textup{(C1)}, \textup{(C3)} and \textup{(C4)} of Proposition~\ref{prop:ctrl},
and
\begin{enumerate}[label=\textup{(C2$_W$)}]
\item $10^{4}C_12^{\ell+1}\sqrt Y\lambda^{2}\log(3Dm_W)\le\eta^{2}N$, $18\kappa^{2}2^{\ell+1}\lambda\le Y$ and
$61\kappa\omega_02^{\ell+1}\lambda\le Y$.
\end{enumerate}
Then there are distinct primes $q_1,\dots,q_\kappa\in\cB\cap(0.55Y,0.95Y)$, none dividing $M$, and a set
$\cP'\subseteq\cP\setminus\{q_1,\dots,q_\kappa\}$ with exactly $n'$ elements, such that, with
$L':=\lcm(M,q_1-1,\dots,q_\kappa-1)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L'\le D$, and every $r\in\cP'\cup\{q_1,\dots,q_\kappa\}$ is prime to $L'$ and satisfies $r-1\mid L'$;
\item the number of pairs $(B,I)$ with $B\subseteq\cP'$, $I\subseteq\{1,\dots,\kappa\}$, $|B|+|I|=R$ and
$\prod_{p\in B}p\prod_{j\in I}q_j\equiv1\pmod{L'}$ is at least $(n'/R)^{R-\kappa}/(10D(\kappa+1)\sqrt R)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We follow the proof of Proposition~\ref{prop:ctrl} \cite[proof of Proposition~8.1]{MelK} and write it out with the
changes. The prime factors of $M$ above $\sqrt Y$ number at most $\omega_0$.

\emph{Step 1: the setting.} Take $X=Y$ in the setting of Section~\ref{ss:boxmean}, with this $\cP$, $D$ and $\eta$, and
$\cQ:=\cB\cap(0.55Y,0.95Y)$. As $\kappa\ge35$, $D\ge Y$; and \eqref{eq:hypW} is the first clause of (C2$_W$). So
Lemma~\ref{lem:few} (with $k_0=1$) gives $|\cX|\le K$, Lemmas~\ref{lem:boxmean} and~\ref{lem:boxcorr} apply, and
$(\kappa+1)K(0.71)^{\kappa}\le1/100$.

\emph{Step 2: the number of factors.} Put $m:=R-\lfloor\kappa/2\rfloor$ and $\rho:=m/n'$. By (C1) and $\eta\le\frac14$,
$n'\ge\frac34N$. By (C3), $m\ge\frac34R\ge\frac32\kappa\ge2$ and $m\le R\le\eta n'<n'$, so $1\le m<n'$ and
$0<\rho\le\eta\le\frac14$; moreover $4(3\kappa+\omega_0)\rho\le0.18$ and $m^{2}\le5\eta^{2}n'$. For $\chi\in\cX$ put
$\Phi_\chi(\theta):=\prod_{p\in\cP}|1-\rho+\rho\chi(p)\ph(\theta)|$; by Lemma~\ref{lem:binommean}(ii) and
$\rho(1-\rho)N\ge\frac34\rho n'=\frac34m$, $\int_0^1\Phi_\chi\le(\pi/(6m))^{1/2}$.

\emph{Step 3: the correction primes.} Let $F$ be the set of prime factors of $M$ in $\cQ$; $|F|\le\omega_0$. By
Lemma~\ref{lem:boxcorr} with this $F$ (its two conditions are the last two clauses of (C2$_W$)) and the weights $\Phi_\chi$,
there are distinct $q_1,\dots,q_\kappa\in\cQ\setminus F$ with
\begin{equation}\label{eq:corrbox}
\sum_{\chi\in\cX^{\Gamma}}\int_0^1\Phi_\chi(\theta)\prod_{j=1}^{\kappa}\Bigl|\frac{1+\chi(q_j)\ph(\theta)}2\Bigr|\,d\theta
\ \le\ \frac32(0.71)^{\kappa}K\Bigl(\frac\pi{6m}\Bigr)^{1/2},
\end{equation}
as $|\cX^{\Gamma}|\le|\cX|\le K$. None of them divides $M$, and $L'\le M\prod_j(q_j-1)\le MY^{\kappa}=D$. Let $\cP''$ be the set of
$p\in\cP$ with $p\notin\{q_j\}$, $p\nmid M$ and $p\nmid q_j-1$ for every $j$. For each $j$ at most two primes of $\cP$ equal
$q_j$ or divide $q_j-1$, as $0<q_j-1<Y$ has at most one prime factor above $\sqrt Y$; and $p\mid M$ removes at most
$\omega_0$ primes. So $|\cP''|\ge N-2\kappa-\omega_0\ge n'$. Let $\cP'\subseteq\cP''$ have exactly $n'$ elements; then
$|\cP\setminus\cP'|=3\kappa+\omega_0$.

\emph{Step 4: arithmetic.} For $r\in\cP'$: $r\nmid M$ and $r\nmid q_j-1$, so $r$ is prime to $L'$, and $r-1\mid M\mid L'$.
For $r=q_i$: $q_i\nmid M$; if $q_i\mid q_j-1$ with $j\ne i$, then, as $0<q_j-1<0.95Y<2q_i$, $q_j-1=q_i$, which is impossible
as $q_j-1$ is even and $q_i>0.55Y\ge8.8$ is odd; and $q_i\nmid q_i-1$; so $q_i$ is prime to $L'$, and $q_i-1\mid L'$. This
proves (a). The products $n_{B,I}:=\prod_{p\in B}p\prod_{j\in I}q_j$ are squarefree with $\omega(n_{B,I})=|B|+|I|$, and
$(B,I)\mapsto n_{B,I}$ is injective.

\emph{Step 5: Fourier analysis.} Apply Proposition~\ref{prop:fourierbox} to $\cP$, $\cP'$, $q_1,\dots,q_\kappa$, $L'$, $D$,
$\eta$, $m$, with the set $\Gamma$ of Section~\ref{ss:boxdef} and $\sigma_\chi:=\eps_S$ for $\chi=\psi_S^{*}$: every prime of
$\cP'\cup\{q_j\}$ lies in $\cB$ and is prime to $m_W$, so every $\chi\in\Gamma$ is constant on them, with value $\sigma_\chi$
(Section~\ref{ss:boxdef}); and $R$ is even. The hypotheses of Proposition~\ref{prop:fourier} hold: $\eta\le\frac13$,
$\rho\le\min(\eta,\frac14)$, and $\eta N+|\cP\setminus\cP'|\le3\eta n'$, which reads $(3\kappa+\omega_0)(1+3\eta)\le2\eta N$
and follows from (C1). Every $\chi$ in the sum defining $\tau_1^{\Gamma}$ lies in $\cX^{\Gamma}$, and the terms are
non-negative, so $\tau_1^{\Gamma}$ is at most the left side of \eqref{eq:corrbox}, hence at most
$\frac32(\pi/6)^{1/2}/(100(\kappa+1)\sqrt m)$ by $(\kappa+1)K(0.71)^{\kappa}\le1/100$. Next
$(1-2\rho)^{-(3\kappa+\omega_0)}\le\exp(4(3\kappa+\omega_0)\rho)\le\ee^{0.18}\le1.2$, and
$1.2\cdot1.5\cdot(\pi/6)^{1/2}/100<\frac1{40}$; so the second term is at most $1/(40(\kappa+1)\sqrt m)$. Finally
$\frac43\rho m\le1$ and $m^{2}/(5\eta^{2}n')\le1$ give $\tau_2\le\ee^{2}(3\eta)^{m-\lceil\kappa/2\rceil}$, and the logarithm of
$40\ee^{2}(\kappa+1)\sqrt m\,D\,(3\eta)^{m-\lceil\kappa/2\rceil}$ is at most the left side of (C4) minus
$(\frac34R-\frac\kappa2-1)(\log(1/\eta)-\log3)$, which is at most $0$ (as $m\le R$, $\log(1/(3\eta))>0$ and
$m-\lceil\kappa/2\rceil\ge\frac34R-\frac\kappa2-1\ge0$); with $\varphi(L')\le D$ this gives
$\varphi(L')\tau_2\le1/(40(\kappa+1)\sqrt m)$. So
\[
\Prob\bigl[n_{\bB,\bI}\equiv1\!\!\!\pmod{L'},\ |\bB|+|\bI|=R\bigr]\ \ge\ \frac{\frac3{20}-\frac1{40}-\frac1{40}}{\varphi(L')(\kappa+1)\sqrt m}
=\frac1{10\,\varphi(L')(\kappa+1)\sqrt m}.
\]

\emph{Step 6: the count.} A pair $(B,I)$ with $|B|+|I|=R$ has $|B|\ge R-\kappa$ and probability
$\rho^{|B|}(1-\rho)^{n'-|B|}2^{-\kappa}\le\rho^{R-\kappa}2^{-\kappa}$. So the number of such pairs with
$n_{B,I}\equiv1\pmod{L'}$ is at least $2^{\kappa}\rho^{-(R-\kappa)}/(10\varphi(L')(\kappa+1)\sqrt m)\ge(n'/R)^{R-\kappa}/(10D(\kappa+1)\sqrt R)$,
using $\rho^{-1}=n'/m\ge n'/R\ge1$, $\varphi(L')\le D$ and $m\le R$.
\end{proof}

The characters of $\Gamma$ whose conductor divides $L'$ are exceptional and are not removed by the correction primes: they
are constant on every prime used, and it is the condition that $R$ is even which makes them contribute with the right sign.
The correction primes are drawn from the box for that reason, and Lemma~\ref{lem:boxmean} is what makes this possible.

%===========================================================================================
\section{Supplies of primes \texorpdfstring{$\equiv3\pmod4$}{3 mod 4}}\label{sec:supply}

Throughout, $Y$ is large, $\lambda:=\log Y$, $y:=\lambda^{B}$ and $T:=Y^{\theta}$.

\begin{lemma}[Hypothesis M gives $\APs$]\label{lem:M3}
Assume Hypothesis~M. Let $\frac12<\theta<1$ and $B>\max(1,2\theta)$. Then $\APs(\theta;B)$ holds.
\end{lemma}

\begin{proof}
This is the proof of \cite[Lemma~5.6]{MelK} with the modulus $4d$ in place of $d$. Let $\eps>0$, and let $\cD$ and $\cR_d$ be
as in Definition~\ref{def:APs}. Each divisor of $L_y$ is $2^{e}$ times an odd divisor, with $e\le\log_2y$; so by
Lemma~\ref{lem:divint} (with $b=\log y/\log\log T=B+o(1)$, and $\eps/2$ in place of $\eps$), the odd divisors of $L_y$ in
$(T^{1-\eps/2}/y,T]\subseteq(T^{1-\eps},T]$ number at least $T^{1-1/B-o(1)}/(1+\log_2y)$, so $|\cD|\ge T^{1-1/B-o(1)}$. For
$d\in\cD$ let $a_d$ be the class modulo $4d$ with $a_d\equiv1\pmod d$ and $a_d\equiv3\pmod4$; it is prime to $4d$. As
$4d\le4T<Y$, Hypothesis~M with $x:=Y$, $q:=4d$ and its $\eps$ equal to $\eps_1:=(1-\theta)/4$ gives
\[
\psi(Y;4d,a_d)\ \ge\ \frac{Y}{\varphi(4d)}-O\Bigl(\frac{Y^{1/2+\eps_1}}{(4d)^{1/2}}\Bigr)\ \ge\ \frac Y{2d}\bigl(1-O(Y^{\eps_1-(1-\theta)/2})\bigr)
\ \ge\ \frac{Y}{4d}
\]
for large $Y$, since $\varphi(4d)=2\varphi(d)\le2d$ and $Y^{1/2+\eps_1}d^{-1/2}\le(Y/d)Y^{\eps_1-(1-\theta)/2}$. Trivially
$\psi(\sqrt Y;4d,a_d)\le(\sqrt Y/(4d)+1)\log Y\le Y/(16d)$ for large $Y$. The prime powers $p^{j}\le Y$ with $j\ge2$ number at
most $2\sqrt Y$, and $p^{j}\equiv a_d\pmod{4d}$ forces $d\mid p^{j}-1$, which holds for at most $\tau(p^{j}-1)=Y^{o(1)}$ values
of $d$. So
\[
\sum_{d\in\cD}\ \sum_{p\in\cR_d}\log p\ \ge\ \sum_{d\in\cD}\frac{3Y}{16d}-Y^{1/2+o(1)} .
\]
Now $\sum_{d\in\cD}Y/d\ge|\cD|Y/T\ge Y^{1-\theta/B-o(1)}$ and $1-\theta/B>\frac12$, as $B>2\theta$; so the right side is at least
$\sum_{d\in\cD}Y/(8d)$ for large $Y$. Dividing by $\log Y$ gives $\sum_{d\in\cD}|\cR_d|\ge\sum_{d\in\cD}Y/(8d\log Y)\ge
Y^{-\eps}\sum_{d\in\cD}Y/d$ for large $Y$.
\end{proof}

\begin{lemma}[A supply in the class $3\bmod4$]\label{lem:D3}
Assume $\APs(\theta;B)$ for some $\frac12<\theta<1$ and $B$ with $\theta(1-1/B)>\frac12$, and let
$0<\eps<(2\theta-1)/(4\theta)$. For all large $Y$ there are an integer $h$ with $1\le h\le Y^{1-\theta(1-\eps)}<\sqrt Y$ and
$h\equiv2\pmod4$, and a set $\cP_0$ of $N_0\ge Y^{\theta(1-1/B)-3\eps}$ primes $p\in(\sqrt Y,Y]$, all $\equiv3\pmod4$, with
$p-1=dh$ for some odd $d\mid L_y$. With $M:=hL_y^{\odd}$: $p-1\mid M$ for every $p\in\cP_0$, $v_2(M)=1$, every prime factor of
$M$ is less than $\sqrt Y$, and $\log M\le\lambda/2+C_\pi y$.
\end{lemma}

\begin{proof}
Let $\cD$ and $\cR_d$ be as in Definition~\ref{def:APs}, for this $\eps$. By $\APs(\theta;B)$ and $\sum_{d\in\cD}Y/d\ge|\cD|Y/T$,
$\sum_{d\in\cD}|\cR_d|\ge Y^{1-\eps}|\cD|/T$. Lemma~\ref{lem:pigeon} with $T_0:=T^{1-\eps}$ (every $d\in\cD$ exceeds $T_0$,
and the primes of $\cR_d$ are $\le Y$ and $\equiv1\pmod d$) gives $1\le h\le Y/T_0=Y^{1-\theta(1-\eps)}$ with
\begin{gather*}
N_0:=\#\{d\in\cD:\ dh+1\in\cR_d\}\ \ge\ \frac{T^{1-\eps}}{Y}\cdot\frac{Y^{1-\eps}|\cD|}{T}=T^{-\eps}Y^{-\eps}|\cD|\\
\ \ge\ Y^{\theta(1-1/B)-\theta\eps-\eps-o(1)}\ \ge\ Y^{\theta(1-1/B)-3\eps},
\end{gather*}
by the lower bound for $|\cD|$ in the proof of Lemma~\ref{lem:M3} (which uses only Lemma~\ref{lem:divint}). Put
$\cP_0:=\{dh+1:\ d\in\cD,\ dh+1\in\cR_d\}$; as $d\mapsto dh+1$ is injective, $|\cP_0|=N_0$. For $p=dh+1\in\cP_0$: $p-1=dh\equiv2
\pmod4$ and $d$ is odd, so $h\equiv2\pmod4$; $d$ is odd and divides $L_y$, so $p-1=dh\mid hL_y^{\odd}=M$. As $\theta(1-\eps)>\frac12$,
$h<\sqrt Y$; the other prime factors of $M$ are at most $y<\sqrt Y$; $v_2(M)=v_2(h)=1$; and $\log M\le\log h+\log L_y\le
\lambda/2+C_\pi y$.
\end{proof}

\begin{lemma}[A supply from $\VS_3$]\label{lem:VS3}
Assume $\VS_3(B)$ for some $B>2$. For every $c>0$ and all large $Y$, the set $\cP_0$ of primes $p\in(\sqrt Y,Y]$ with
$p\equiv3\pmod4$ and $p-1\mid L_y$ has $N_0\ge Y^{1-1/B-c}$ elements, and $p-1\mid M:=2L_y^{\odd}$ for every $p\in\cP_0$, with
$v_2(M)=1$, every prime factor of $M$ at most $y<\sqrt Y$, and $\log M\le1+C_\pi y$.
\end{lemma}

\begin{proof}
The bound for $N_0$ is $\VS_3(B)$. For $p\equiv3\pmod4$, $p-1$ is twice an odd number, which divides $L_y^{\odd}$ when
$p-1\mid L_y$.
\end{proof}

%===========================================================================================
\section{Proof of Theorem~\ref{thm:sets} and its corollaries}\label{sec:sets}

\begin{proof}[Proof of Theorem~\ref{thm:sets}]
Let $0<c<\frac12$, $C>0$ and $\eps_0>0$. Choose $B$ and $A$ with $2<B<A<1/c$ and $1-1/B>1-c-\eps_0/4$; then $\theta$ with
$B/(2(B-1))<\theta<1$ and $\theta(1-1/B)>1-c-\eps_0/2$, so that $\theta(1-1/B)>\frac12$; then
\[
\gamma:=\min\Bigl(\frac{\eps_0}{10},\ \frac{\theta(1-1/B)-\frac12}{8}\Bigr),\qquad\eps:=\frac\gamma8 .
\]
These choices exist: $B\uparrow1/c$ makes $1/B\downarrow c$, and $\theta\uparrow1$ makes $\theta(1-1/B)\uparrow1-1/B$. Also
$\eps\le(\theta-\frac12)/64<(2\theta-1)/(4\theta)$, and $B>2>2\theta$. By Lemmas~\ref{lem:MGRH} and~\ref{lem:M3},
Hypothesis~M gives GRH and $\APs(\theta;B)$.

Let $x$ be large, and let $k$ be an \emph{even} integer with $k=(\log x)^{1-1/A}(1+o(1))$. Put $Y:=x^{1/k}$, so that
$\lambda=\log Y=(\log x)^{1/A}(1+o(1))$ and $k=\lambda^{A-1}(1+o(1))$; put $y:=\lambda^{B}$ and $\eta:=Y^{-\gamma}$. Let $W$ be a
set of $\ell\le(\log x)^{c}$ nonzero integers with $|w|\le\exp((\log x)^{C})$ for every $w\in W$.

\emph{Sizes.} $\log m_W\le\log4+\ell(\log x)^{C}\le(\log x)^{C+1}=\lambda^{O(1)}$, and
$2^{\ell+1}=\exp(O((\log x)^{c}))=\exp(O(\lambda^{Ac}))=Y^{o(1)}$, since $Ac<1$.

\emph{Supply.} Lemma~\ref{lem:D3} gives $h$, $M=hL_y^{\odd}$ and $\cP_0$ with $N_0\ge Y^{\theta(1-1/B)-3\eps}$. Remove from $\cP_0$
the at most $\log_2m_W=\lambda^{O(1)}$ primes dividing $m_W$. The vector $((w/p))_{w\in W}$ takes at most $2^{\ell}$ values on the
others, so for some $e\in\{\pm1\}^{W}$ the set
$\cP:=\{p\in\cP_0:\ p\nmid m_W,\ (w/p)=e_w\ \text{for all }w\in W\}$ has
\[
N\ \ge\ \frac{N_0-\lambda^{O(1)}}{2^{\ell}}\ \ge\ Y^{\theta(1-1/B)-3\eps-o(1)}\ \ge\ Y^{1/2+5\gamma}
\]
elements, by the pigeonhole principle of \cite[Corollary~1.4]{AGP94}, since $\theta(1-1/B)-\frac12\ge8\gamma$ and
$3\eps<\gamma$. Its primes are $\equiv3\pmod4$ and prime to $m_W$, so $\cP\subseteq\cB(W,e)\cap(\sqrt Y,Y]$, and $\cB(W,e)\ne\emptyset$;
and $p-1\mid M$ for $p\in\cP$.

\emph{The hypotheses of Proposition~\ref{prop:ctrlbox}} with this $\cP$, $M$, $\eta$ and $R:=k$, which is even. We have
$K=15Y^{1+2\gamma}/(N\lambda)\le15Y^{1/2-3\gamma}\le15Y$, so $\kappa\le7\lambda$; $\omega_0\le2\log M/\lambda\le1+2C_\pi\lambda^{B-1}$;
and $\log D=\log M+\kappa\lambda\le(C_\pi+2)\lambda^{B}$, as $B>2$. Then:
(C1): $3\kappa+\omega_0=O(\lambda^{B-1})$, while $\eta N\ge Y^{1/2+4\gamma}$.
(C2$_W$): the left sides are $Y^{1/2+o(1)}$, $Y^{o(1)}$ and $Y^{o(1)}$, since $2^{\ell+1}=Y^{o(1)}$ and
$\log(3Dm_W)=\lambda^{O(1)}$; the right sides are $\eta^{2}N\ge Y^{1/2+3\gamma}$, $Y$ and $Y$.
(C3): $R=\lambda^{A-1+o(1)}\ge14\lambda\ge2\kappa$, as $A>2$; $n'\ge\frac34N$, so $\eta n'\ge\frac34Y^{1/2+4\gamma}\ge R$,
$4(3\kappa+\omega_0)R=\lambda^{O(1)}\le0.18n'$ and $R^{2}\le5\eta^{2}n'$.
(C4): the left side is at most $(C_\pi+3)\lambda^{B}$, and the right side is at least $\frac R2\cdot\frac{\gamma\lambda}2=
\frac\gamma4\lambda^{A}(1+o(1))$, with $A>B$. Also $Y\ge\max(X_0,16)$ and $\eta\le\frac14$.

\emph{Count.} Proposition~\ref{prop:ctrlbox}(b) gives at least $(n'/R)^{R-\kappa}/(10D(\kappa+1)\sqrt R)$ pairs $(B,I)$ with
$|B|+|I|=k$ and $n_{B,I}\equiv1\pmod{L'}$; distinct pairs give distinct integers. As $n'\ge\frac34N$, $\kappa=o(k)$ and
$\log(10D(\kappa+1)\sqrt R)=O(\lambda^{B})=o(k\lambda)$, the logarithm of their number is at least
$(\theta(1-1/B)-3\eps-o(1))k\lambda=(\theta(1-1/B)-3\eps-o(1))\log x$, and $\theta(1-1/B)-3\eps>1-c-\eps_0/2-0.04\eps_0>1-c-\eps_0$.

\emph{Each $n=n_{B,I}$ has the properties claimed.} It is squarefree with exactly $k\ge2$ prime factors, all in
$\cB(W,e)\cap(\sqrt Y,Y]$ (the primes of $\cP'$, and the $q_j$), so all $\equiv3\pmod4$; $n\le Y^{k}=x$; and every prime factor
$r$ has $r-1\mid L'\mid n-1$ by Proposition~\ref{prop:ctrlbox}(a). By Korselt's criterion \cite{Kor}, $n$ is a Carmichael
number. Let $w\in W$. No prime of $\cB(W,e)$ divides $m_W$, so $\gcd(w,n)=1$ (and $n\nmid w$), and $(w/p)=e_w$ for every
$p\mid n$. By Lemma~\ref{lem:agp}, applied to the base $w$, $n$ is a strong pseudoprime to the base $w$.

Every threshold above depends only on $c$, $C$ and $\eps_0$ (through $B$, $A$, $\theta$, $\gamma$ and the implied constants of
Hypothesis~M and of Section~\ref{sec:quoted}), and on $W$ only through the bounds for $\ell$ and $\log m_W$; so $x_0$ does
not depend on $W$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:least}]
Apply Theorem~\ref{thm:sets} with $C=1$ and $W:=\{1,2,\dots,\lfloor(\log x)^{c}\rfloor\}$. Every $n\le x$ it gives is a
strong pseudoprime to every base in $W$, and $(\log n)^{c}\le(\log x)^{c}$, so to every base $1\le a\le(\log n)^{c}$; by
Lemma~\ref{lem:euler} it is also an Euler pseudoprime to these bases.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:reliable}]
Let $W\subseteq[1,x]$ have at most $(\log x)^{1/2-\eps}$ elements. Theorem~\ref{thm:sets} with $c:=\frac12-\eps$ and $C:=1$
gives, for large $x$, a Carmichael number $n\le x$ prime to every $w\in W$ and a strong pseudoprime to every base in $W$.
So $n$ is an odd composite number up to $x$ with no witness in $W$, and $W$ is not reliable for $x$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:psi}]
Let $0<c<\frac12$, let $m$ be large, and let $x$ be given by $(\log x)^{c}=m$. Theorem~\ref{thm:sets} with $C=1$ and $W$ the
set of the first $m$ primes (each at most $2m\log m\le\exp(\log x)$ for large $m$) gives a Carmichael number $n\le x$ that is a
strong pseudoprime to each of the first $m$ prime bases. So $\log\psi_m\le\log x=m^{1/c}$ for large $m$, and $c\uparrow\frac12$
gives $\log\psi_m\le m^{2+o(1)}$.
\end{proof}

In Theorem~\ref{thm:sets} the box costs $2$ per base, whatever the size of the base, whereas the congruence device of
Lemma~\ref{lem:divbox} costs $\varphi(8\prod_{b\le B_0}b)=\ee^{(1+o(1))B_0}$, which grows with the size $B_0=p_m\sim m\log m$
of the largest base; this is why the proof of Corollary~\ref{cor:psi} bounds $\log\psi_m$ in terms of $m$ rather than of
$p_m$. The exponent is $2+o(1)$ either way, as $(m\log m)^{2+o(1)}=m^{2+o(1)}$.

\begin{remark}[The lower bound under GRH]\label{rem:psilower}
Under GRH, $\log\psi_m>(p_m/2)^{1/2}$. This follows at once from Bach's bound: under the extended Riemann hypothesis
``a composite number $m$ has a witness for its compositeness (in the sense of Miller or Solovay--Strassen) that is at most
$2\log^{2}m$'' \cite[p.~355; pp.~372--373]{Bach}, a consequence of his Theorem~2 \cite[p.~372]{Bach}, which concerns Dirichlet characters only, so that GRH in the sense of
Section~\ref{ss:hyp} suffices: ``Let $G$ be a
nontrivial subgroup of $\Z/(m)^{*}$ such that $n\in G$ for all positive $n<x$. Then $x<2(\log m)^{2}$.'' If $n$ is a strong
pseudoprime to each of the first $m$ primes, then no $p\le p_m$ divides $n$, and each of these primes is a strong liar, so an
Euler liar (Lemma~\ref{lem:euler}). The Euler liars of $n$ are closed under products, and every positive integer below
$p_{m+1}$ is a product of the first $m$ primes; so no positive integer below $p_{m+1}$ is a Solovay--Strassen witness for
$n$. Hence $p_{m+1}\le2\log^{2}n$, and $\log\psi_m\ge(p_{m+1}/2)^{1/2}>(p_m/2)^{1/2}$. Sorenson
and Webster state, from Bach's work, that the extended Riemann hypothesis implies $\psi_m\ge\exp(\sqrt{m/2})$ \cite[p.~2]{SW}.
We claim neither bound as new: the first is immediate from Bach's theorem, and the second is recorded for comparison.
Sharper inputs change the constant, not the exponent. Bach remarks that the constant $2$ of his Theorem~2 may be replaced
by $2/\log^{2}3=1.6570\ldots$ \cite[p.~374]{Bach}; the argument above then gives
$\log\psi_m>(\log3/\sqrt2)\,p_{m+1}^{1/2}=0.7768\ldots\,p_{m+1}^{1/2}$. Lamzouri, Li and Soundararajan prove, under GRH, that for
$q\ge3000$ and a proper subgroup $H$ of $(\Z/q\Z)^{\times}$ the least prime $\ell\nmid q$ not in $H$ satisfies
$\ell\le(\log q+B(q))^{2}$, with $B(q)=o(\log\log q)$ explicit \cite[Theorem~1.1]{LLS}. Take $q:=\psi_m$ with $m\ge2$, and
for $H$ the Euler liars of $\psi_m$, a subgroup that is proper \cite{SoSt} and contains every prime up to $p_m$, none of
which divides $\psi_m$ (Lemma~\ref{lem:euler}); then $\ell\ge p_{m+1}$, so $\log\psi_m\ge p_{m+1}^{1/2}-B(\psi_m)$. These two
deductions are ours; neither \cite{Bach} at p.~374 nor \cite{LLS} states a bound for $\psi_m$. Under GRH, Carneiro,
Milinovich, Quesada-Herrera and Ramos bound the least quadratic non-residue $n_p$ modulo a prime $p$ by
$\limsup_{p\to\infty}n_p/\log^{2}p\le0.7615$ \cite[Theorem~1]{CMQR}, a case of their Theorem~6, which bounds
asymptotically the least $n$ with $\chi(n)\ne0,1$ for a non-principal character $\chi$ of a fixed order modulo any $q$.
Applied to $\psi_m$, it would need a non-principal character of bounded order that is trivial on the Euler liars of
$\psi_m$, which we have not examined; so we do not deduce a bound for $\psi_m$ from it.
\end{remark}

\begin{remark}[Comparison with \cite{AGP94}]
Theorem~3 of \cite{AGP94} is unconditional and allows sets of integers of any size, with $|\mathcal W|$ up to
$(\log x)^{1/(3\log\log\log x)}=(\log x)^{o(1)}$; Theorem~\ref{thm:sets} is conditional on Hypothesis~M and needs
$|w|\le\exp((\log x)^{C})$, and allows $|W|$ up to $(\log x)^{1/2-\eps}$, with the count $x^{1-c-\eps}$ in place of
$x^{1/(35\log\log\log x)}$. The proof allows $W$ with $\sum_{w\in W}\log|w|\le Y^{\gamma}$, since $\log m_W$ enters only through
\eqref{eq:hypW} and $\omega(m_W)$; it does not allow arbitrary $W$, as the correction primes must lie in the box and be
equidistributed for the exceptional characters, which needs GRH for characters of conductor up to $D\,m_W$. The proof of
\cite[Theorem~3]{AGP94} needs no analytic input on the symbols $(w/\cdot)$: all the prime factors of its Carmichael numbers
come from the supply. Corollary~\ref{cor:reliable} is the conditional analogue of the remark of \cite[p.~4]{AGP94} after their
Theorem~4, for sets in $[1,x]$; the gap to the $\frac65\log x$ of \cite[Proposition~3.1]{AGP94} remains.
\end{remark}

%===========================================================================================
\section{Weaker hypotheses}\label{sec:weaker}

The proof of Theorem~\ref{thm:sets} uses Hypothesis~M, beyond GRH, only through the supply. With the box of the primes up to a
bound $B_0$ in place of a given set $W$, the same engine gives the following.

\begin{proposition}[The engine on a supply]\label{prop:engine}
Assume GRH. Let $B>2$, $\frac12<\beta\le1-1/B$ and $\eps_0>0$; put $\gamma:=\min(\eps_0/10,(\beta-\frac12)/8)$,
$\eps:=\gamma/8$ and $K_0:=8(C_\pi+3)/\gamma$. Suppose that for all large $Y$, with $\lambda:=\log Y$, there are an integer
$M\ge1$ and a set $\cP_0$ of $N_0\ge Y^{\beta-3\eps}$ primes in $(\sqrt Y,Y]$, all $\equiv3\pmod4$, with $p-1\mid M$ for
every $p\in\cP_0$, every prime factor of $M$ less than $\sqrt Y$, and $\log M\le\lambda+C_\pi\lambda^{B}$. Then for all
large $x$ there are at least $x^{\beta-\eps_0}$ Carmichael numbers $n$ with $x^{1/2}<n\le x$ that are strong pseudoprimes,
and Euler pseudoprimes, to every base $a$ with $1\le a\le c_1(\log n)^{1/B}\log\log n$, where
$c_1:=\gamma/(2B\log2\cdot K_0^{1/B})$.
\end{proposition}

\begin{proof}
Let $x$ be large, let $k$ be an even integer with $|k-K_0^{1/B}(\log x)^{1-1/B}|\le1$, and put $Y:=x^{1/k}$ and
$\eta:=Y^{-\gamma}$. Then $k\lambda=\log x$, $\lambda=K_0^{-1/B}(\log x)^{1/B}(1+o(1))$, $k=K_0\lambda^{B-1}(1+o(1))$ and
$\lambda^{B}=(1+o(1))\log x/K_0$. Take $M$ and $\cP_0$ as in the hypothesis.

\emph{The box.} Let $r:=\lfloor\gamma\lambda/\log2\rfloor$, let $B_0$ be the $(r-1)$th prime, and let $W$ be the set of the
$r-1$ primes up to $B_0$; so $\ell=r-1$, $2^{\ell+1}=2^{r}\le Y^{\gamma}$, $B_0=O(\lambda\log\lambda)<\sqrt Y$, and
$\log m_W\le\log4+\sum_{b\le B_0}\log b=O(\lambda\log\lambda)$. Every $p\in\cP_0$ exceeds $\sqrt Y>B_0$, so $p\nmid m_W$. The vector
$((b/p))_{b\in W}$ takes at most $2^{r-1}$ values on $\cP_0$; keep the most frequent, $e\in\{\pm1\}^{W}$, and let $\cP$ be the
set of $p\in\cP_0$ with $(b/p)=e_b$ for every $b\in W$. Then $N:=|\cP|\ge N_0/2^{r-1}\ge2N_0Y^{-\gamma}\ge Y^{\beta-3\eps-\gamma}
\ge Y^{1/2+6\gamma}$, as $\beta-\frac12\ge8\gamma$, and $\cP\subseteq\cB(W,e)\cap(\sqrt Y,Y]$.

\emph{The engine.} Apply Proposition~\ref{prop:ctrlbox} with $\cP$, $M$, $\eta$ and $R:=k$, which is even. We have
$K=15Y^{1+2\gamma}/(N\lambda)\le15Y^{1/2-4\gamma}\le15Y$, so $\kappa\le7\lambda$; $\omega_0\le2+2C_\pi\lambda^{B-1}$;
$\log D\le(C_\pi+2)\lambda^{B}$, as $B>2$; and $\log(3Dm_W)=O(\lambda^{B})$. (C1): $3\kappa+\omega_0=O(\lambda^{B-1})\le\eta N$.
(C2$_W$): the first left side is at most $Y^{1/2+\gamma+o(1)}$, while $\eta^{2}N\ge Y^{1/2+4\gamma}$; the second is at most
$882\lambda^{3}Y^{\gamma}\le Y$; the third is at most $Y^{\gamma+o(1)}\le Y$. (C3): $R=K_0\lambda^{B-1}(1+o(1))\ge14\lambda\ge2\kappa$,
as $B>2$; $n'\ge\frac34N$, so $\eta n'\ge\frac34Y^{1/2+5\gamma}\ge R$; $4(3\kappa+\omega_0)R=\lambda^{O(1)}\le0.18n'$ and
$R^{2}\le5\eta^{2}n'$. (C4): the left side is at most $(C_\pi+3)\lambda^{B}$; as $\kappa=o(R)$ and
$\log(1/\eta)-\log3\ge\gamma\lambda/2$, the right side is at least $\frac R2\cdot\frac{\gamma\lambda}2=\frac\gamma4\log x
=2(C_\pi+3)\lambda^{B}(1+o(1))$. This is where the constant $K_0$ in $k$ is used: with $k=\lambda^{B-1}(1+o(1))$ this
bound for the right side would be $\frac\gamma4\lambda^{B}(1+o(1))$, less than the bound for the left. Also
$Y\ge\max(X_0,16)$ and $\eta\le\frac14$.

\emph{Conclusion.} Proposition~\ref{prop:ctrlbox}(b) gives at least $(n'/R)^{R-\kappa}/(10D(\kappa+1)\sqrt R)$ squarefree
$n\equiv1\pmod{L'}$ with exactly $k$ prime factors, all in $\cB(W,e)\cap(\sqrt Y,Y]$, so $x^{1/2}<n\le x$; by
Proposition~\ref{prop:ctrlbox}(a) and Korselt's criterion they are Carmichael numbers, and distinct pairs of
Proposition~\ref{prop:ctrlbox}(b) give distinct integers. As $n'\ge\frac34N$, $R=\lambda^{O(1)}$ and $R-\kappa=k(1-o(1))$, the logarithm of the numerator is at
least $(\beta-3\eps-\gamma-o(1))k\lambda=(\beta-3\eps-\gamma-o(1))\log x$; the denominator costs a fixed power of $x$,
$\log(10D(\kappa+1)\sqrt R)\le(C_\pi+2)\lambda^{B}+O(\log\lambda)\le\frac\gamma8\cdot\frac{C_\pi+2}{C_\pi+3}(1+o(1))\log x
\le\frac\gamma8\log x$. So the logarithm of their number is at least $(\beta-\frac32\gamma-o(1))\log x\ge(\beta-\eps_0)\log x$
for large $x$, as $3\eps+\gamma+\frac\gamma8=\frac32\gamma\le\frac3{20}\eps_0$. Let $1\le a\le B_0$. Every prime factor of $a$ lies
in $W$, so for every $p\mid n$, $(a/p)=\prod_{b\in W}e_b^{v_b(a)}$, a value independent of $p$; and $a$ is prime to $n$. By
Lemmas~\ref{lem:agp} and~\ref{lem:euler}, $a$ is a strong liar and an Euler liar for $n$. Finally, by the prime number
theorem $B_0=(1+o(1))(\gamma/\log2)\lambda\log\lambda$; for $n\le x$ we have
$(\log n)^{1/B}\le(\log x)^{1/B}=K_0^{1/B}\lambda(1+o(1))$ and $\log\log n\le\log\log x=(B+o(1))\log\lambda$; so
$c_1(\log n)^{1/B}\log\log n\le\frac{\gamma}{2\log2}\lambda\log\lambda(1+o(1))\le B_0$ for large $x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:BL}]
$\theta(1-1/B)>\frac12$ and $\theta<1$ give $B>2$. Take $\beta:=\theta(1-1/B)$ and $\eps_0:=\eps$, and let $\gamma$ and the
$\eps$ of Proposition~\ref{prop:engine} be defined from them; that $\eps$ is $\gamma/8\le(\theta-\frac12)/64<(2\theta-1)/(4\theta)$,
and Lemma~\ref{lem:D3} gives, for all large $Y$, the $M$ and $\cP_0$ that Proposition~\ref{prop:engine} asks for (with
$\log M\le\lambda/2+C_\pi\lambda^{B}$). Proposition~\ref{prop:engine} gives the first statement, with a $c_1$ that depends
only on $\theta$, $B$ and $\eps$; as the integers it gives exceed $x^{1/2}$, $c_1(\log n)^{1/B}\log\log n>(\log n)^{1/B}$ for
large $x$. For the last statement, let $0<c<1-1/(2\theta)=(2\theta-1)/(2\theta)$ and take $B:=1/c$; then
$B>2\theta/(2\theta-1)$, so $\APs(\theta;B)$ holds and $\theta(1-1/B)>\frac12$, and the first statement gives
$w(n)>(\log n)^{1/B}=(\log n)^{c}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:U3}]
(a) Take $\beta:=1-1/B>\frac12$ and $\eps_0:=\eps$; Lemma~\ref{lem:VS3}, with its $c$ equal to three times the $\eps$ of
Proposition~\ref{prop:engine}, gives the supply, and $c_1$ depends only on $B$ and $\eps$. (b) Let $0<c<\frac12$ and $\eps>0$, and take $B:=1/c>2$; $\mathrm U_3$ gives $\VS_3(B)$, and (a) gives at least
$x^{1-1/B-\eps}=x^{1-c-\eps}$ Carmichael numbers $n\le x$, larger than $x^{1/2}$, that are strong pseudoprimes to every
base $a$ with $1\le a\le c_1(\log n)^{c}\log\log n$, and $c_1(\log n)^{c}\log\log n>(\log n)^{c}$ for large $x$.
\end{proof}

\begin{remark}[Hypothesis M and pair correlation]
Theorem~\ref{thm:BL} with Lemma~\ref{lem:M3}, for $B:=1/c$ and $\theta$ close to $1$, gives Corollary~\ref{cor:least}
again with the range $c_1(\log n)^{c}\log\log n$ in place of $(\log n)^{c}$, and the same count $x^{1-c-\eps}$. This is
not a stronger statement: Corollary~\ref{cor:least} at a slightly larger $c$, with a smaller $\eps$, implies it. Kandhil, Languasco and Moree prove that GRH and their pair-correlation Conjecture~2
\cite[p.~7]{KLM} imply the bound of Hypothesis~M uniformly for $1\le q\le x^{1-\eps}$ \cite[Theorem~4, p.~9]{KLM}. The proof
of Lemma~\ref{lem:M3} uses Hypothesis~M only for moduli $4d\le4Y^{\theta}$ with $\theta<1$; so GRH and that conjecture imply
$\APs(\theta;B)$ for every $\theta<1$ and $B>\max(1,2\theta)$, and hence, through Theorem~\ref{thm:setsBL}(b), the conclusion of
Theorem~\ref{thm:sets}.
\end{remark}

\subsection{A level of distribution with a power saving}\label{ss:BP}

For $\frac12<\theta<1$, $B>0$ and large $Y$ let $\cS(Y)$ be the set of odd squarefree $d\le Y^{\theta}$ with
$P^{+}(d)\le(\log Y)^{B}$; put $\pi_3(Y;d):=\#\{p\le Y:\ p\equiv3\ (4),\ p\equiv1\ (d)\}$ and $\pi_3(Y):=\#\{p\le Y:\ p\equiv3\ (4)\}$.

\begin{definition}\label{def:LD}
Let $\frac12<\theta<1$, $\sigma>0$ and $B>0$. $\LD(\theta;\sigma;B)$ is the statement: for all large $Y$,
\[
\sum_{d\in\cS(Y)}\Bigl|\pi_3(Y;d)-\frac{\pi_3(Y)}{\varphi(d)}\Bigr|\ \le\ Y^{1-\sigma}.
\]
For a fixed smooth function $v$ with $0\le v\le\mathbf 1_{[1/2,1]}$ and $\int v>0$, $\LDv(\theta;\sigma;B)$ is the statement: for
all large $Y$,
\[
\sum_{d\in\cS(Y)}\Bigl|\sum_{\substack{n\equiv1\ (d)\\ n\equiv3\ (4)}}\Lambda(n)v(n/Y)-\frac1{\varphi(d)}\sum_{\substack{(n,d)=1\\
n\equiv3\ (4)}}\Lambda(n)v(n/Y)\Bigr|\ \le\ Y^{1-\sigma}.
\]
\end{definition}

These have the shape of the estimates of Zhang, of Polymath \cite[Claim~2.3]{Poly} and of Stadlmann
\cite[Theorem~1]{Sta}, at a level $\theta>\frac12$ for moduli without large prime factors, restricted to a sparse family of
moduli and to the class $3\bmod4$, but with a power saving $Y^{-\sigma}$, where those estimates save a power of $\log Y$.
With a saving of a power of $\log Y$ only ($\sigma=0$), the theorem below gives nothing: the family $\cS(Y)\cap(T^{1-\eps},T]$
has only $T^{1-1/B+o(1)}$ members, and its main term $Y^{1-\theta/B+o(1)}$ is a power below $Y(\log Y)^{-A}$.

\begin{theorem}\label{thm:BP}
Assume GRH, and $\LD(\theta;\sigma;B)$ or $\LDv(\theta;\sigma;B)$ for some $\frac12<\theta<1$, $\sigma>0$ and $B$ with
$\theta/B<\min(\sigma,\theta-\frac12)$. Then for every $\eps_0>0$ the conclusion of Theorem~\ref{thm:BL} holds with these $\theta$ and $B$: for all large $x$ at
least $x^{\theta(1-1/B)-\eps_0}$ Carmichael numbers $n\le x$ are strong and Euler pseudoprimes to every base $a$ with
$1\le a\le c_1(\log n)^{1/B}\log\log n$, where $c_1>0$ depends only on $\theta$, $B$ and $\eps_0$. In particular, if $\LD(\theta;\sigma;B)$ or $\LDv(\theta;\sigma;B)$ holds for every
$B>\theta/\min(\sigma,\theta-\frac12)$, then $w(n)>(\log n)^{c}$ for infinitely many Carmichael numbers $n$, for every
$c<\min(\sigma,\theta-\frac12)/\theta$.
\end{theorem}

\begin{proof}
$\theta/B<\theta-\frac12$ gives $\theta(1-1/B)>\frac12$, hence $B>2$. Put $\beta:=\theta(1-1/B)$ and let $\gamma$, $\eps$ be as in
Proposition~\ref{prop:engine}; then $\eps<(2\theta-1)/(4\theta)$, so $\theta(1-\eps)>\frac12$. By
Proposition~\ref{prop:engine} it suffices to produce, for all large $Y$, an integer $h\le Y^{1-\theta(1-\eps)}<\sqrt Y$ and a set
of $N_0\ge Y^{\beta-3\eps}$ primes $p\in(\sqrt Y,Y]$, all $\equiv3\pmod4$, with $p-1=dh$ for some $d\in\cS(Y)$; then
$M:=h\prod_{3\le\ell\le y}\ell$ has $p-1\mid M$, every prime factor of $M$ is less than $\sqrt Y$, and $\log M\le\lambda+C_\pi y$.
Let $\cD_{\rm sf}:=\{d\in\cS(Y):\ T^{1-\eps}<d\le T\}$ and, for $d\in\cD_{\rm sf}$,
$\cR_d:=\{p\ \text{prime}:\ \sqrt Y<p\le Y,\ p\equiv1\ (d),\ p\equiv3\ (4)\}$.

(i) $|\cD_{\rm sf}|\ge T^{1-1/B-o(1)}$: the products of $k:=\lfloor\log T/\log y\rfloor$ distinct primes of $(y/2,y]$ lie in
$((y/2)^{k},y^{k}]\subseteq(T^{1-\eps},T]$ for large $Y$ (as $2^{k}y=T^{o(1)}$), and there are at least
$((\pi(y)-\pi(y/2))/k)^{k}\ge(y/(3\theta\lambda))^{k}$ of them, whose logarithm is $k((B-1)\log\lambda-O(1))=(1-1/B-o(1))\log T$.

(ii) A lower bound for $\sum_{d\in\cD_{\rm sf}}|\cR_d|$. \emph{Under $\LD$:} $\sum_{d\in\cD_{\rm sf}}\pi_3(Y)/\varphi(d)\ge
|\cD_{\rm sf}|Y/(3T\log Y)\ge Y^{1-\theta/B-o(1)}$, against the error $Y^{1-\sigma}$ of $\LD$; as $\sigma>\theta/B$, the error is
at most a quarter of this main term for large $Y$. The primes $p\le\sqrt Y$ contribute at most
$\sum_d(\sqrt Y/d+1)\le|\cD_{\rm sf}|(\sqrt YT^{-(1-\eps)}+1)$, at most a quarter as well, as $\theta<1$. So
$\sum_{d\in\cD_{\rm sf}}|\cR_d|\ge|\cD_{\rm sf}|Y/(7T\log Y)$.

\emph{Under $\LDv$:} for $d\in\cD_{\rm sf}$ put
\[
\Psi(d):=\sum_{n\equiv1\ (d),\ n\equiv3\ (4)}\Lambda(n)v(n/Y),\qquad\Psi^{*}(d):=\sum_{(n,d)=1,\ n\equiv3\ (4)}\Lambda(n)v(n/Y).
\]
(a) As $\Lambda,v\ge0$,
$\Psi^{*}(d)\ge\sum_{p\equiv3\ (4),\ p\nmid d}(\log p)v(p/Y)$; the prime number theorem for the class $3\bmod4$ and partial
summation with the fixed smooth $v$ give $\sum_{p\equiv3\ (4)}(\log p)v(p/Y)=(\frac12+o(1))Y\int v$, and the primes dividing $d$
remove at most $\omega(d)\log Y\le(\log Y)^{2}$; so $\Psi^{*}(d)\ge Y\int v/3$ for large $Y$, uniformly in $d$. (b) By
$\varphi(d)\le T$, (a) and (i),
\[
\sum_{d\in\cD_{\rm sf}}\frac{\Psi^{*}(d)}{\varphi(d)}\ \ge\ \frac{|\cD_{\rm sf}|\,Y\int v}{3T}\ \ge\ Y^{1-\theta/B-o(1)},
\]
and $\LDv$, used only through its lower half on $\cD_{\rm sf}\subseteq\cS(Y)$, gives
$\sum_{d}\Psi(d)\ge\sum_d\Psi^{*}(d)/\varphi(d)-Y^{1-\sigma}\ge|\cD_{\rm sf}|Y\int v/(4T)$ for large $Y$, as $\sigma>\theta/B$.
(c) Split $\Psi(d)$ into the
terms $n=p$ and the terms $n=p^{j}$, $j\ge2$. As $v(p/Y)\ne0$ forces $Y/2\le p\le Y$ and $Y/2>\sqrt Y$, the primes counted lie
in $\cR_d$, and their part of $\Psi(d)$ is at most $|\cR_d|\log Y$. A prime power $p^{j}\equiv3\pmod4$ with $j\ge2$ has $p$ odd
and $j$ odd, so $j\ge3$ and $p\le Y^{1/3}$; there are at most $\sum_{3\le j\le\log_2Y}Y^{1/j}\le Y^{1/3}+Y^{1/4}\log_2Y\le2Y^{1/3}$
such $n\le Y$ (for large $Y$), each of weight at most $\log Y$, so their part of $\Psi(d)$ is at most $2Y^{1/3}\log Y$. If
$\theta<\frac23$, then $2Y^{1/3}\log Y\le Y\int v/(8T)$ for large $Y$, and so
$\sum_{d\in\cD_{\rm sf}}|\cR_d|\ge|\cD_{\rm sf}|Y\int v/(8T\log Y)$. If $\frac23\le\theta<1$, count the prime powers in the
class: for fixed $j\ge3$, $p^{j}\equiv1\pmod d$ puts $p$ in one of at most $\prod_{\ell\mid d}\gcd(j,\ell-1)\le j^{\omega(d)}$
classes modulo $d$ ($d$ squarefree, each $(\Z/\ell\Z)^{\times}$ cyclic), and as $Y^{1/j}\le Y^{1/3}<T^{1-\eps}<d$ there are at most
$2j^{\omega(d)}$ such $p$. Since $\omega(d)\le(1+o(1))\log T/\log\log T$, $J_0^{\omega(d)}=Y^{o(1)}$ for every fixed $J_0$; the
$j\le J_0$ give $Y^{o(1)}$ prime powers and the $j>J_0$ at most $Y^{1/J_0}\log_2Y$. So the prime-power part of $\Psi(d)$ is
$Y^{o(1)}$, below $Y\int v/(8T)$ for every $\theta<1$, and the same lower bound for $\sum_d|\cR_d|$ follows.

(iii) Lemma~\ref{lem:pigeon} with $T_0:=T^{1-\eps}$ gives $h\le Y/T_0=Y^{1-\theta(1-\eps)}<\sqrt Y$ and
\[
N_0\ \ge\ \frac{T_0}{Y}\sum_{d\in\cD_{\rm sf}}|\cR_d|\ \ge\ \frac{T^{-\eps}|\cD_{\rm sf}|\min(1,\int v)}{8\log Y}\ \ge\
Y^{\theta(1-1/B)-2\eps-o(1)}\ \ge\ Y^{\beta-3\eps}
\]
primes $p=dh+1\in\cR_d$, $d\in\cD_{\rm sf}$ (with $\int v:=1$ under $\LD$). Each $d$ is odd, squarefree and $y$-smooth, so
$p-1=dh\mid h\prod_{3\le\ell\le y}\ell=M$; and $\log M\le\lambda+C_\pi y$.

For the last statement, let $0<c<\min(\sigma,\theta-\frac12)/\theta$ and take $B:=1/c$; then
$\theta/B<\min(\sigma,\theta-\frac12)$, the integers produced exceed $x^{1/2}$, and so
$c_1(\log n)^{1/B}\log\log n>(\log n)^{c}$ for large $x$.
\end{proof}

\subsection{Sets of bases under weaker hypotheses}\label{ss:setsBL}

The proof of Theorem~\ref{thm:sets} uses Hypothesis~M only to obtain GRH and $\APs$; so it also runs under the
hypotheses of Theorem~\ref{thm:BL} and Corollary~\ref{cor:U3}, with a smaller range for $|W|$ and a smaller count.

\begin{theorem}[Sets of bases under weaker hypotheses]\label{thm:setsBL}
Assume GRH.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Assume $\APs(\theta;B)$ for some $\frac12<\theta<1$ and $B$ with $\theta(1-1/B)>\frac12$. Let $0<c<1/B$, $C>0$ and
$\eps>0$. There is $x_0$ such that for every $x\ge x_0$ and every set $W$ of at most $(\log x)^{c}$ nonzero integers,
each of absolute value at most $\exp((\log x)^{C})$, there are at least $x^{\theta(1-1/B)-\eps}$ Carmichael numbers
$n\le x$ such that every $w\in W$ is prime to $n$ and $n$ is a strong pseudoprime to the base $w$. These $n$ have an
even number of prime factors, all $\equiv3\pmod4$.
\item Let $\frac12<\theta<1$. If $\APs(\theta;B)$ holds for every $B>2\theta/(2\theta-1)$, then the conclusion of
\textup{(a)} holds for every
$0<c<1-1/(2\theta)$, with $x^{\theta(1-c)-\eps}$ in place of $x^{\theta(1-1/B)-\eps}$.
\item If $\VS_3(B)$ holds for some $B>2$, then the conclusion of \textup{(a)} holds for every $0<c<1/B$, with
$x^{1-1/B-\eps}$ in place of $x^{\theta(1-1/B)-\eps}$. If $\mathrm{U}_3$ holds, then the conclusion of
Theorem~\ref{thm:sets} holds.
\item Under the hypotheses of \textup{(a)} on $\theta$ and $B$, for every $\eps>0$ there is $c_1>0$, depending only on $\theta$, $B$ and
$\eps$, with the following property: for every $C>0$ there is $x_0$ such that for every $x\ge x_0$ and every set $W$ of at
most $c_1(\log x)^{1/B}$ nonzero integers, each of absolute value at most $\exp((\log x)^{C})$, there are at least
$x^{\theta(1-1/B)-\eps}$ Carmichael numbers $n\le x$ such that every $w\in W$ is prime to $n$ and $n$ is a strong
pseudoprime to the base $w$; these $n$ have an even number of prime factors, all $\equiv3\pmod4$. If $\VS_3(B)$ holds for
some $B>2$, the same holds with $x^{1-1/B-\eps}$ in place of $x^{\theta(1-1/B)-\eps}$ and $c_1$ depending only on $B$ and
$\eps$.
\end{enumerate}
\end{theorem}

With Lemmas~\ref{lem:MGRH} and~\ref{lem:M3}, part~(b) for every $\theta<1$ gives Theorem~\ref{thm:sets} again. At one
pair $(\theta,B)$ the range is $c<1/B$, which is less than $1-1/(2\theta)$: the box costs a factor $2^{|W|+1}$, which
the proof keeps at $Y^{o(1)}$, at the scale $Y$ of the construction, and the Cauchy step, against a Korselt modulus of size $\exp((\log Y)^{B}(1+o(1)))$, needs $\log x\gg(\log Y)^{B}$; the
proof of~(a) takes $\log Y=(\log x)^{1/A}$ with $A>B$, so that $(\log x)^{c}=o(\log Y)$. (With a constant factor more prime
factors the scale $\log Y\asymp(\log x)^{1/B}$ is possible, as in the proof of Proposition~\ref{prop:engine}, but then a box
of $(\log x)^{1/B}$ bases costs a fixed power of $Y$.)
Part~(d) reaches $c=1/B$ itself, with a constant: there the box costs a fixed power $Y^{\gamma/2}$ of the scale, and
the number of prime factors is a large constant times $(\log x)^{1-1/B}$, so that the Cauchy step holds with $A=B$; the
factor $D$ that the Fourier step loses is then a fixed power of $x$, which the constant keeps below $x^{\eps}$. With $W=\{1,\dots,\lfloor c_1(\log x)^{1/B}\rfloor\}$ it gives $w(n)>c_1(\log n)^{1/B}$; for the initial segments of the
bases Theorem~\ref{thm:BL} gives more at the same pair $(\theta,B)$, every base up to $c_1'(\log n)^{1/B}\log\log n$ with
the constant $c_1'>0$ of Theorem~\ref{thm:BL}, since its box, of the primes up to $B_0$, costs a factor $2$ per prime
rather than per base. The
bases may be as large as in Theorem~\ref{thm:sets}: they enter only through the box (the removal of the primes
dividing $m_W$, the pigeonhole, and the characters of the box, under GRH), and not through $\APs$.

\begin{corollary}\label{cor:reliableBL}
Assume GRH, and $\APs(\theta;B)$ for some $\frac12<\theta<1$ and every $B>2\theta/(2\theta-1)$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every $0<c<1-1/(2\theta)$ and $\eps>0$ and all large $x$ there are at least $x^{\theta(1-c)-\eps}$ Carmichael
numbers $n\le x$ that are strong pseudoprimes, and Euler pseudoprimes, to every base $a$ with $1\le a\le(\log n)^{c}$;
\item for every $0<\eps<1-1/(2\theta)$ and all large $x$, every set $W\subseteq[1,x]$ of integers that is reliable for
$x$ has more than $(\log x)^{1-1/(2\theta)-\eps}$ elements;
\item $\log\psi_m\le m^{2\theta/(2\theta-1)+o(1)}$ as $m\to\infty$.
\end{enumerate}
Under GRH and $\mathrm{U}_3$, Corollaries~\ref{cor:least}, \ref{cor:reliable} and~\ref{cor:psi} hold.
\end{corollary}

Parts~(i) and~(iii) also follow from Theorem~\ref{thm:BL} (part~(i) with $c_1(\log n)^{c}\log\log n$ in place of
$(\log n)^{c}$, taking $B:=1/c$, which part~(i) at a slightly larger $c$ already implies); part~(ii),
which concerns arbitrary sets of bases, needs Theorem~\ref{thm:setsBL}.

\begin{proof}[Proof of Theorem~\ref{thm:setsBL}]
The proof of Theorem~\ref{thm:sets} uses Hypothesis~M at one point: through Lemmas~\ref{lem:MGRH} and~\ref{lem:M3} it
gives GRH and $\APs(\theta;B)$ for the pair $(\theta,B)$ chosen there. From ``Let $x$ be large'' on, it uses GRH,
Lemma~\ref{lem:D3} for that pair, and of the parameters only that $B>2$, $\theta(1-1/B)>\frac12$ and $B<A<1/c$ (so
$A>2$), with $\gamma$ and $\eps$ defined from them as there, and, in its paragraph \emph{Count}, that
$\theta(1-1/B)-3\eps>1-c-\eps_0$. We run it with the given pair.

(a) Let $0<c<1/B$, $C>0$ and $\eps_0>0$. As $\theta<1$, $\theta(1-1/B)>\frac12$ gives $B>2$. Put $A:=(B+1/c)/2$, so that
$2<B<A<1/c$, and $\gamma:=\min(\eps_0/10,(\theta(1-1/B)-\frac12)/8)$ and $\eps:=\gamma/8$; then
$\eps\le(\theta-\frac12)/64<(2\theta-1)/(4\theta)$, so Lemma~\ref{lem:D3} applies with this $\eps$. The paragraphs
\emph{Sizes}, \emph{Supply}, \emph{The hypotheses of Proposition~\ref{prop:ctrlbox}} and \emph{Each $n=n_{B,I}$ has the
properties claimed} of that proof then hold as written: they use $Ac<1$ (for $2^{\ell+1}=Y^{o(1)}$), $A>2$ (in (C3)),
$A>B$ (in (C4)), $B>2$ (for $\log D\le(C_\pi+2)\lambda^{B}$), $\theta(1-1/B)-\frac12\ge8\gamma$ and $3\eps<\gamma$ (for
$N\ge Y^{1/2+5\gamma}$), and Lemma~\ref{lem:D3}. The paragraph \emph{Count} gives at least $x^{\theta(1-1/B)-3\eps-o(1)}$
Carmichael numbers with these properties, and $3\eps\le3\eps_0/80<\eps_0$. The thresholds depend on $\theta$, $B$, $c$,
$C$ and $\eps_0$, on $Y_{\theta,B}(\eps)$ of Definition~\ref{def:APs} and on the constants of Section~\ref{sec:quoted},
and on $W$ only through the bounds for $\ell$ and $\log m_W$; so $x_0$ does not depend on $W$.

(b) Let $0<c<1-1/(2\theta)$, $C>0$ and $\eps>0$, and choose $B$ with $c<1/B<\min(1-1/(2\theta),\,c+\eps/(2\theta))$. Then
$B>2\theta/(2\theta-1)$, so $\APs(\theta;B)$ holds and $\theta(1-1/B)>\frac12$; $c<1/B$; and
$\theta(1-1/B)>\theta(1-c)-\eps/2$. Part~(a) with $\eps/2$ in place of $\eps$ gives at least
$x^{\theta(1-1/B)-\eps/2}\ge x^{\theta(1-c)-\eps}$ Carmichael numbers.

(c) In the proof of (a), replace $\theta(1-1/B)$ by $1-1/B$, which exceeds $\frac12$ as $B>2$, and Lemma~\ref{lem:D3} by
Lemma~\ref{lem:VS3} with its $c$ equal to $3\eps$: it gives $N_0\ge Y^{1-1/B-3\eps}$ primes $p\in(\sqrt Y,Y]$, all
$\equiv3\pmod4$, with $p-1\mid M:=2L_y^{\odd}$, every prime factor of $M$ at most $y$, and $\log M\le1+C_\pi y$, which is all
that the proof uses of the supply. For the second statement let $0<c<\frac12$, $C>0$ and $\eps>0$, choose $B$ with
$c<1/B<\min(\frac12,\,c+\eps/2)$, and apply the first with $\eps/2$ in place of $\eps$: the count is at least
$x^{1-1/B-\eps/2}\ge x^{1-c-\eps}$.

(d) We run the proof of~(a) with $A:=B$ and with a number of prime factors larger by a constant factor; the paragraphs
\emph{Sizes}, \emph{Supply}, (C4) and \emph{Count} change. Let $\eps_0>0$, put $\beta:=\theta(1-1/B)$ (under $\VS_3(B)$,
$\beta:=1-1/B$), and
\[
\gamma:=\min\Bigl(\frac{\eps_0}{10},\ \frac{\beta-\frac12}8\Bigr),\qquad\eps:=\frac\gamma8,\qquad
K_0:=\frac{8(C_\pi+3)}{\gamma},\qquad c_1:=\frac{\gamma}{4\log2\cdot K_0^{1/B}} ;
\]
so $c_1$ depends only on $\theta$, $B$ and $\eps_0$ (under $\VS_3(B)$, only on $B$ and $\eps_0$). As in~(a), $B>2$ and
$\eps<(2\theta-1)/(4\theta)$. Let $x$ be large, let $k$ be an even integer with $|k-K_0^{1/B}(\log x)^{1-1/B}|\le1$, and
put $Y:=x^{1/k}$, $\lambda:=\log Y$, $y:=\lambda^{B}$ and $\eta:=Y^{-\gamma}$. Then $k\lambda=\log x$,
$\lambda=K_0^{-1/B}(\log x)^{1/B}(1+o(1))$, $k=K_0\lambda^{B-1}(1+o(1))$ and $\lambda^{B}=(1+o(1))\log x/K_0$. Let $W$ be a
set of $\ell\le c_1(\log x)^{1/B}$ nonzero integers with $|w|\le\exp((\log x)^{C})$ for every $w\in W$.

\emph{Sizes.} $\log m_W\le\log4+\ell(\log x)^{C}=\lambda^{O(1)}$, as $\log x=O(\lambda^{B})$; and
$(\ell+1)\log2\le c_1K_0^{1/B}\log2\cdot\lambda(1+o(1))+\log2=\frac\gamma4\lambda(1+o(1))+\log2\le\frac\gamma2\lambda$, so
$2^{\ell+1}\le Y^{\gamma/2}$, in place of $2^{\ell+1}=Y^{o(1)}$.

\emph{Supply.} As in~(a), Lemma~\ref{lem:D3} (under $\VS_3(B)$, Lemma~\ref{lem:VS3} with its $c$ equal to $3\eps$) gives
$N_0\ge Y^{\beta-3\eps}$; after the removal of the primes dividing $m_W$ and the pigeonhole,
$N\ge(N_0-\lambda^{O(1)})/2^{\ell}\ge Y^{\beta-3\eps-\gamma/2-o(1)}\ge Y^{1/2+6\gamma}$, as $\beta-\frac12\ge8\gamma$ and
$3\eps+\frac\gamma2=\frac78\gamma$.

\emph{The hypotheses of Proposition~\ref{prop:ctrlbox}}, with $R:=k$, which is even. As in the proof of
Theorem~\ref{thm:sets}, $K=15Y^{1+2\gamma}/(N\lambda)\le15Y^{1/2-4\gamma}\le15Y$, so $\kappa\le7\lambda$;
$\omega_0\le1+2C_\pi\lambda^{B-1}$; and $\log D\le(C_\pi+2)\lambda^{B}$. (C1): $3\kappa+\omega_0=O(\lambda^{B-1})$, while
$\eta N\ge Y^{1/2+5\gamma}$. (C2$_W$): the left sides are at most $Y^{1/2+\gamma/2+o(1)}$, $882\lambda^{3}Y^{\gamma/2}$ and
$Y^{\gamma/2+o(1)}$; the right sides are $\eta^{2}N\ge Y^{1/2+4\gamma}$, $Y$ and $Y$. (C3): $R=K_0\lambda^{B-1}(1+o(1))\ge
14\lambda\ge2\kappa$, as $B>2$; $n'\ge\frac34N$, so $\eta n'\ge\frac34Y^{1/2+5\gamma}\ge R$; $4(3\kappa+\omega_0)R=\lambda^{O(1)}\le
0.18n'$ and $R^{2}\le5\eta^{2}n'$. (C4): the left side is at most $(C_\pi+3)\lambda^{B}$; as $\kappa=o(R)$ and
$\log(1/\eta)-\log3\ge\gamma\lambda/2$, the right side is at least
$\frac R2\cdot\frac{\gamma\lambda}2=\frac\gamma4\log x=2(C_\pi+3)\lambda^{B}(1+o(1))$. This is where the constant $K_0$ is
used: with $k=\lambda^{B-1}(1+o(1))$ the right side would be $\frac\gamma4\lambda^{B}(1+o(1))$, less than the left. Also
$Y\ge\max(X_0,16)$ and $\eta\le\frac14$.

\emph{Count.} Proposition~\ref{prop:ctrlbox}(b) gives at least $(n'/R)^{R-\kappa}/(10D(\kappa+1)\sqrt R)$ pairs $(B,I)$
with $|B|+|I|=k$ and $n_{B,I}\equiv1\pmod{L'}$, and distinct pairs give distinct integers; by the paragraph \emph{Each
$n=n_{B,I}$ has the properties claimed} of the proof of Theorem~\ref{thm:sets}, these are Carmichael numbers $n\le x$ with
the properties stated in~(d). As $n'\ge\frac34N$, $R=\lambda^{O(1)}$ and $R-\kappa=k(1-o(1))$, the logarithm of the
numerator is at least $(\beta-\frac78\gamma-o(1))k\lambda=(\beta-\frac78\gamma-o(1))\log x$. Unlike in~(a), the
denominator costs a fixed power of $x$: $\log(10D(\kappa+1)\sqrt R)\le(C_\pi+2)\lambda^{B}+O(\log\lambda)
\le\frac\gamma8\cdot\frac{C_\pi+2}{C_\pi+3}(1+o(1))\log x\le\frac\gamma8\log x$. So there are at least
$x^{\beta-\gamma-o(1)}\ge x^{\beta-\eps_0}$ of them, as $\gamma\le\eps_0/10$. The thresholds depend on $\theta$, $B$, $C$ and
$\eps_0$, on $Y_{\theta,B}(\eps)$ of Definition~\ref{def:APs} (under $\VS_3(B)$, on the threshold of $\VS_3(B)$) and on the
constants of Section~\ref{sec:quoted}, and on $W$ only through the bounds for $\ell$ and $\log m_W$; so $x_0$ does not
depend on $W$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:reliableBL}]
These are the proofs of Corollaries~\ref{cor:least}, \ref{cor:reliable} and~\ref{cor:psi}, with
Theorem~\ref{thm:setsBL}(b) in place of Theorem~\ref{thm:sets}: for (ii) take $c:=1-1/(2\theta)-\eps$; for (iii) let
$c\uparrow1-1/(2\theta)$, so that $1/c\downarrow2\theta/(2\theta-1)$. Under GRH and $\mathrm{U}_3$, use
Theorem~\ref{thm:setsBL}(c) in the same way.
\end{proof}

At one pair $(\theta,B)$ the exponent $\theta(1-1/B)$ of the count in Theorem~\ref{thm:setsBL}(a) is the most that this
run gives.
The primes of the supply of Lemma~\ref{lem:D3} are $dh+1$ with one $h$ and $d\mid L_y$, $d\le T$; so there are at most
$\#\{d\mid L_y:\ d\le T\}\le T^{1-1/B+o(1)}$ of them, by Proposition~\ref{prop:rankin}(i) with $\log L_y\le C_\pi y$, and
the integers produced, products of $k$ of them and of the $\kappa$ correction primes, number at most
$(N+\kappa)^{k}\le x^{\theta(1-1/B)+o(1)}$.

%===========================================================================================
\section{GRH alone}\label{sec:grh}

\subsection{The estimate}

We use the notation of Polymath \cite{Poly}: for a coefficient sequence $\alpha$, an integer $q\ge1$ and a class $a$ prime
to $q$, $\Delta(\alpha;a\,(q)):=\sum_{n\equiv a\,(q)}\alpha(n)-\varphi(q)^{-1}\sum_{(n,q)=1}\alpha(n)$; for a set $I$ of primes,
$S_I$ is the set of squarefree integers with all prime factors in $I$ and, if $I$ is bounded (the bound may depend on
$x$), $P_I$ is the product of its primes \cite[Definition~2.2]{Poly}; $D^{(i)}(y)$ is the set of $i$-tuply $y$-densely
divisible integers and $D_I^{(i)}(y):=S_I\cap D^{(i)}(y)$ \cite[Definition~2.1, (2.2)]{Poly}. Every $y$-smooth integer is
$i$-tuply $y$-densely divisible \cite[Lemma~2.10(iii)]{Poly}. We write $X\lessapprox Y$ for $X\ll x^{o(1)}Y$, and all implied
constants depend only on fixed quantities \cite[Definition~1.2]{Poly}.

\begin{theorem}\label{thm:levelfull}
Assume GRH. Let $0<\varpi<\frac1{168}$, $\frac16<s\le\frac14$ with $s>2\varpi$, and $\delta,\eps,c>0$ with $c>3\eps$ and
\begin{equation}\label{eq:epsconds}
\begin{gathered}
17\varpi+\tfrac72\delta+\tfrac{29}2\eps+\tfrac52c<\tfrac14,\qquad 10\varpi+3\delta+13\eps+c<\tfrac12,\\
56\varpi+16\delta+4s+69\eps<1,\qquad 16\varpi+6\delta+2s+26\eps<1 .
\end{gathered}
\end{equation}
Let $v$ be a fixed smooth function supported in $[1,2]$, $\xi\in\{1,\chi_4\}$, $I$ a bounded set of odd primes (which may vary
with $x$, as in \cite[Claim~2.3]{Poly}), and $a$ an integer prime to $P_I$. Then
\[
\sum_{\substack{d\le x^{1/2+2\varpi}\\ d\in D_I^{(2)}(x^{\delta})}}\bigl|\Delta(\Lambda\xi v(\cdot/x);a\,(d))\bigr|\ \lessapprox\ x^{1-\sigma_0},
\qquad\sigma_0:=\min\Bigl(\frac\eps2,\frac\eta6,2s-4\varpi\Bigr),\quad\eta:=\frac{\frac12-s}{12},
\]
with an implied constant that depends only on $\varpi$, $s$, $\delta$, $\eps$, $c$ and $v$, so uniformly in $I$ and $a$.
\end{theorem}
(The parameter $c$ here is the boundary between the Type~I and Type~II ranges, as in \cite[(2.9), (2.11)]{Poly}; it is
not the exponent $c$ of Theorem~\ref{thm:GRH}.)

\begin{proof}[Proof of Theorem~\ref{thm:level} from Theorem~\ref{thm:levelfull}]
Let $0<\varpi<\frac1{168}$ and $\sigma<(\frac13-56\varpi)/138$. Take $s$ slightly above $\frac16$, $\delta$ small, $c$
slightly above $3\eps$ and $\eps$ slightly below $(\frac13-56\varpi)/69$, with $\eps>2\sigma$. Then the third condition of
\eqref{eq:epsconds} holds; the first reads $17\varpi+22\eps<\frac14$ in the limit, and holds as $17\varpi+22\eps<17/168+22/207<\frac14$;
the other two hold with room; and $\sigma_0=\eps/2$, as $\eta/6$ tends to $1/216>\eps/2$ and $2s-4\varpi>\frac13-\frac4{168}$. So
Theorem~\ref{thm:levelfull} gives the bound $x^{1-\eps/2+o(1)}\ll x^{1-\sigma}$. Take for $I$ the odd primes up to $x^{\delta}$ and
$a=1$: every odd squarefree $d$ with all prime factors at most $x^{\delta}$ lies in $S_I$ and is $x^{\delta}$-smooth, hence lies in
$D_I^{(2)}(x^{\delta})$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:levelfull}}\label{ss:prooflevel}

We follow the proof of \cite[Theorem~2.4(ii)]{Poly}, which is the case $i=2$ of \cite[Claim~2.3]{Poly} for
$168\varpi+48\delta<1$ and which uses no result of Deligne, and list what changes. That proof reduces \cite[Claim~2.3]{Poly}, by
the Heath-Brown identity and a combinatorial lemma \cite[Lemma~2.7]{Poly}, to Type~0, Type~I and Type~II estimates (with
$\sigma=s>\frac16$ no Type~III estimate is needed \cite[Lemma~2.7]{Poly}); the Type~I$^{(2)}$ estimate \cite[Theorem~2.8(ii)]{Poly}
covers $x^{1/2-s}\lessapprox N\lessapprox x^{1/2-2\varpi-c}$ and the Type~II estimate \cite[Theorem~2.8(iv)]{Poly} covers
$N\gtrapprox x^{1/2-2\varpi-c}$. The exponential-sum estimates behind these \cite[Theorem~5.8, Propositions~5.10--5.13]{Poly}
already carry power savings ($x^{-\eps}$, $x^{-2\eps}$), and Theorem~5.8 there is stated for every $q_0\in S_I$ \cite[(5.31), p.~50]{Poly}, and its proofs treat every
$q_0\ge1$ \cite[(5.32), p.~51]{Poly}; the Type~0 estimate saves $x^{-(2s-4\varpi)}$. The saving $\log^{-A}x$ of \cite[(2.3)]{Poly} enters in four
places only, and we treat each.

\emph{1. The finer-than-dyadic partition} \cite[Section~3, pp.~17--19]{Poly}, with ratio $1+\log^{-A_0}x$, whose boundary terms
cost $x\log^{-A_0+O(1)}x$. This is a combinatorial loss. We put the fixed smooth weight $v(n/x)$ on $\Lambda\xi$ in place of
$\mathbf 1_{[x,2x]}$, use a dyadic partition, and keep only the tuples of scales $N_1,\dots,N_{2j}$ of the Heath-Brown identity with
$N_1\cdots N_{2j}\asymp x$ (the others vanish, as $v(n/x)=0$); then, for each such tuple, we separate $n_1\cdots n_{2j}$ from
$v(n_1\cdots n_{2j}/x)$ by Mellin inversion of $v$, truncated at $|t|\le x^{\eps_1}$ (error $x^{-100}$), so that each piece carries a
factor $n_i^{-it}$. The pieces are then complex, while the coefficient sequences of \cite[Definition~2.5]{Poly} are real; we split
each convolution into four real ones, whose factors keep the Siegel--Walfisz property, since $\Delta(\bar\beta;a\,(q))$ is the
conjugate of $\Delta(\beta;a\,(q))$. The smooth pieces now have derivative bounds $x^{j\eps_1}N^{-j}$, which costs $x^{O(\eps_1)}$
in the Type~0 estimate (compare \cite[Remark~4.10]{Poly}) and nothing in the Type~I and Type~II estimates, which take arbitrary
coefficient sequences and arbitrary smooth majorants. We take $\eps_1$ below every saving below.

\emph{2. The Siegel--Walfisz property} \cite[Definition~2.5(ii), Lemma~3.4(iii), pp.~19--20]{Poly}, obtained there from the
Siegel--Walfisz theorem for the M\"obius function. Under GRH, for a M\"obius piece at scale $N_k$,
\[
\sum_{\substack{n\equiv a'\,(q)\\(n,r)=1}}\mu(n)\psi_{N_k}(n)n^{-it}-(\text{expected term})\ \ll\ N_k^{1/2+o(1)}(qr(1+|t|))^{o(1)}
\qquad(q\le N_k),
\]
by Mellin inversion and the bound $|1/L(s,\chi)|\ll q(\chi,s)^{\eps}$ on $\re s\ge\frac12+\eps$, a consequence of GRH
\cite[p.~116, the display after Theorem~5.19]{IK} (for an imprimitive character, or with the condition $(n,r)=1$, the Euler
factors at the primes dividing $qr$ cost at most $3.5^{\omega(qr)}=x^{o(1)}$). A smooth piece $\psi_N$, or $\chi_4\psi_N$, is handled by
Poisson summation (modulo $4q$ with $q$ odd in the second case: the main term vanishes and the dual sum carries a factor
$\chi_4(h)$), unconditionally and with any power saving for conductors below $N x^{-2\eps_1}$; with the condition $(n,e)=1$, write
$\mathbf 1_{(n,e)=1}=\sum_{g\mid(n,e)}\mu(g)$, apply Poisson summation to the terms with $g\le Nx^{-3\eps_1}/F$ and bound the
others trivially: for a primitive $\chi$ of conductor at most $F$ the sum is then $\lessapprox Fx^{3\eps_1}$, a saving of at
least $x^{-4\eta/3+3\eps_1}$ for the pieces of scale at least $x^{2\eta}$ used below, as $F\le x^{2\eta/3}$; this is at least the saving $x^{-\eta}$ needed, as $\eps_1\le\eta/9$. Convolutions inherit the bound.
With $K=3$ in the Heath-Brown identity (as $1/K<2s$), the sequence $\beta$ of a Type~I or Type~II configuration is a convolution of
at most $2K=6$ pieces and lives at a scale $N\ge x^{1/2-s}$, so one of its pieces has scale at least $x^{(1/2-s)/6}$; its saving is
$x^{-\eta}$ or better (for a M\"obius piece by GRH, for a smooth piece by the remark above), with $\eta=(\frac12-s)/12$. We use this in character form:
$|\sum_n\beta(n)\mathbf 1_{(n,e)=1}\chi(n)|\lessapprox Nx^{-\eta}$ for every primitive $\chi$ of conductor at most $F$ (of odd conductor
when $\xi=\chi_4$; every modulus that occurs in the Type~I and Type~II arguments divides an element of $S_I$, and $I$ consists of odd
primes). For $\xi=\chi_4$, the identity $\Lambda\chi_4=\mu_{\le}\chi_4\ast\cdots$ of Heath-Brown holds as $\chi_4$ is completely
multiplicative, with pieces $\mu_{\le}\chi_4\psi_N$, $\chi_4\psi_N$ and $\chi_4L\psi_N$; in the Type~I and Type~II estimates the
coefficients are arbitrary, so the twist matters only through the Siegel--Walfisz property of $\beta$, which GRH for the
characters $\chi\chi_4$ gives as above.

\emph{3. The Bombieri--Vinogradov inputs} \cite[Theorem~2.9]{Poly} $=$ \cite[Theorem~0(b)]{BFI}, used at \cite[(5.5), p.~42]{Poly} for
moduli $d\le x^{1/2}\log^{-B}x$, in \cite[Lemma~5.6, p.~45]{Poly} (the term $\Delta_2$, moduli $r\le x^{1/2-3\eps}$), and the
Barban--Davenport--Halberstam bound \cite[Theorem~0(a)]{BFI}. The proof of \cite[Theorem~0]{BFI} (pp.~212--213 there) splits the
characters at a conductor $F$: those below $F$ by the Siegel--Walfisz hypothesis (A$_2$) of \cite[p.~206]{BFI}, those above by the
large sieve; the saving $\log^{-A}$ comes from $F=(\log N)^{B'}$. We take $F=x^{\eta/2}$ in Theorem~0(b) and $F=x^{2\eta/3}$ in
Theorem~0(a), and run the proof with the bound of item~2 in character form (the route of \cite{BFI} through progressions modulo
$f$ loses a factor $f$ per character, and with it these choices of $F$ give less). The small conductors then contribute
$x^{1+\eta/2-\eta}$, and the large ones $x/F+x^{1/2}(M^{1/2}+N^{1/2})$ and the like; so Theorem~0(b) saves $x^{-\eta/2}$ and
Theorem~0(a) saves $x^{-2\eta/3}$. At \cite[(5.5)]{Poly} the moduli $d\le x^{1/2-\eps/2}$ are then treated with the saving
$\min(\eps/2,\eta/2)$, and the dispersion argument covers the moduli $D\ge x^{1/2-\eps}$: the lower bound of \cite[(5.6)]{Poly} is
used, outside the dropped Lemma~5.2 there, only to have $x^{-3\eps}N\le D$ \cite[p.~44]{Poly}, which holds for $D\ge x^{1/2-\eps}$ as
$N\lessapprox x^{1/2}$; the lower bound $x^{1/2}\lessapprox QR$ of \cite[(5.13)]{Poly} is used only to make $H\ge1$ \cite[(5.25)]{Poly};
and every other use of (5.13) in \cite[Sections~5.3--5.6]{Poly} is an upper bound. Lemma~5.6 of \cite{Poly} then saves $\min(3\eps,\eta/2)$.

\emph{4. Zhang's removal of small prime factors} \cite[Lemma~5.2, Corollary~5.3, p.~43]{Poly}: the moduli $d$ with
$\prod_{p\mid d,\,p\le D_0}p>\exp(\log^{2/3}x)$, $D_0=\exp(\log^{1/3}x)$, are removed at a cost $\exp(-c'\log^{1/3}x)$, $c'>0$ absolute (Polymath state $x\log^{-A}x$; the exponential form follows from
their proof), so that
$q_0:=(q_1,q_2)$ is $1$ or at least $D_0$ in the dispersion, and the terms with $q_0>1$ are then bounded trivially
\cite[the bound for $\Sigma'_0$, p.~49]{Poly}. This is not a matter of $L$-functions, and GRH does not help; moreover every
modulus all of whose prime factors are small is among those removed. We drop Lemma~5.2 and Corollary~5.3 and evaluate the terms
with $q_0>1$ instead (Section~\ref{ss:zhang}). Nothing else in \cite[Sections~2, 3, 5]{Poly} uses that the moduli have no small
prime factors: $D_0$ occurs only in \cite[Section~5.3]{Poly}, Theorem~5.8 there is stated for every $q_0\in S_I$ \cite[(5.31), p.~50]{Poly}, and its
proofs treat every $q_0\ge1$ \cite[(5.32), p.~51]{Poly}, and the sum $\Upsilon_{\ell,r}$
of \cite[(5.28)]{Poly} is defined with $D_I$, not with moduli free of small prime factors.

With these changes, Sections~\ref{ss:zhang} and~\ref{ss:eps} below give the Type~I$^{(2)}$ and Type~II estimates with the saving
$x^{-\sigma_0}$ and the ranges of \eqref{eq:epsconds}; with the Type~0 saving $2s-4\varpi$, the combinatorial lemma gives the
theorem. \qed

\subsection{Replacing Zhang's removal of small prime factors}\label{ss:zhang}

We use the notation of \cite[Section~5.3]{Poly}. Drop \cite[Lemma~5.2, Corollary~5.3]{Poly}, and factor every
$d\in D_I^{(i)}(x^{\delta})$ as $d=qr$ with $q\in D^{(j)}$, $r\in D^{(k)}$ and $x^{-3\eps-\delta}N\le r\le x^{-3\eps}N$ directly by
\cite[Definition~2.1]{Poly}; then $q_1$ and $q_2$ may share small primes. Everything in \cite[Section~5.3]{Poly} up to (5.26) is
unchanged, except the contribution $\Sigma_0'(b_1,b_2)$ of the terms with $q_0=(q_1,q_2)>1$ to $\Sigma_0(b_1,b_2)$ \cite[p.~48]{Poly},
which was bounded using $q_0\ge D_0$. Write $q_1=q_0q_1'$, $q_2=q_0q_2'$ with $(q_1',q_2')=1$, and $M':=\sum_m\psi_M(m)$. The
$q_0$-part of $\Sigma_0(b_1,b_2)$ is $M'\sum_rr^{-1}\sum_{q_1',q_2'}\frac{c_{q_1,r}\bar c_{q_2,r}}{q_0q_1'q_2'}\,S$ with
\[
S:=\sum_{\substack{n_1\ne n_2,\ n_2\equiv n_1\,(r),\ b_1n_2\equiv b_2n_1\,(q_0)\\ (n_1,q_1r)=(n_2,q_2r)=1}}\beta(n_1)\bar\beta(n_2)
\]
(the sum over $\ell\ne0$ in \cite{Poly} covers every $n_2=n_1+\ell r$ in the support of $\beta$). For $n_1$ prime to $rq_0$ the two
congruences say $n_2\equiv\lambda_r(n_1)\pmod{rq_0}$ for a unit class $\lambda_r(n_1)$, and $n_1\mapsto\lambda_r(n_1)$ is a bijection
of the units modulo $rq_0$ (as $(r,q_0)=1$, $d$ being squarefree). Put $\beta^{(e)}:=\beta\mathbf 1_{(\cdot,e)=1}$,
$\tilde\Delta(f;c\,(m)):=\sum_{n\equiv c\,(m)}f(n)-\varphi(m)^{-1}\sum_{(n,m)=1}f(n)$, and
\[
E:=\sum_{n_1}\beta^{(q_1r)}(n_1)\cdot\frac1{\varphi(rq_0)}\sum_{(n_2,q_2r)=1}\bar\beta(n_2),
\]
which does not depend on $b_1$, $b_2$. Let $Q_0:=x^{\eps}$, and let $\tilde X$ be the main term $X$ of \cite[p.~49]{Poly} plus the terms
with $1<q_0\le Q_0$ and $S$ replaced by $E$; it does not depend on $b_1$, $b_2$.
\begin{itemize}
\item The terms with $q_0>Q_0$: the trivial bound of \cite[p.~49]{Poly} for $\Sigma_0'$ gives
$\lessapprox MN+MN^{2}(Q_0R)^{-1}$.
\item The term $n_2=n_1$, which $S$ excludes but the complete sum over $n_2\equiv\lambda_r(n_1)\pmod{rq_0}$ in the next item
contains (only when $q_0\mid b_1-b_2$): $\lessapprox MN$, that is, $x^{-3\eps}$
relative to $MN^{2}R^{-1}$.
\item The terms with $1<q_0\le Q_0$: $|S-E|\le\sum_{n_1}|\beta(n_1)|\,|\tilde\Delta(\beta^{(q_2')};\lambda_r(n_1)\,(rq_0))|$. For fixed
$q_0$, $q_2'$, the Cauchy--Schwarz inequality over $(r,n_1)$ gives
\[
\sum_rr^{-1}\sum_{n_1}|\beta|\,|\tilde\Delta|\ \le\ R^{-1}(RNx^{o(1)})^{1/2}\Bigl(\sum_r\Bigl(\frac N{Rq_0}+1\Bigr)\sum_{c\bmod rq_0}
|\tilde\Delta(\beta^{(q_2')};c\,(rq_0))|^{2}\Bigr)^{1/2},
\]
and the inner double sum is at most the Barban--Davenport--Halberstam sum over all odd moduli $m\le2RQ_0\le2Nx^{-2\eps}$ (each $rq_0$ is odd), which by
\cite[Theorem~0(a)]{BFI} with $F=x^{2\eta/3}$ and the Siegel--Walfisz bound of item~2 in character form is
$\lessapprox(Nx^{-2\eta/3}+RQ_0)N$. This gives $\lessapprox N^{2}x^{-\eta/3}R^{-1}q_0^{-1/2}+N^{3/2}R^{-1/2}(Q_0/q_0)^{1/2}$. Summing
$\sum_{q_0}q_0^{-1}$ and $\sum_{q_1',q_2'}1/(q_1'q_2')$ (log factors; the second term with $\sum_{q_0\le Q_0}q_0^{-3/2}\ll1$):
\[
|\Sigma_0-\tilde X|\ \lessapprox\ MN^{2}R^{-1}\bigl(x^{-\eta/3}+(RQ_0/N)^{1/2}+x^{-\eps}\bigr)=MN^{2}R^{-1}x^{-\min(\eta/3,\eps)},
\]
since $RQ_0/N\le x^{-3\eps}x^{\eps}=x^{-2\eps}$.
\end{itemize}
So \cite[(5.21)]{Poly} holds with the main term $\tilde X$, independent of $b_1$ and $b_2$, and with a power saving, for every modulus in
$D_I^{(i)}(x^{\delta})$, including those with only small prime factors (the Type~I$^{(2)}$ argument needs $i=2$). This is Drappeau's
device \cite[Sections~5.4--5.6, pp.~28--32]{Dra}: in the dispersion for his Theorem~5.1 \cite[pp.~23--24]{Dra}, he bounds the pairs
with a large common factor trivially, keeps those with a small one, and bounds the difference of the main terms by the
multiplicative large sieve above a conductor threshold $R$; the characters below $R$ are subtracted in his Theorem~5.1 and
bounded with GRH in his Section~6 \cite[pp.~33--35]{Dra}. Here the split at the threshold happens inside the
Barban--Davenport--Halberstam bound for $\beta$, and the expected term is the usual $\varphi(d)^{-1}\sum_{(n,d)=1}$ rather than one with
the characters of small conductor subtracted. Unconditionally this step would save only a power of $\log x$, no more than Zhang's
device, which is simpler. The class $a$ does not occur in the terms treated here: it enters the modified steps only through
Theorem~0(b) of \cite{BFI}, which carries the maximum over the classes, and through the phases \cite[(5.29)]{Poly} of the
terms with $h\ne0$, which are unchanged; so the bounds are uniform in $a$. For the divisor functions $\tau_k$, Nguyen
\cite{Ngu} meets the problem of the small prime factors by restricting the moduli to those with few very small prime
factors, which excludes the polylog-smooth moduli used here. Grimmelt and Ter\"av\"ainen obtain unconditionally a
Bombieri--Vinogradov theorem with a power saving by keeping the characters of small conductor in the main term
\cite[Section~5.2]{GT25} (a preprint; we have read the heading of that section and their introduction, not its statement
or its level).

\subsection{The bookkeeping of \texorpdfstring{$\eps$}{epsilon}}\label{ss:eps}

Theorem~5.8 of \cite{Poly} bounds $\sum_r\Upsilon\lessapprox x^{-\eps}Q^{2}RN(q_0,\ell)q_0^{-2}$ \cite[(5.31)]{Poly}, where $\eps$
is the small parameter of the factorisation ($R\asymp x^{-3\eps}N$, $H=x^{\eps}RQ^{2}M^{-1}q_0^{-1}$). Its proofs show how large
$\eps$ may be.
\begin{itemize}
\item Type~II \cite[pp.~53--54]{Poly}: $|\Upsilon|^{2}\lessapprox N^{2}Q^{4}(q_0,\ell)^{2}q_0^{-4}\{x^{2\eps}Q^{6}R^{5/2}/(M^{2}N)+
x^{2\eps}RQ^{4}/M^{2}+x^{\eps}R/M\}$, with $Q^{6}R^{5/2}/(M^{2}N)\lessapprox x^{1+12\varpi+7\delta/2+21\eps/2}N^{-5/2}$,
$RQ^{4}/M^{2}\lessapprox x^{8\varpi+3\delta+9\eps}N^{-1}$ and $R/M\lessapprox x^{-3\eps}$. Each term must be $\lessapprox x^{-2\eps}$; with
$N\gtrapprox x^{1/2-2\varpi-c}$ this is the first line of \eqref{eq:epsconds}.
\item Type~I$^{(2)}$ \cite[pp.~57--59]{Poly}: the three terms are $\lessapprox x^{28\varpi/3+8\delta/3+1/6+19\eps/2}N^{-2/3}$,
$x^{8\varpi+3\delta+11\eps}N^{-1}$ and $x^{-2\eps}$; with $N\gtrapprox x^{1/2-s}$, requiring $\lessapprox x^{-2\eps}$ gives the second line of
\eqref{eq:epsconds}; and the factorisation $q_1=u_1v_1$ of \cite[p.~57]{Poly} needs $c>3\eps$.
\end{itemize}
At $\eps=c=0$ these are the published conditions $68\varpi+14\delta<1$, $56\varpi+16\delta+4s<1$ and their companions. The saving:
\cite[(5.21)]{Poly} holds with the error $x^{-\eps}MN^{2}R^{-1}$, so (5.19) there holds with $x^{-\eps}$, and the Cauchy--Schwarz step
before (5.19) halves it, so the Type~I and Type~II sums are $\lessapprox x^{-\eps/2}MN$. The other errors of the Type~I and Type~II
arguments are smaller: the diagonal term is $x^{-3\eps}$ at (5.19), Lemma~5.6 saves $\min(3\eps,\eta/2)$, the small moduli of item~3
save $\min(\eps/2,\eta/2)$, and Section~\ref{ss:zhang} saves $\min(\eps,\eta/3)$ at (5.19), so $\min(\eps/2,\eta/6)$ after the halving.
With the Type~0 saving $2s-4\varpi$ this gives $\sigma_0=\min(\eps/2,\eta/6,2s-4\varpi)$, the two other terms never being smaller.
As $\delta\to0$, $s\to\frac16$ and $c\to3\eps$, the binding condition is $56\varpi+69\eps<\frac13$, so $\sigma_0$ can be any number
below $(\frac13-56\varpi)/138$.

\subsection{Proof of Theorem~\ref{thm:GRH}}\label{ss:proofGRH}

\begin{lemma}\label{lem:transl}
Assume GRH. Let $0<\varpi<\frac1{168}$, let $s,\delta,\eps,c$ satisfy the hypotheses of Theorem~\ref{thm:levelfull}, and put
$\theta:=\frac12+2\varpi$. Then $\LDv(\theta;\sigma;B)$ holds for every $\sigma<\sigma_0$, every $B>0$ and every $v$ as in
Definition~\ref{def:LD}.
\end{lemma}

\begin{proof}
Let $x:=Y/2$ and $V(u):=v(u/2)$, a smooth function supported in $[1,2]$ with $v(n/Y)=V(n/x)$; let $I$ be the set of odd primes up
to $(\log Y)^{B}$, and $a:=1$. Every $d\in\cS(Y)$ is odd, squarefree, with all prime factors at most $(\log Y)^{B}\le x^{\delta}$, so it
lies in $S_I$ and is $x^{\delta}$-smooth, hence lies in $D_I^{(2)}(x^{\delta})$; and $d\le Y^{\theta}=2^{\theta}x^{\theta}\le x^{1/2+2\varpi'}$
for any fixed $\varpi'>\varpi$ and large $Y$. The inequalities of Theorem~\ref{thm:levelfull} are strict, and $\sigma_0$ depends on
$\varpi$ only through $2s-4\varpi$, which does not bind; so Theorem~\ref{thm:levelfull} holds at some such $\varpi'$ with the same
$s,\delta,\eps,c$ and $\sigma_0$. For every $n\ge1$, $\mathbf 1_{n\equiv3\,(4)}=(1-\chi_4(n))/2-\mathbf 1_{2\mid n}/2$. Write
$\Delta_\xi(d):=\sum_{n\equiv1\,(d)}\Lambda(n)\xi(n)V(n/x)-\varphi(d)^{-1}\sum_{(n,d)=1}\Lambda(n)\xi(n)V(n/x)$; then the summand of
$\LDv$ at $d$ is $|\frac12\Delta_1(d)-\frac12\Delta_{\chi_4}(d)-\frac12\Delta_{\rm even}(d)|$, where $\Delta_{\rm even}$ is
$\Delta_\xi$ with $\xi=\mathbf 1_{2\mid\cdot}$. As $\Lambda(n)\mathbf 1_{2\mid n}\ne0$ only at $n=2^{k}$, and $V(n/x)\ne0$ only for
$x\le n\le2x$, which holds for at most two $k$, $|\Delta_{\rm even}(d)|\le2\log2\,(1+1/\varphi(d))\le4\log2$. Theorem~\ref{thm:levelfull}
at $\varpi'$, for $\xi=1$ and $\xi=\chi_4$, over the larger set of moduli $d\in D_I^{(2)}(x^{\delta})$, $d\le x^{1/2+2\varpi'}$, gives
\[
\sum_{d\in\cS(Y)}\Bigl|\tfrac12\Delta_1(d)-\tfrac12\Delta_{\chi_4}(d)-\tfrac12\Delta_{\rm even}(d)\Bigr|\ \lessapprox\ x^{1-\sigma_0}+Y^{\theta},
\]
which is at most $Y^{1-\sigma}$ for every $\sigma<\sigma_0$ and large $Y$, as $\theta+\sigma_0<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:GRH}]
By Lemma~\ref{lem:transl}, $\LDv(\frac12+2\varpi;\sigma;B)$ holds under GRH for every $B$ and every $\sigma<\sigma_0$. By
Theorem~\ref{thm:BP}, for every $c<\min(\sigma_0,2\varpi)/(\frac12+2\varpi)$ there are infinitely many Carmichael numbers $n$ that
are strong and Euler pseudoprimes to every base $a\le(\log n)^{c}$. (As $\theta=\frac12+2\varpi<\frac23$, step (ii)(c) of the proof
of Theorem~\ref{thm:BP} takes its short form.) With $t:=2\varpi=\theta-\frac12$ and $\sigma_0$ any number below
$(\frac13-28t)/138$, $\min((\frac13-28t)/138,t)$ is largest when $\frac13-28t=138t$, that is $t=1/498$: then $\theta=125/249$,
$\sigma_0\uparrow1/498$, and
\[
\frac{\min(\sigma_0,t)}{\frac12+t}\ \uparrow\ \frac{1/498}{125/249}=\frac1{250}.
\]
So every $c<1/250$ is reached. For the count: for such $c$, Theorem~\ref{thm:BP} and Proposition~\ref{prop:engine} give, for
the $\theta$ and $B$ chosen, every $\eps_0>0$ and all large $x$, at least $x^{\theta(1-1/B)-\eps_0}$ of these $n$ up to $x$; and
$\theta(1-1/B)>\frac12$, since $\theta/B<\theta-\frac12$. Take $\beta:=\theta(1-1/B)-\eps_0$ with $0<\eps_0<\theta(1-1/B)-\frac12$.
\end{proof}

Near $c=1/250$ the margin $\theta(1-1/B)-\frac12$ is small (at most about $1.2\cdot10^{-4}$ at $c=0.99/250$), and it tends to $0$
as $c\to1/250$.

With Proposition~\ref{prop:engine}, whose scale is $\log Y\asymp(\log x)^{1/B}$, the proof gives, for each $c<1/250$ (taking $B:=1/c$), every base up to
$c_1(\log n)^{c}\log\log n$, with $c_1>0$ depending only on $c$. This is not stronger than Theorem~\ref{thm:GRH}: the
theorem at any $c'\in(c,1/250)$ gives every base up to $(\log n)^{c'}$, which is larger for large $n$. The factor
$\log\log n$ is a gain only at an exponent that a fixed hypothesis allows and the earlier proof did not reach, as $1/B$ in
Theorems~\ref{thm:BL} and~\ref{thm:BP} at one pair $(\theta,B)$. Here each admissible parameter point of
Theorem~\ref{thm:levelfull} allows, through Lemma~\ref{lem:transl} and Theorem~\ref{thm:BP}, exactly the exponents $1/B$ of the
open interval $(0,\min(\sigma_0,2\varpi)/(\frac12+2\varpi))$, and $1/250$ is the supremum of their right ends, attained by
none.

\subsection{The count, in context}\label{ss:countcontext}

Harman wrote, of the exponent $\beta$ in a lower bound $x^{\beta}$ for the number of Carmichael numbers up to $x$, that
``(if we use the Alford--Granville--Pomerance construction) we have no methods that will give $\beta>1/2$, even if we assume the
Generalised Riemann Hypothesis'' \cite[pp.~641--642]{Har05}. There the exponent arises as a product $EB$ \cite[p.~642]{Har05},
and GRH gives the level $B$ of the lower bound for primes in the progression of each individual modulus only below $\frac12$. The
supply of Theorem~\ref{thm:BP} is of the same kind: primes $dh+1$ with one multiplier $h$, one prime per modulus $d\le Y^{\theta}$.
So each run of the construction at level $\theta$ produces at most $x^{\theta+o(1)}$ integers (its outputs are products of $k$ primes
taken from a set of at most $Y^{\theta}+O(\lambda)$), and the count of Theorem~\ref{thm:GRH} passes $x^{1/2}$ only because
Theorem~\ref{thm:level} gives a level $\theta>\frac12$ on average over the moduli. The engine of \cite{MelK} replaces the factor $E$
by $1-1/B$ and carries the box; it does not lift that ceiling. A count of Carmichael numbers above $x^{1/2}$ under GRH is not new:
\cite[Theorem~1.3(iii)]{MelQ} gives at least $x^{0.7039-\eps}$, and $x^{0.7156-\eps}$, by the engine of Granville with Claude, who
record on their first page that the argument of \cite{AGP} with GRH and an unrefereed asymptotic for smooth shifted primes gives
$x^{1/2-o(1)}$ \cite[p.~1]{GC}, and who prove $C(x)=x^{1-o(1)}$ with that input \cite[Theorem~1.1]{GC}. What Theorem~\ref{thm:GRH} adds is a count of Carmichael numbers $n$ with $w(n)>(\log n)^{c}$.

%===========================================================================================
\section{The unconditional constant}\label{sec:uncond}

In this section $\Lambda$ denotes a positive integer, not the von Mangoldt function. We use four statements of
\cite{AGP94}, as printed there.
\begin{itemize}
\item \cite[Corollary~1.4, p.~6]{AGP94}: ``Suppose $n$ and $k$ are coprime integers with $n>2$ and $S$ is a set of primes not
dividing $n$ which are all $3\bmod4$ and all of the form $dk+1$, where $d$ is a divisor of $n$. If $\ell$, $t$ and $A$ are
integers for which $3^{-\ell}\#S>t>A>\lambda(n)\log n$, then for any set $W$ of $\ell$ integers, there are at least
$\binom{3^{-\ell}\#S}{t}/\binom{3^{-\ell}\#S}{A}$ distinct subsets of $S$, each containing $\le t$ elements, such that the product of
the elements in each such subset is a Carmichael number with no witness in $W$.''
\item \cite[Proposition~1.5, p.~6]{AGP94}: ``There exists a constant $c_0>0$ such that for any given arithmetic progression
$l\bmod m$ with $(l,m)=1$, if $x$ is sufficiently large (depending on the choice of $m$) and if $n$ is a squarefree integer which
is coprime to $m$, then there exists an integer $k\le x^{3/5}$ such that $\#\{p\text{ prime}:p\le x,\ p=dk+1\text{ for some
}d|n,\ p\equiv l\bmod m\}>\frac{c_0}{\varphi(m)\log x}\#\{d|n:d\le x^{2/5}\}$. Further, if $n$ has $\le x^{1/4}$ prime factors, and
the sum of the reciprocals of the primes dividing $n$ is $\le1/60$, then we may take $k$ to be coprime to $n$.''
\item \cite[Lemma~1.7, p.~8]{AGP94}: ``For any sufficiently large finite set of primes $P$, if $P'$ consists of the largest
$[(\#P)/2]$ primes in $P$, then the sum of the reciprocals of the primes in $P'$ is $\le1/60$.''
\item Lemma~\ref{lem:agp} above \cite[Corollary~1.2]{AGP94}, through which Corollary~1.4 there uses that the primes of $S$ are
$\equiv3\pmod4$.
\end{itemize}
Here $\lambda(n)$ is Carmichael's function. Proposition~1.5 of \cite{AGP94} is proved there as a modification of
\cite[Theorem~3.1]{AGP}; we use it as stated.

\begin{proof}[Proof of Theorem~\ref{thm:uncond}]
(a) Fix $\eps\in(0,\frac14)$, let $\Lambda$ be large with $\omega^{*}(\Lambda)>\exp(c\log\Lambda/\log\log\Lambda)$, and
write $\omega^{*}:=\omega^{*}(\Lambda)$.

\emph{Step 1.} Let $\cQ$ be the set of odd primes $q$ with $q-1\mid\Lambda$, so $\#\cQ\ge\omega^{*}-1$, and let $n_2$ be the product
of the largest $\lfloor\#\cQ/2\rfloor$ of them. Then $n_2$ is odd and squarefree, $\omega_2:=\omega(n_2)\ge\omega^{*}/3$,
$\lambda(n_2)=\lcm\{q-1:q\mid n_2\}$ divides $\Lambda$, and $\sum_{q\mid n_2}1/q\le1/60$ by Lemma~1.7 of \cite{AGP94}, as
$\#\cQ\to\infty$. Also $\omega_2\le\tau(\Lambda)=\Lambda^{o(1)}$ and $\log n_2\le\omega_2\log(\Lambda+1)$, since each $q\le\Lambda+1$.

\emph{Step 2.} Let $s:=\lfloor\omega_2^{1-\eps}\rfloor$ and $x:=(\Lambda+1)^{5s/2}$. Every divisor of $n_2$ with $s$ prime factors
is at most $(\Lambda+1)^{s}=x^{2/5}$, so $\#\{d\mid n_2:d\le x^{2/5}\}\ge\binom{\omega_2}{s}\ge(\omega_2/s)^{s}\ge\omega_2^{\eps s}$; also
$\omega_2\le x^{1/4}$ and $(n_2,4)=1$. Proposition~1.5 of \cite{AGP94} with $l\bmod m=3\bmod4$ gives $k\le x^{3/5}$, prime to
$n_2$, and the set $S$ of primes $p\le x$ with $p\nmid n_2$, $p\equiv3\pmod4$ and $p=dk+1$ for some $d\mid n_2$, with
$\#S>(c_0/(2\log x))\binom{\omega_2}{s}-\omega_2\ge(c_0/(2\log x))\omega_2^{\eps s}-\omega_2$.

\emph{Step 3.} Let $\ell:=s$, $A:=\lceil\Lambda^{1+\eps}\rceil$ and $t:=A+1$. As $\lambda(n_2)\log n_2\le\Lambda\omega_2\log(\Lambda+1)=
\Lambda^{1+o(1)}$, $A>\lambda(n_2)\log n_2$ for large $\Lambda$. For large $\Lambda$, $\eps\log\omega_2-\log3\ge2$ and
$(c_0/(2\log x))\omega_2^{\eps s}\ge2\omega_2$, so $\#S\ge(c_0/(4\log x))\omega_2^{\eps s}$ and
$\log(3^{-s}\#S)\ge2s-\log\log x-O(1)\ge s$, as $\log\log x=\log(5s/2)+\log\log(\Lambda+1)=o(s)$; and $s>\log t=O(\log\Lambda)$,
because $s\ge\exp((1-\eps)(c\log\Lambda/\log\log\Lambda-\log3))-1$. So $3^{-\ell}\#S>t>A>\lambda(n_2)\log n_2$. The hypotheses of
Corollary~1.4 of \cite{AGP94} hold ($n_2$ and $k$ coprime, $n_2>2$, the primes of $S$ do not divide $n_2$, are $\equiv3\pmod4$ and of
the form $dk+1$ with $d\mid n_2$): for every set $W$ of $\ell$ integers there is a subset of $S$ of at most $t$ elements whose
product $M$ is a Carmichael number with no witness in $W$, and $M\le x^{t}$.

\emph{Step 4: sizes.} We have $\log\log(x^{t})\le\log t+\log\log x\le(1+\eps)\log\Lambda+\log s+\log\log(\Lambda+1)+O(1)=
(1+\eps+o(1))\log\Lambda$, because $\log s\le\log\tau(\Lambda)=o(\log\Lambda)$; and $\log\log(x^{t})\ge\log t\ge(1+\eps)\log\Lambda$, so
$\log\log\log(x^{t})\ge\log\log\Lambda$. The function $g(z):=\exp(c'\log\log z/\log\log\log z)$ is increasing for $\log\log z\ge\ee$,
so on $[561,Z]$ it is at most $\max(g(561),g(Z))$. Every $M$ above is a Carmichael number, so $M\ge561$, and
$g(x^{t})\to\infty$, so $g(M)\le g(x^{t})$ for large $\Lambda$. With $c':=(1-3\eps)c$,
$g(x^{t})\le\exp((1-3\eps)(1+\eps+o(1))c\log\Lambda/\log\log\Lambda)<\ell$ for large $\Lambda$, since
$\log\ell\ge(1-\eps)c\log\Lambda/\log\log\Lambda-O(1)$ and $(1-3\eps)(1+\eps)<1-\eps$.

\emph{Step 5: the order of the quantifiers.} Put $Y:=x^{t}$; as $\Lambda\to\infty$, $Y\to\infty$, so such $Y$ are arbitrarily large.
Let $W$ be any set of at most $g(Y)$ integers. By Step~4, $g(Y)<\ell$; add further integers to $W$ to obtain a set $W'\supseteq W$
of exactly $\ell$ integers. Step~3, applied to $W'$, gives a Carmichael number $M\le Y$ whose prime factors lie in $S$, so are
$\equiv3\pmod4$, with no witness in $W'$, hence none in $W$. For the last statement take $W:=\{1,\dots,\ell\}$: $M$ has no witness
$a\le\ell$, and $M>\ell$, since otherwise the least prime factor $p\le\ell$ of $M$ would lie in $W$, share a factor with $M$ and
not be divisible by $M$, so it would be a witness; hence $M\nmid a$ for these $a$ and $w(M)>\ell>g(Y)\ge g(M)$; as $\ell\to\infty$, infinitely many distinct $M$
arise. Replacing $\eps$ by $\eps/3$ gives the exponent $c'=(1-\eps)c\ge c-\eps$, as $c\le\log2<1$: indeed
$\omega^{*}(\Lambda)\le\tau(\Lambda)\le\exp((\log2+o(1))\log\Lambda/\log\log\Lambda)$ \cite[Chapter~XVIII]{HW}. This proves (a).

(b) By \cite[Theorem~1.1, (1.4)]{FP}, the hypothesis of (a) holds with $c=0.6736\log2=0.466903\ldots$, so (a) gives every exponent
$c-\eps$, in particular $0.4669$. Under GRH, \cite[Theorem~1.1, (1.5)]{FP} gives it with $c=\log\phi-\eps'$ for every $\eps'>0$.
\end{proof}

\begin{remark}[Where the constant comes from]\label{rem:uncondconst}
The following is not used above. In the first construction of \cite[pp.~8--9]{AGP94}, the primes of $n$ are the larger half of
the primes $dK+1\le X$ with $d$ dividing the primorial $N=\prod_{p\le y}p$, with $X^{2/5}=N^{1/2}$, where $\frac25$ is the level of
\cite[Proposition~1.5]{AGP94}. With a level $B$ in place of $\frac25$ and $X^{B}=N^{1/2}$, the same argument gives
$\lambda(n)\le N^{(1+B)/(2B)}$ and the constant $\frac{2B}{1+B}\log2$: $\frac47\log2=0.396\ldots$ at $B=\frac25$ (which
\cite{AGP94} round down to $\frac13$), and $\frac{10}{17}\log2$ as $B\to\frac5{12}$, the remark of \cite[p.~9]{AGP94}. So only the level
enters, not the density of smooth shifted primes or the Bombieri--Vinogradov level. The first stage is Prachar's problem, and
Fan and Pollack optimise the size of the divisors in Prachar's argument \cite[pp.~4--9]{FP}; their function
$f_\theta(t)$ at the level $\theta$ has the maximum $-\log\nu$, where $0<\nu<1$ and $\nu^{1/\theta}+\nu=1$, at $t=\theta/(1-\nu)$ (the
point that \cite{FP} call $u$), which gives $0.4669\ldots$ at Harman's level $\theta=0.4736$ and $\log\phi$ at $\theta=\frac12$
($\nu=1/\phi$); AGP's choice of divisors of size $N^{1/2}$ corresponds to
$(2\theta/(1+\theta))\log2$. Conversely, the argument of Theorem~\ref{thm:uncond} gives no more than
$\limsup\log\omega^{*}(\Lambda)\log\log\Lambda/\log\Lambda$, which is at most $\log2$: the set $S$ has at most $2^{\omega_2}$ elements
(one multiplier $k$), so $3^{\ell}<\#S$ forces $\ell<\omega_2$, while the argument certifies only $M\le x^{t}$ with
$t>\lambda(n_2)\log n_2$. So the form $(\log n)^{c/\log\log\log n}$ is the limit of this argument under any hypothesis; the
conjecture of Adleman, Pomerance and Rumely \cite[Remark~6.2, p.~202]{APR} would give $c=\log2$.
\end{remark}

%===========================================================================================
\section{Where the arguments stop}\label{sec:limits}

The statements of this section are not used in the proofs above. They concern the construction, not $w(n)$ itself. By a
\emph{run} of the engine at a scale $Y$ we mean an application of Proposition~\ref{prop:ctrl} in the setting of
Section~\ref{ss:setting} with some $k_0$ and $\cA$, or of Proposition~\ref{prop:ctrlbox} in
the setting of Section~\ref{ss:boxmean}, with a supply $\cP$ of $N$ primes in $(\sqrt Y,Y]$, a threshold $0<\eta\le\frac13$ and the
corresponding hypothesis, \eqref{eq:hyp} or \eqref{eq:hypW}, which contains a factor $F$: $F=\varphi(k_0)$ in the first case and
$F=2^{\ell+1}$ in the second. Let $m:=k_0$ or $m:=m_W$.

\begin{proposition}[The ceiling of the engine]\label{prop:ceiling}
Assume GRH. Consider a run of the engine at a scale $Y$ that outputs an integer $n$ with $1<n\le x$ and $n\equiv1\pmod{L'}$, where
$p-1\mid L'$ for every $p\in\cP$, and suppose that every prime of $\cP\cup\cQ$ is $\equiv3\pmod4$, that all of them have the same
vector of Legendre symbols $((b/p))_{b\le B_0}$ at the primes $b\le B_0$, and that $m_0:=4\prod_{b\le B_0}b$ divides $m$ (as it does in
the runs of Sections~\ref{sec:sets} and~\ref{sec:weaker} that certify every base up to $B_0$, and for the divisibility box of
Lemma~\ref{lem:divbox}, where $k_0=8\prod_{3\le b\le B_0}b=m_0$). Then, as $Y\to\infty$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\log Y\le(\log x)^{1/2+o(1)}$;
\item $2^{\pi(B_0)+1}\le Y^{1/2+o(1)}$, so $B_0\le(1/(2\log2)+o(1))\log Y\log\log Y$;
\item hence $B_0\le(\log n)^{1/2+o(1)}$: no run of the engine certifies, through Lemma~\ref{lem:agp} on a box of the primes up to
$B_0$ that contains every prime factor used, that its outputs are strong pseudoprimes to every base up to $(\log n)^{c}$ with $c>\frac12$,
whatever hypothesis provides $\cP$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\lambda:=\log Y$. (a) The hypothesis \eqref{eq:hyp} or \eqref{eq:hypW} gives $N\ge10^{4}C_1F\sqrt Y\lambda^{2}/\eta^{2}\ge\sqrt Y\lambda^{2}$.
By Proposition~\ref{prop:rankin}(ii), $L'<x$ and $N\le\#\{d\mid L':\ d\le Y\}$. For $0<\sigma<\frac12$ the proof of
\cite[Proposition~10.1]{MelK} gives $\#\{d\mid L':\ d\le Y\}\le Y^{\sigma}\exp(c_\sigma p_s^{1-\sigma}/(1-\sigma))$, where $p_s$ is the $s$th
prime, $s=\omega(L')$, $c_\sigma=(1-2^{-\sigma})^{-1}$, and $c_0p_s\le\log L'<\log x$ with an absolute $c_0>0$. So
$\sqrt Y\le Y^{\sigma}\exp(C_\sigma(\log x)^{1-\sigma})$, that is $(\frac12-\sigma)\lambda\le C_\sigma(\log x)^{1-\sigma}$; let $\sigma\uparrow\frac12$.

(b) Let $r:=\pi(B_0)+1$, and let $W_0$ be the set of primes up to $B_0$. The characters $\chi_{-1}$, $\chi_2$ and
$\chi_b$ ($b$ odd) of Section~\ref{ss:boxdef} for $W_0$ are independent (the $\chi_b$ have the distinct odd conductors $b$ modulo the
characters modulo $8$), so only $\psi_\emptyset$ is principal and, by Lemma~\ref{lem:boxid}, the primes of the common box satisfy
$\mathbf 1(q)=2^{-r}\sum_S\eps_S\psi_S(q)$ for $q\nmid m_0$. First, $F\ge0.74\cdot2^{r}$ for large $Y$: the weight of $\cQ$ is at
least $0.2999X/F$, by Lemma~\ref{lem:Qmean}(ii) (as $|\cA|\ge1$) or Lemma~\ref{lem:boxmean}(ii) (as $|Z|\ge1$), with $X=Y$; as $\cQ$ lies
in the box, this expansion bounds the same weight by $0.4X\cdot2^{-r}(1+o(1))+C_1E$, with $E$ the quantity of the hypothesis (the
characters $\psi_S$, $S\ne\emptyset$, are non-principal modulo $m_0$, and $m_0\mid m$, so \eqref{eq:G1} applies with
$\log(3m_0)\le\log(3Dm)$; this is the only use of the hypothesis $m_0\mid m$), and $C_1E\le X/(10^{4}F)$ by that hypothesis; so
$0.2998/F\le0.4\cdot2^{-r}(1+o(1))$, that is $F\ge0.7495\cdot2^{r}(1-o(1))\ge0.74\cdot2^{r}$. Second, the hypothesis itself, whose left
side contains $10^{4}C_1F\sqrt Y\lambda^{2}$ and whose right side is $\eta^{2}N\le Y$, gives $F\le\sqrt Y$. So
$2^{r}\le F/0.74\le1.36\sqrt Y$, and the prime number theorem gives the bound for $B_0$.

(c) Apply (a) with $x:=n$; then (b) gives $B_0\le\lambda^{1+o(1)}\le(\log n)^{1/2+o(1)}$.
\end{proof}

So the exponent $\frac12$ of Theorems~\ref{thm:sets} and~\ref{thm:BL} is structural for this engine (for the strong Lucas test see \cite{MelB}): it comes from the
square-root size of the bound for the exceptional characters under GRH (which forces $N>\sqrt Y$) and from the divisor bound for the
Korselt modulus (which forces $\log x>(\log Y)^{2}$). It is not a statement about other engines; the construction of
\cite[Theorem~2]{AGP94}, under a uniform prime-triplets conjecture, has three prime factors and no characters at all, and reaches
$\alpha\log n$.

\begin{proposition}[The count]\label{prop:count}
Let a run of the engine at a scale $Y$ output integers $n\le x$, all of whose prime factors lie in $(\sqrt Y,Y]$ and satisfy
$p-1\mid L'$ for one $L'$, with every $a\le B_0$ a strong liar for every output, under the hypotheses of
Proposition~\ref{prop:ceiling}. If $B_0\ge(\log x)^{c}$, the run outputs at most $x^{1-c+o(1)}$ integers.
\end{proposition}

\begin{proof}
Write $\log Y=(\log x)^{1/A}$. The outputs are squarefree with $\omega(n)\le k:=2\log x/\log Y$, and $L'<x$ by
Proposition~\ref{prop:rankin}(ii). As in \cite[Remark~10.6]{MelK}, through the proof of \cite[Lemma~9.1]{MelK}, the squarefree $n\le x$
with $\omega(n)\le k$ and $p-1\mid L'$ for every $p\mid n$ number at most $(k+1)x^{\sigma}\exp(c(\sigma)k(\log L')^{1-\sigma})$ for
$0<\sigma<1$, and $k(\log L')^{1-\sigma}\le2(\log x)^{2-\sigma-1/A}=o(\log x)$ for $\sigma>1-1/A$. So the run outputs at most
$x^{1-1/A+o(1)}$ integers. By Proposition~\ref{prop:ceiling}(b), $B_0\le(\log Y)^{1+o(1)}=(\log x)^{1/A+o(1)}$, so $B_0\ge(\log x)^{c}$
forces $1/A\ge c-o(1)$.
\end{proof}

So the count $x^{1-c-\eps}$ of Theorem~\ref{thm:sets} is the most one run of the engine gives. It is consistent with Pomerance's
upper bound $C(x)\le x\exp\{-(1+o(1))\log x\log_3x/\log_2x\}$ for the number of Carmichael numbers up to $x$ \cite[(13), p.~590]{Pom81}. For the least witness of the integers produced we have only the following.

\begin{proposition}\label{prop:nonres}
Let $n$ be a Carmichael number all of whose prime factors are $\equiv3\pmod4$, and for an odd squarefree $m>1$ let $n_2(m)$ be the least
positive $a$ with $J(a\mid m)=-1$. Then $w(n)=\min(P^{-}(n),\min_{p\ne p'}n_2(pp'))$, the minimum over pairs of distinct prime factors of
$n$. Under GRH, $w(n)<2\log^{2}(pp')$ for any two distinct prime factors $p$, $p'$ of $n$.
\end{proposition}

\begin{proof}
A base $a$ prime to $n$ is a witness if and only if $(a/p)\ne(a/p')$ for some pair, that is, $J(a\mid pp')=-1$ for some pair
(Lemma~\ref{lem:agp}); a positive base below $n$ that shares a factor with $n$ is a witness and is at least $P^{-}(n)$. This gives
the formula. Under GRH, Bach's Theorem~2 \cite[p.~372]{Bach}, applied to the kernel of the non-trivial character $J(\cdot\mid pp')$ of
$(\Z/pp'\Z)^{\times}$, gives a positive integer $a<2\log^{2}(pp')$ outside that kernel; as $pp'\ge21$, $a<2\log^{2}(pp')<pp'\le n$, so
$n\nmid a$. Either $J(a\mid pp')=-1$, and $a$ is a witness (by Lemma~\ref{lem:agp} if $a$ is prime to $n$, and otherwise because it
shares a factor with $n$), or $a$ shares a factor with $pp'$, and then $a$ is a witness too.
\end{proof}

In the constructions of Sections~\ref{sec:sets}--\ref{sec:grh} the prime factors lie in $(\sqrt Y,Y]$ and $\log n\asymp(\log Y)^{A}$
with $A>2$, so under GRH the integers
produced have $w(n)<8\log^{2}Y\le(\log n)^{2/A+o(1)}\le(\log n)^{1+o(1)}$. Whether some of them have $w(n)>(\log n)^{1/2+\delta}$ is not
decided here. The box of Proposition~\ref{prop:engine} is the many-prime form of the classical constructions of primes with a large
least quadratic non-residue: Graham and Ringrose showed that the least quadratic non-residue modulo a prime $p$ is infinitely often
$\Omega(\log p\log\log\log p)$, and Montgomery gave $\Omega(\log p\log\log p)$ under GRH, as \cite[pp.~356--357]{Bach} records; McGown and Trevi\~no survey these results \cite{MT21}.

\begin{remark}[Heuristics; not proved]
The following is heuristic. (1) Replacing the bound for the exceptional characters by one valid for supplies of fewer than $\sqrt Y$
primes would not by itself pass $\frac12$: the correction primes, drawn from the box, add about $\kappa\log Y$ to $\log L'$, and the
Cauchy step then needs $R\gtrsim\log Y\gtrsim B_0$, so again $B_0\lesssim(\log x)^{1/2}$. (2) Granville and Pomerance's Conjecture~2a
\cite{GP} predicts about $x^{\nu}$ Carmichael numbers up to $x$ with $(\log x)^{\nu}$ prime factors; a Carmichael number whose
$k$ prime factors are all $\equiv3\pmod4$ has $w(n)>B_0$ exactly when they share the vector of symbols at the primes up to $B_0$, which for
random factors has probability about $2^{-(k-1)\pi(B_0)}$. This suggests that the number of Carmichael numbers $n\le x$ with
$w(n)>(\log n)^{c}$ is $x^{\max(1-c,1/3)+o(1)}$, so that the exponent $1-c$ of Theorem~\ref{thm:sets} would be the truth for $c<\frac23$.
(3) Under GRH alone, with the level $\frac12$ of the individual moduli, the same route gives only $B_0\asymp\log\log n$, below the
unconditional $(\log n)^{c/\log\log\log n}$ of Theorem~\ref{thm:uncond}; Theorem~\ref{thm:level} is what lifts it.
\end{remark}

%===========================================================================================
\section{Numerical checks}\label{sec:checks}

The following computations check finite identities and the bookkeeping of exponents; they are not evidence for any asymptotic
statement. Each has a control that must fail, and fails. Symbols were computed by two methods (Euler's criterion and a binary
Jacobi algorithm, or the Jacobi symbol of a big-integer library), and primality by a test that is exact below $2^{64}$.
\begin{enumerate}[label=(\arabic*)]\item Lemma~\ref{lem:agp} on the Carmichael numbers $8911=7\cdot19\cdot67$, $1024651=19\cdot199\cdot271$ and
$1152271=43\cdot127\cdot211$, whose prime factors are all $\equiv3\pmod4$: over all $2{,}080{,}728$ bases prime to them, the strong
liars are exactly the bases with $(a/p)$ constant (and, as $\omega(n)=3$, they are exactly the Euler liars,
Proposition~\ref{prop:euler}(i)). Controls: $561$ and $1729$ (a prime factor $\equiv1\pmod4$) and $1463=7\cdot11\cdot19$ (not Korselt)
give mismatches. Proposition~\ref{prop:euler}(ii) was checked on the four Carmichael numbers up to $2\cdot10^{7}$ with four prime
factors, all $\equiv3\pmod4$. Sets of bases: $60{,}000$ sets of one to six integers on the same three numbers, no mismatch.
\item Lemma~\ref{lem:euler}: every odd composite $n<10^{4}$ and every base prime to $n$ ($14{,}528{,}166$ pairs, $49{,}058$ strong liars):
no strong liar that is not an Euler liar; the converse fails on $19{,}128$ pairs.
\item Lemma~\ref{lem:divbox}: the $2125$ primes up to $10^{9}$ in the class $1\bmod15015$, $7\bmod8$ ($B_0=13$), and the $5667$ primes up
to $10^{12}$ in the class for $B_0=19$, have $(a/p)=\chi_4(a')$ for every $a\le B_0$; the classes $3\bmod8$ and $1\bmod8$ fail at $a=2$ and
$a=3$.
\item Lemma~\ref{lem:boxid} on $1000$ sets $W$ and the first $300$ primes ($300{,}000$ pairs), including the primes dividing $m_W$ (the
product form $\prod_i(1+e_i\chi_{g_i}(q))/2$ fails there, as it must); the density $|Z|/2^{\ell+1}$ of boxes with dependent bases, on six
sets, up to $2\cdot10^{7}$. The identity behind Proposition~\ref{prop:fourierbox}, exactly, modulo $30030$ with $20$ box primes and all
$5760$ characters: the characters of $\Gamma$ contribute $32\binom{20}{R}$ for $R$ even and $0$ for $R$ odd, and the direct count of
subsets with product $\equiv1$ agrees with the Fourier sum; primes outside the box break the pattern. Lemma~\ref{lem:Reven}: products
of $R$ box primes modulo $30030$ hit the class $1$ for $R=4,6$ and never for $R=3,5$.
\item The exponent bookkeeping of the proofs of Theorems~\ref{thm:sets}, \ref{thm:BL}, \ref{thm:BP} and
\ref{thm:GRH}, of Theorem~\ref{thm:setsBL}(d) (in exact rational arithmetic; there the number of prime factors without the
constant $K_0$, and $K_0$ halved, fail as controls) and of Theorem~\ref{thm:levelfull}'s conditions, on grids of parameters, as inequalities between exponents of $Y$ (and, in the proof of
Proposition~\ref{prop:engine}, as comparisons of the coefficients of $\lambda^{B}$ in (C4) and in the count and of
$\lambda\log\lambda$ in the range, in exact rational arithmetic; the controls $K_0=1$ and $c_1$ tripled fail; and, for
Theorem~\ref{thm:GRH}, in exact rational arithmetic, giving $\varpi=1/996$, $\eps=1/249$, $\theta=125/249$, $\sigma_0=1/498$ and
$c^{*}=1/250$). Controls: $c=\frac12$, $\theta=\frac12$, a saving of a power of $\log x$ only, and Zhang's device kept, each fail. The
conditions \eqref{eq:epsconds} were rederived from the primitive bounds of \cite[(5.36) and p.~58]{Poly}, and at $\eps=c=0$ they give the
published conditions.
\item Theorem~\ref{thm:uncond} and Remark~\ref{rem:uncondconst}: the maximum of the function of \cite[(3.12)]{FP} equals $-\log\nu$ with
$\nu^{1/\theta}+\nu=1$, to $10^{-9}$, at five levels ($0.46694\ldots$ at $0.4736$, $\log\phi$ at $\frac12$); the control ``AGP's choice of
divisors is optimal'' fails for every $\theta<1$. Steps~2--4 of the proof, in the logarithmic domain, for $\log\Lambda$ from $10^{3}$ to
$10^{24}$. The decimal values stated in this paper were recomputed by a separate program (Section~\ref{ss:constants}).
\end{enumerate}

\subsection{The constants}\label{ss:constants}
$\frac{10}{17}\log2=0.40773\ldots$, $\frac47\log2=0.39608\ldots$, $0.6736\log2=0.46690\ldots$, $\log\phi=0.48121\ldots$,
$15/(32\sqrt\ee)=0.28431\ldots$, $(\frac13-56/996)/138=1/498$, $(1/498)/(125/249)=1/250$.

\subsection{Checks of the table}\label{ss:checksB}
From the $419{,}489$ strong pseudoprimes to the base $2$ below $10^{15}$ (Jacobsen's list \cite{Jac20}, computed from
the list of Feitsma and Galway; the count is that of \cite[Table~1, p.~7]{BFW}), the least one that is a strong
pseudoprime to each of the first $m$ primes is the value of $\psi_m$ in the table for $m\le8$, and none passes the
first nine prime bases, so $\psi_9>10^{15}$. The least witnesses of $\psi_1,\dots,\psi_7$ are $3,5,7,11,13,17,23$, in
particular $w(3215031751)=11$ and $w(341550071728321)=23$. Control: with the Fermat test in place of the strong test
for the bases $3,5,\dots$ the same search returns $15841$ for $m=2$ and $m=3$, not $\psi_2$, $\psi_3$. The strong test
was computed with $128$-bit products and checked against a big-integer implementation on the $19{,}322$ numbers that
pass two or more bases.

\subsection{The least witness of the Carmichael numbers below \texorpdfstring{$2^{64}$}{2\^{}64}}\label{ss:data64}

Feitsma and Galway listed all $118{,}968{,}378$ base-$2$ Fermat pseudoprimes below $2^{64}$ with their prime
factors, and marked the $4{,}279{,}356$ Carmichael numbers among them \cite{FeiGal}. Every Carmichael number is a
base-$2$ pseudoprime, so all of them are in the list. We tested every listed factor for primality and decided
Korselt's criterion on every entry. The marked entries are exactly those that satisfy it. Independently of the listed factors, each of the
$114{,}689{,}022$ unmarked entries has a prime base $a$ with $3\le a\le97$, prime to $n$, for which
$a^{n-1}\not\equiv1\pmod n$, so none of them is a Carmichael number. Only three listed factors
are composite, all equal to $2^{33}-1$, and they occur in three unmarked entries, none of which is a Carmichael number.
We then computed $w(n)$, the least witness in
the sense of Section~\ref{ss:question}, and the least prime witness. In that sense a base that shares a factor with $n$
and is not divisible by $n$ is a witness; this decides $w(n)$ for nine of the Carmichael numbers below $2^{64}$, whose least
witness is their least prime factor, every smaller base being a strong liar: $6300800933001$, $1897645769273001$,
$42610461314203641$ and $2032549848068099361$ (least prime factor $3$), $8994460741812365$, $243234646528369805$,
$6711478924326039865$ and $12767645231548991785$ (least prime factor $5$), and $6817384353113334343$ (least prime
factor $7$). If only bases prime to $n$ counted as witnesses, their least witnesses would be $5$, $5$, $5$, $5$, $6$, $6$, $6$,
$6$ and $11$; the maximum, the records of Table~\ref{tab:rec64} and the values of $\psi_m$ are the same under either
reading. The computation was done by two programs that
share no code, one with $128$-bit machine arithmetic and one with the modular arithmetic of PARI/GP, and they agree on
every $n$. Both programs also reproduce $\psi_1,\dots,\psi_{11}$ \cite{OEIS} (sequence A014233) and the least odd
composites with a given least witness below $2^{64}$ \cite{OEIS} (sequence A089825), both of which are taken over all
odd composites. No odd composite below $2^{64}$ has least witness $18$, $20$ or $21$, so the terms of A089825 for these
values, which are left open there, exceed $2^{64}$; they are at most the numbers with these least witnesses that Reble
records in A089105 \cite{OEIS}. The counts up to $10^{15},\dots,10^{19}$ agree with Pinch's, also by the number of prime factors
\cite[Table~2]{Pin18}, \cite{Pin21}. That the list contains every Carmichael number below $2^{64}$ is also confirmed by the
tabulations of Section~\ref{ss:data24}, which contain exactly the same $4{,}279{,}356$ numbers below $2^{64}$. A corrupted modular
multiplication, one that drops the high word of the product, changes the output on the full list. On the numbers
below $2^{32}$ it changes nothing, since no product there exceeds $2^{64}$. These figures are finite. They are not
evidence for any of the asymptotic statements of this paper, since $\log n<44.4$ throughout.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrr@{}}
\toprule
$w(n)$ & number of $n$ & least such $n$\\
\midrule
$2$ & $4{,}246{,}760$ & $561$\\
$3$ & $29{,}485$ & $15841$\\
$5$ & $2{,}318$ & $101649241$\\
$6$ & $35$ & $1081231060983841$\\
$7$ & $493$ & $14386156093$\\
$10$ & $8$ & $16583258856014317$\\
$11$ & $173$ & $3215031751$\\
$13$ & $60$ & $2152302898747$\\
$17$ & $15$ & $3474749660383$\\
$19$ & $4$ & $4498414682539051$\\
$23$ & $4$ & $230245660726188031$\\
$37$ & $1$ & $3825123056546413051$\\
\bottomrule
\end{tabular}
\caption{The least witness $w(n)$ of the $4{,}279{,}356$ Carmichael numbers $n<2^{64}$.}\label{tab:w64}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rlrr@{}}
\toprule
$n$ & prime factors & $w(n)$ & $w(n)/\log n$\\
\midrule
$561$ & $3\cdot11\cdot17$ & $2$ & $0.32$\\
$15841$ & $7\cdot31\cdot73$ & $3$ & $0.31$\\
$101649241$ & $61\cdot661\cdot2521$ & $5$ & $0.27$\\
$3215031751$ & $151\cdot751\cdot28351$ & $11$ & $0.50$\\
$2152302898747$ & $6763\cdot10627\cdot29947$ & $13$ & $0.46$\\
$3474749660383$ & $1303\cdot16927\cdot157543$ & $17$ & $0.59$\\
$4498414682539051$ & $46411\cdot232051\cdot417691$ & $19$ & $0.53$\\
$230245660726188031$ & $214831\cdot787711\cdot1360591$ & $23$ & $0.58$\\
$3825123056546413051$ & $149491\cdot747451\cdot34233211$ & $37$ & $0.86$\\
\bottomrule
\end{tabular}
\caption{The Carmichael numbers $n<2^{64}$ whose least witness exceeds that of every smaller Carmichael number.}\label{tab:rec64}
\end{table}

Table~\ref{tab:w64} gives the distribution and Table~\ref{tab:rec64} the records. Four of the numbers $\psi_m$
below $2^{64}$ are Carmichael numbers:
\begin{itemize}
\item $\psi_4=3215031751$;
\item $\psi_5=2152302898747$;
\item $\psi_6=3474749660383$;
\item $\psi_9=\psi_{10}=\psi_{11}=3825123056546413051$, the only Carmichael number below $2^{64}$ with
$w(n)>23$.
\end{itemize}
The other four values, $\psi_1,\psi_2,\psi_3$ and $\psi_7=\psi_8$, are products of two primes. Of the odd composites
below $2^{64}$ that are strong pseudoprimes to the first $m$ prime bases, the Carmichael numbers make up $32{,}596$ of
$31{,}894{,}014$ for $m=1$, $269$ of $16{,}826$ for $m=4$, $9$ of $55$ for $m=7$ and $1$ of $1$ for $m=9,10,11$.

The least witness is composite, equal to $6$ or $10$, for $43$ of the Carmichael numbers; each of them has a prime
factor $\equiv1\pmod4$. Of the Carmichael numbers below $2^{64}$, $25{,}901$ have all their prime factors
$\equiv3\pmod4$. For every one of them the least witness is the least $a\ge2$ that either has a factor in common
with $n$ or has a Legendre symbol $(a/p)$ that is not constant on the primes $p\mid n$, as Lemma~\ref{lem:agp}
predicts: we computed this $a$ from the symbols alone, with no modular powers, and compared it with $w(n)$. It is
prime, as \cite[p.~5]{AGP94} remark. Below $2^{64}$ the large values come from this family: $83$ of the $84$
Carmichael numbers with $w(n)\ge13$ have all their
prime factors $\equiv3\pmod4$, as do all $24$ with $w(n)\ge17$. Every record from $w(n)=11$ on is a product of three
such primes. The numbers of the shape of Theorem~\ref{thm:sets}, with an even number of prime factors all
$\equiv3\pmod4$, reach $w(n)=17$ below $2^{64}$, at the single number $525529677519001=751\cdot991\cdot2311\cdot305551$.

\subsection{The least witness of the Carmichael numbers below \texorpdfstring{$10^{24}$}{10\^{}24}}\label{ss:data24}

Shallue and Webster tabulated the $308{,}279{,}939$ Carmichael numbers below $10^{24}$ and published the list with
the prime factors of each number \cite{ShWeTab}. We compared it, number by number, with two tabulations made
independently of it: Pinch's list of the $20{,}138{,}200$ Carmichael numbers below $10^{21}$ \cite{PinZen} and
Goutier's list of the $49{,}679{,}870$ below $10^{22}$ \cite{Gou22}. The three lists are identical below $10^{21}$, and
the lists of Shallue--Webster and Goutier are identical below $10^{22}$. The counts below $10^{j}$, in all and by the number of
prime factors, agree with the table of J.~Sponaugle in \cite{OEIS} (sequence A055553) for every $j\le24$, and with
\cite[Tables~2--4]{ShWeTab} for $16\le j\le24$. Below $2^{64}$ the list consists of exactly the $4{,}279{,}356$ numbers of
Section~\ref{ss:data64}, so the completeness of that section's data no longer rests on the list of \cite{FeiGal}
alone. Between $10^{22}$ and $10^{24}$ the completeness of the list rests on the tabulation of \cite{ShWeTab}.

For every number of the list we checked Korselt's criterion from the listed factors (all of them are below $10^{12}$,
and their primality was decided by a test that is exact below $2^{64}$) and computed $w(n)$, the least witness in the
sense of Section~\ref{ss:question}, and the least prime witness. Two programs that share no code did this, one with
the big-integer arithmetic of the Go library (with the Korselt products and remainders computed a second time in
checked $128$-bit arithmetic) and one with PARI/GP. They agree on every number: both find the same $673{,}031$
numbers with $w(n)\ge3$, with the same $w(n)$ and least prime witness, and $w(n)=2$ for all the others. Every claimed value $w(n)\ge3$ was checked again base by
base, and every number with $w(n)\ge3$, together with a random sample of $3{,}082{,}825$ numbers ($1\%$ of the list),
was factored again from scratch; the factorisations are those of the list. Below $2^{64}$ both programs reproduce the values of
Section~\ref{ss:data64} number by number. A strong test computed modulo $n\bmod2^{64}$ in place of $n$ changes nothing
below $2^{64}$ and breaks the output above it. These figures are finite. They are not evidence for any of the
asymptotic statements of this paper, since $\log n<55.3$ throughout.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrr@{}}
\toprule
$w(n)$ & $n<10^{24}$ & $2^{64}<n<10^{24}$ & least such $n$\\
\midrule
$2$ & $307{,}606{,}908$ & $303{,}360{,}148$ & $561$\\
$3$ & $617{,}166$ & $587{,}681$ & $15841$\\
$5$ & $41{,}784$ & $39{,}466$ & $101649241$\\
$6$ & $747$ & $712$ & $1081231060983841$\\
$7$ & $8{,}325$ & $7{,}832$ & $14386156093$\\
$10$ & $136$ & $128$ & $16583258856014317$\\
$11$ & $3{,}295$ & $3{,}122$ & $3215031751$\\
$13$ & $1{,}068$ & $1{,}008$ & $2152302898747$\\
$17$ & $334$ & $319$ & $3474749660383$\\
$19$ & $121$ & $117$ & $4498414682539051$\\
$22$ & $1$ & $1$ & $20468382154663466134333$\\
$23$ & $33$ & $29$ & $230245660726188031$\\
$29$ & $13$ & $13$ & $254699850156491854531$\\
$31$ & $5$ & $5$ & $10370556164168370465751$\\
$37$ & $3$ & $2$ & $3825123056546413051$\\
\midrule
all & $308{,}279{,}939$ & $304{,}000{,}583$ & \\
\bottomrule
\end{tabular}
\caption{The least witness $w(n)$ of the Carmichael numbers $n<10^{24}$.}\label{tab:w24}
\end{table}

No Carmichael number below $10^{24}$ has $w(n)>37$. The value $37$ is taken three times:
\begin{align*}
3825123056546413051&=149491\cdot747451\cdot34233211,\\
427343918229393756373567&=10617847\cdot180503383\cdot222974767,\\
858104265182620413802951&=15186511\cdot75932551\cdot744138991,
\end{align*}
with $w(n)/\log n=0.86$, $0.68$ and $0.67$. So Table~\ref{tab:rec64} lists all the records below $10^{24}$, and the
maximum of $w(n)$ below $10^{j}$ is $37$ for $19\le j\le24$. The values $22$, $29$ and $31$ first occur above $2^{64}$.
The value $22$ occurs once, at $20468382154663466134333=1414453\cdot4243357\cdot3410243773$, whose least prime witness is
$23$; every other composite least witness is $6$ or $10$, and the least witness and the least prime witness differ on
$884$ Carmichael numbers below $10^{24}$. The number $\psi_{12}=399165290221\cdot798330580441<10^{24}$ \cite{OEIS}
(sequence A014233) is not a Carmichael number. No Carmichael number below $10^{24}$ is a strong pseudoprime to the
twelve prime bases up to $37$. The number of Carmichael numbers below $10^{24}$ that are strong pseudoprimes to the
first $m$ prime bases is $673{,}031$, $55{,}865$, $14{,}081$, $5{,}100$, $1{,}615$, $518$, $176$, $55$, $21$, $8$ and $3$
for $m=1,\dots,11$; the three for $m=11$ are the three numbers above.

Of the Carmichael numbers below $10^{24}$, $566{,}328$ have all their prime factors $\equiv3\pmod4$. On every one of them
the least witness is the one that Lemma~\ref{lem:agp} predicts from the Legendre symbols, as in
Section~\ref{ss:data64}. The large values come from this family: $1531$ of the $1578$ Carmichael numbers with
$w(n)\ge13$, $506$ of the $510$ with $w(n)\ge17$, and all $54$ with $w(n)\ge23$ have all their prime factors
$\equiv3\pmod4$, and the $54$ are products of three primes. The numbers of the shape of Theorem~\ref{thm:sets}, with an
even number of prime factors all $\equiv3\pmod4$, reach $w(n)=19$ below $10^{24}$, at five numbers with four prime
factors, the least of them $9394718642163363600001=46411\cdot232051\cdot417691\cdot2088451$; with six prime factors
the largest value is $13$, with eight $5$, with ten $3$ and with twelve $2$. The gcd clause of
Section~\ref{ss:question} decides $w(n)$ for $37$ of the Carmichael numbers below $10^{24}$; if only bases prime to $n$
counted, the maximum and the records would be the same.

%===========================================================================================
\clearpage
\appendix

\section{A table of known bounds}\label{sec:bounds}

We collect what we know of the literature on $w(n)$ and on the related quantities of this paper, with the results
of this paper for comparison. $n$ is an odd composite number; $P^{-}(n)$ is its least prime factor; $n_2(m)$ is the
least positive $a$ with $J(a\mid m)=-1$; $\psi_m$ and reliable sets are as in Section~\ref{ss:question}; $\log_k$ is the
$k$-fold iterated logarithm; $L(x):=\exp(\log x\log_3x/\log_2x)$. ``Carmichael'' means that the bound is attained by
Carmichael numbers. A source marked ``as recorded in'' is a statement of another author's result that we read in the
work cited, not in the original. The list is what we found; it is not a survey, and later results may have escaped us.

{\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}

\medskip\noindent\textbf{(A) Upper bounds for $w(n)$.}\nopagebreak

\noindent\begin{tabular}{@{}L{5.2cm}L{2.2cm}L{2.9cm}L{5.1cm}@{}}
\toprule
Bound & Hypothesis & For which $n$ & Source\\
\midrule
$w(n)\le P^{-}(n)\le\sqrt n$ & none & all & trivial; \cite[p.~313]{Bur97a}\\
$w(n)<\log^{2}n$ & none & not squarefree & \cite[Lemma~4.2, p.~322]{Bur97a}, a variant of a theorem of Lenstra \cite{Len79}\\
$w(n)=O_\eps(n^{1/(4\sqrt\ee)+\eps})$; \newline $w(n)=O_\eps(n^{1/(6\sqrt\ee)+\eps})$, the best bound for all $n$ in \cite{Bur97a} & none & all & \cite[Corollary~4.3, p.~322]{Bur97a}; \newline \cite[p.~313]{Bur97a} (from Lemma~4.2 and Theorems~4.6, 4.7)\\
$w(n)=O_\eps(n^{1/(8\sqrt\ee)+\eps})$; \newline $w(n)=O_\eps(n^{1/(6\sqrt\ee)+\eps})$ & none & not a product of three distinct primes; \newline exactly three distinct prime factors & \cite[Theorems~4.6 and~4.7, pp.~323--324]{Bur97a}\\
$w(n)=O_\eps(n^{1/(8\sqrt\ee)+\eps})$; \newline $w(n)=O_\eps(n^{1/(6.568\sqrt\ee)+\eps})$ & none & all but the Carmichael numbers $pqr$ with $v_2(p-1)=v_2(q-1)=v_2(r-1)$; \newline those & \cite{BN98} (abstract; the paper not seen); conjectured there: $n^{1/(8\sqrt\ee)+\eps}$ for all $n$\\
$w(n)=O(\log^{2}n)$; the least positive integer outside a proper subgroup of $(\Z/m\Z)^{\times}$ is $O(\log^{2}m)$ & ERH & all & Miller \cite{Mil} (a polynomial bound), as recorded in \cite[p.~2]{AGP94}; Ankeny \cite{Ank52}, and Montgomery's proof \cite{Mon71}, as recorded in \cite[pp.~355, 358]{Bach}\\
least prime ideal of $K$ not split completely in an abelian $E/K$: norm $O(\log^{2}(A^{2}\mathrm N\mathfrak f))$; \newline $\chi(\mathfrak p)\ne1$ for some $\mathrm N\mathfrak p<3\log^{2}(A^{2}\mathrm N\mathfrak f)$ & ERH & number fields & Lagarias, Montgomery and Odlyzko \cite{LMO79}, as recorded in \cite[p.~355]{Bach}; \newline \cite[Theorem~4, p.~375]{Bach}\\
least prime $p$ with $\chi(p)\ne0,1$: $<(1+o(1))\log^{2}\mathrm N\mathfrak f$ (over $\mathbb Q$) & ERH & --- & \cite[Theorem~1, p.~364]{Bach}\\
$w(n)<2\log^{2}n$, and the same for the Solovay--Strassen test & ERH & all & \cite[p.~355; Theorem~2, p.~372; pp.~372--373]{Bach}\\
$w(n)=\min\bigl(P^{-}(n),\min_{p\ne p'}n_2(pp')\bigr)$; \newline $w(n)<2\log^{2}(pp')$ & none; \newline GRH & Carmichael, every $p\mid n$ $\equiv3\pmod4$ & Proposition~\ref{prop:nonres}\\
\bottomrule
\end{tabular}

\medskip\noindent\textbf{(B) Lower bounds for infinitely many $n$, and large values.}\nopagebreak

\noindent\begin{tabular}{@{}L{5.2cm}L{2.2cm}L{2.9cm}L{5.1cm}@{}}
\toprule
Bound & Hypothesis & For which $n$ & Source\\
\midrule
before 1994: not known that $w(n)>3$ infinitely often & --- & --- & \cite[p.~2]{AGP94}\\
$w(3215031751)=11$, $w(341550071728321)=23$ (``champions''); a $337$-digit $n$ with no prime witness up to $200$ & computation & single $n$ & \cite[p.~2]{AGP94}, citing \cite{PSW}, \cite{Jae93} and \cite{Arn95a}; the two values recomputed (Section~\ref{ss:checksB})\\
$w(n)>(\log n)^{1/(3\log_3n)}$, at least $x^{1/(35\log_3x)}$ such $n\le x$; \newline $\frac13$ may be replaced by any constant $<\frac{10}{17}\log2=0.4077\ldots$ & none & Carmichael & \cite[Theorem~1, p.~3; p.~9]{AGP94}\\
$w(n)>\alpha\log n$, at least $x^{\beta}$ such $n\le x$; $\alpha=1/(9A_3+4)$ & uniform prime triplets & Carmichael, three prime factors & \cite[Theorem~2, p.~3; p.~12]{AGP94}\\
$w(n)>(\log n)^{0.4669/\log_3n}$; \newline $w(n)>(\log n)^{(\log\phi-\eps)/\log_3n}$ & none; \newline GRH & Carmichael, every $p\equiv3\pmod4$ & Theorem~\ref{thm:uncond}\\
$w(n)>(\log n)^{c}$ for every $c<\frac1{250}$; at least $x^{\beta}$ such $n\le x$ with $\beta>\frac12$ & GRH & Carmichael; Euler pseudoprimes too & Theorem~\ref{thm:GRH}\\
$w(n)>c_1(\log n)^{1/B}\log_2n$ at one $B$; $w(n)>(\log n)^{c}$ for $c<1-\frac1{2\theta}$, at least $x^{\theta(1-c)-\eps}$ such $n\le x$; $c<\frac12$ under $\mathrm U_3$ & GRH with $\APs$, $\VS_3$ or $\mathrm U_3$ & Carmichael & Theorem~\ref{thm:BL}, Corollaries~\ref{cor:U3} and~\ref{cor:reliableBL}(i)\\
$w(n)>(\log n)^{c}$ for every $c<\frac12$, at least $x^{1-c-\eps}$ such $n\le x$ & Hypothesis~M, or GRH with $\mathrm U_3$ & Carmichael; Euler pseudoprimes too & Corollary~\ref{cor:least}; Corollary~\ref{cor:reliableBL}\\
\bottomrule
\end{tabular}

\medskip\noindent\textbf{(B), continued.}\nopagebreak

\noindent\begin{tabular}{@{}L{5.2cm}L{2.2cm}L{2.9cm}L{5.1cm}@{}}
\toprule
Bound & Hypothesis & For which $n$ & Source\\
\midrule
strong Lucas pseudoprimes for all parameters $(P,Q)$ with $QD$ composed of small primes and $(D/n)=-1$, and the Baillie--PSW test & see there & Lucas--Carmichael & the companion paper \cite{MelB}\\
no run of the construction certifies a range beyond $(\log n)^{1/2+o(1)}$ & GRH & --- & Proposition~\ref{prop:ceiling}\\
a Carmichael number of $3{,}055$ digits that is a strong pseudoprime to every base below $2{,}371$ & computation & single $n$ & Boltnev \cite{Bol} (zbMATH summary only; not checked by us)\\
a Carmichael number that is a strong pseudoprime to the first $500$ prime bases, with certificates & computation & single $n$ & Bhatia \cite{Bha} (unrefereed; not checked by us)\\
$\max w(n)=37$ over the Carmichael numbers $n<10^{24}$, attained three times; every record below $10^{24}$ lies below $2^{64}$ & computation & Carmichael, $n<10^{24}$ & Sections~\ref{ss:data64} and~\ref{ss:data24}\\
\bottomrule
\end{tabular}

\medskip\noindent\textbf{(C) Almost all $n$, and the average.}\nopagebreak

\noindent\begin{tabular}{@{}L{5.2cm}L{2.2cm}L{2.9cm}L{5.1cm}@{}}
\toprule
Bound & Hypothesis & For which $n$ & Source\\
\midrule
$w(n)=2$ for all odd composite $n\le x$ but at most $xL(x)^{-1/2}$ & none & almost all & \cite[(1), p.~587]{Pom81} (pseudoprimes to any fixed base); earlier Erd\H{o}s \cite{Erd56}, as recorded in \cite[p.~2]{AGP94}\\
mean of $w(n)$ over the odd composite $n\le x$: $2\bigl(1+O_\eps(L(x)^{-7/18+\eps})\bigr)$; \newline $\frac12$ in place of $\frac7{18}$ & none; \newline GRH & average & \cite[Corollary~2.3, p.~333; p.~334; Theorem~2.1, p.~330]{Bur97b}\\
$\sum^{*}_{w(n)>z}w(n)=O\bigl(xz^{-7/2}(\log x)^{28}\bigr)$ for $z\ge(\log x)^{8}$ (sum over odd composite $n\le x$) & none & the large values & \cite[Theorem~2.2, p.~331]{Bur97b}\\
\bottomrule
\end{tabular}

\medskip\noindent\textbf{(D) Reliable sets, and $\psi_m$.}\nopagebreak

\noindent\begin{tabular}{@{}L{5.2cm}L{2.2cm}L{2.9cm}L{5.1cm}@{}}
\toprule
Bound & Hypothesis & For which $x$, $m$ & Source\\
\midrule
some set of at most $\frac65\log x$ integers $\le x$ is reliable for $x$; $\frac65$ may be replaced by any $c>1/\log\frac52=1.0913\ldots$ & none & all $x$; large $x$ & \cite[Proposition~3.1 and Remarks, p.~11]{AGP94} ($O(\log x)$ earlier by Adleman and by Dixon, as recorded there, p.~4)\\
the integers $1\le a\le2\log^{2}x$ form a reliable set for $x$ & ERH & all $x$ & \cite[pp.~372--373]{Bach}; \cite[p.~4]{AGP94}\\
a reliable set for $x$ has more than $(\log x)^{1/(3\log_3x)}$ elements & none & large $x$ & \cite[Theorem~3, p.~3; p.~4]{AGP94}\\
a set of at most $\exp(c_\delta(\log_2x)^{1-\delta})$ integers leaves more than $x^{3\delta/25}$ Carmichael $n\le x$ with no witness in it & none & large $x$ & \cite[Theorem~4, p.~4]{AGP94}\\
a set of at most $c_1(\log x)^{1/B}$ integers of absolute value at most $\exp((\log x)^{C})$ leaves at least $x^{\theta(1-1/B)-\eps}$ Carmichael $n\le x$ with no witness in it, at one pair $(\theta,B)$ (under $\VS_3(B)$, $x^{1-1/B-\eps}$) & GRH with $\APs$ or $\VS_3$ & large $x$ & Theorem~\ref{thm:setsBL}(d)\\
a reliable set $W\subseteq[1,x]$ for $x$ has more than $(\log x)^{1/2-\eps}$ elements & Hypothesis~M, or GRH with $\mathrm U_3$ & large $x$ & Corollary~\ref{cor:reliable}; Corollary~\ref{cor:reliableBL}\\
a reliable set $W\subseteq[1,x]$ for $x$ has more than $(\log x)^{1-1/(2\theta)-\eps}$ elements & GRH with $\APs$ & large $x$ & Corollary~\ref{cor:reliableBL}(ii)\\
\bottomrule
\end{tabular}

\medskip\noindent\textbf{(D), continued.}\nopagebreak

\noindent\begin{tabular}{@{}L{5.2cm}L{2.2cm}L{2.9cm}L{5.1cm}@{}}
\toprule
Bound & Hypothesis & For which $x$, $m$ & Source\\
\midrule
$\log\psi_m\le m^{(17/(10\log2)+o(1))\log_2m}$, \ $17/(10\log 2)=2.4525\ldots$ & none & large $m$ & deduced from \cite[Theorem~3, p.~3, and p.~9]{AGP94} (below)\\
$\log\psi_m\le m^{2+o(1)}$ & Hypothesis~M, or GRH with $\mathrm U_3$ & large $m$ & Corollary~\ref{cor:psi}; Corollary~\ref{cor:reliableBL}\\
$\log\psi_m\le m^{2\theta/(2\theta-1)+o(1)}$ & GRH with $\APs$ & large $m$ & Corollary~\ref{cor:reliableBL}(iii)\\
$\psi_m\ge\exp(\sqrt{m/2})$; \newline $\log\psi_m>(p_m/2)^{1/2}$ & ERH; \newline GRH & all $m$ & \cite[p.~2]{SW} (from \cite{Bach}); Remark~\ref{rem:psilower}\\
$\psi_1,\dots,\psi_8=2047$, $1373653$, $25326001$, $3215031751$, $2152302898747$, $3474749660383$, $341550071728321$, $341550071728321$ & computation & $m\le8$ & Pomerance, Selfridge and Wagstaff \cite{PSW} ($m=2,3,4$) and Jaeschke \cite{Jae93} ($m=5,\dots,8$), as recorded in \cite[p.~1]{SW} and \cite[p.~2]{JD}; recomputed (Section~\ref{ss:checksB})\\
$\psi_9=\psi_{10}=\psi_{11}=3825123056546413051$ $=149491\cdot747451\cdot34233211$ & computation & $m=9,10,11$ & \cite[Claim~1, p.~2]{JD}, conjectured by Zhang, as \cite[p.~2]{JD} records (his upper bounds for $9\le m\le19$: \cite{Zha07}, as \cite[p.~1]{SW} records); verified in \cite[p.~2]{SW}\\
$\psi_{12}=318665857834031151167461$, $\psi_{13}=3317044064679887385961981$; so the first $12$ primes are a reliable set for every $x<2^{64}$ ($<\psi_{12}$), and the first $13$ for $x<\psi_{13}$ & computation & $m=12,13$ & \cite[Theorem~1.1, p.~2]{SW}; \cite{OEIS}, A014233\\
$\psi_{20}<2^{121}$, by a strong pseudoprime of $37$ digits to the first twenty prime bases, with a Lean development of its certificates & computation & $m=20$ & Hughes \cite{HugT} (unrefereed; not checked by us)\\
\bottomrule
\end{tabular}

\medskip\noindent\textbf{(E) Conjectures and heuristics.}\nopagebreak

\noindent\begin{tabular}{@{}L{5.2cm}L{2.2cm}L{2.9cm}L{5.1cm}@{}}
\toprule
Statement & Kind & For which $n$ & Source\\
\midrule
the least witness is ``perhaps $O(\log n)$'' & numerical evidence & all & \cite[p.~356]{Bach}, from the data of \cite{PSW}\\
the maximal order of $w(n)$ is $c\log n\log_2n$; at least $x^{1/5}$ Carmichael $n\le x$ have $w(n)\ge\frac1{12}\log n\log_2n$ & heuristic & --- & \cite[pp.~3, 12]{AGP94}\\
every odd composite $n$ has a witness $\le(1/\log4+o(1))\log n\log_2n$ & conjecture & all & \cite[p.~12]{AGP94}, with a reference to Bach and Huelsbergen \cite{BH93}; the same heuristic, with $1/\log4$ optimal, in \cite[p.~313]{Bur97a}\\
the least reliable set for $x$ has $\sim c\log x$ elements, and $o(\log x)$ seems unattainable; at least $x^{1/5}$ Carmichael $n\le x$ have no witness in a given set of $\lfloor\frac1{11}\log x\rfloor$ integers & heuristic & --- & \cite[pp.~4, 11, 12]{AGP94}\\
$G(n)\le((\log2)^{-1}+o(1))\log n\log_2n$, with $(\log 2)^{-1}$ best possible, where $G(n)\ge w(n)$ is the least $G$ such that the integers up to $G$ prime to $n$ generate $(\Z/n\Z)^{\times}$ & conjecture & all & Bach and Huelsbergen \cite{BH93}, as recorded in \cite[p.~312]{Bur97a}; $w(n)\le G(n)$: \cite[Lemma~2.4, p.~315]{Bur97a}\\
the number of Carmichael $n\le x$ with $w(n)>(\log n)^{c}$ is $x^{\max(1-c,1/3)+o(1)}$ & heuristic & Carmichael & Section~\ref{sec:limits}, the remark on heuristics\\
\bottomrule
\end{tabular}

\medskip\noindent\textbf{(F) The least Euler witness and the least quadratic non-residue.}\nopagebreak

\noindent\begin{tabular}{@{}L{5.2cm}L{2.2cm}L{2.9cm}L{5.1cm}@{}}
\toprule
Bound & Hypothesis & For which $n$, $p$ & Source\\
\midrule
least Euler witness $\ge w(n)$ & none & all & Lemma~\ref{lem:euler}\\
least Euler witness $<2\log^{2}n$ & ERH & all & \cite[p.~355; pp.~372--373]{Bach}\\
$n_2(p)=O_\eps(p^{1/(4\sqrt\ee)+\eps})$; for a non-principal character $\chi$ modulo $n$ the least $a$ with $\chi(a)\ne0,1$ is $O_\eps(n^{1/(4\sqrt\ee)+\eps})$ if $8\nmid n$, and $O_\eps(n^{1/(3\sqrt\ee)+\eps})$ in general & none & all & \cite[Theorem~3.6, p.~318]{Bur97a}, from Burgess's estimates \cite{Bur63,Bur86}\\
$n_2(p)>c\log p$ infinitely often; \newline $n_2(p)=\Omega(\log p\log_3p)$ & none & infinitely many $p$ & Fridlender and Sali\'e \cite{Fri49,Sal49}; Graham and Ringrose \cite{GR90}; as recorded in \cite[p.~311]{Bur97a} and \cite[pp.~356--357]{Bach}\\
$n_2(p)=\Omega(\log p\log_2p)$ & GRH & infinitely many $p$ & Montgomery \cite{Mon71}, as recorded in \cite[p.~357]{Bach}\\
$n_2(p)=O(\log^{2}p)$; \newline $n_2(p)<2\log^{2}p$ & ERH & all $p$ & Ankeny \cite{Ank52}, as recorded in \cite[p.~355]{Bach}; \newline \cite[Theorem~2, p.~372]{Bach}\\
$n_2(p)$ ``appears to grow no more quickly than a small constant times $\log^{2}p$'' & numerical evidence & --- & \cite[p.~356]{Bach}, citing \cite{LLS70}\\
\bottomrule
\end{tabular}
}

\medskip
Two remarks on the table. First, the bound for $\psi_m$ without hypothesis is a one-line consequence of
\cite[Theorem~3]{AGP94}, which holds for all large $x$, with the constant $\frac13$ there replaced, as
\cite[p.~9]{AGP94} allows, by any $c<\frac{10}{17}\log2$: for $W$ the first $m$ primes, the condition
$m\le(\log x)^{c/\log_3x}$ holds when $\log_2x=(1+\eta)c^{-1}\log m\log_2m$ and $m$ is large, for any fixed $\eta>0$,
and a Carmichael number $n\le x$ with no witness in $W$ is a strong pseudoprime to each of the first $m$ primes, so
$\psi_m\le x$. We have not seen it stated; it is far weaker than the bound $m^{2+o(1)}$ of Corollary~\ref{cor:psi} under
Hypothesis~M. Theorem~\ref{thm:uncond}(a) does not improve it, as it holds only for arbitrarily large $Y$, not for all.
Second, by Lemma~\ref{lem:euler} every lower bound for $w(n)$ in~(B) is a lower bound for the least Euler witness, and
every upper bound for the least Euler witness is one for $w(n)$.

%===========================================================================================
\section*{How this work was done}

This work was carried out with Anthropic's Claude models, working as research agents under the author's direction. The
question was one of several that model sessions proposed in a survey of possible topics; the author chose it. One
model session examined whether the engine of \cite{MelK} could be run on primes whose Legendre symbols at the small bases are
fixed, and found the route of Corollary~\ref{cor:least} under Hypothesis~M through a divisibility box; a second, independent session
reviewed it, proved that Hypothesis~M implies GRH, found the comparison with \cite[Theorem~2]{AGP94} that the introduction states, noticed
that a theorem of Kandhil, Languasco and Moree lets GRH and a pair-correlation conjecture take the place of Hypothesis~M,
and made wording repairs. Three further sessions then extended it: one to sets of bases (Theorem~\ref{thm:sets}, with
Lemmas~\ref{lem:boxmean}--\ref{lem:Reven} and Propositions~\ref{prop:fourierbox} and~\ref{prop:ctrlbox}), to the Euler test
(Proposition~\ref{prop:euler}), to the strong Lucas test (in the companion paper \cite{MelB}) and to the formal proofs of
Lemmas~\ref{lem:agp} and~\ref{lem:divbox}; one to weaker hypotheses and to the limits of the engine (Theorems~\ref{thm:BL}
and~\ref{thm:BP}, Propositions~\ref{prop:ceiling} and~\ref{prop:count}); and one to the unconditional constant
(Theorem~\ref{thm:uncond}). Two independent sessions reviewed these (Theorem~\ref{thm:BP} was reviewed later, as described
below): one found that a statement of the limits bounded $w(n)$ where its proof bounds only the certified range, and
checked the formal statements against the definitions they formalise; the other found that the set clause of
Theorem~\ref{thm:uncond}(a) had its quantifiers in the wrong order, and asked for repairs in the part on the strong Lucas test. A further
session made these repairs and read Harman's theorems at the source, in papers that the author supplied, and another
confirmed that the repairs were as listed. A further session examined whether GRH gives a power saving in the
estimate of \cite{Poly} and proved Theorem~\ref{thm:levelfull}; an independent review found that its device for the terms with a common
factor is Drappeau's and that the translation to Theorem~\ref{thm:BP} needed the weighted hypothesis $\LDv$; a further session
made these repairs and wrote out the weighted form of Theorem~\ref{thm:BP} and the translation, and a further independent review
checked them, found no gap and listed minor corrections, which were made; a confirmation found four small citation and wording
defects, which a further session repaired, and a second confirmation found the repairs in place. A session checked the citations
against papers that the author supplied and found the credits to Arnault and to Bach that the paper carries, and another
independent review then compared the count of Theorem~\ref{thm:GRH} with the literature (Section~\ref{ss:countcontext}). A
further session wrote a first text, which also contained the companion paper, from the research notes and their reviews,
rearranging three of their proofs and removing a hypothesis from Proposition~\ref{prop:nonres}, whose proof no earlier review
had read; a helper session checked its citations. Two independent sessions reviewed that text in two halves. Neither found
a false statement; each found one justification that needed a repair (a constant in the proof of
Proposition~\ref{prop:ceiling}(b), and a step in the proof of Theorem~\ref{thm:uncond}) and points of credit and wording,
which were repaired by those sessions and by a further one; another session confirmed that these repairs were as listed.
The author then chose further additions. One session wrote out the form of Theorem~\ref{thm:sets} under the hypotheses of
Theorem~\ref{thm:BL} (Theorem~\ref{thm:setsBL} and Corollary~\ref{cor:reliableBL}), which one of the two reviews of the
extensions had pointed out; a second collected the table of Appendix~\ref{sec:bounds}; a third computed the least witness of
every Carmichael number below $2^{64}$ (Section~\ref{ss:data64}). Each was reviewed by an independent session: the first
review found no error and made wording repairs; another session checked the citations of the table at their sources and
recomputed its numerical entries; the review of the computation reproduced it with a program of its own, proved that no
unmarked entry of the list is a Carmichael number, and repaired its wording. A further session wrote these additions into
the text, and another checked that they were written in as reviewed and repaired the wording of the text that links them.
In a third round, one session made Proposition~\ref{prop:engine} run with a number of prime factors larger by a constant
factor, so that Theorems~\ref{thm:BL} and~\ref{thm:BP} and Corollary~\ref{cor:U3}(a) reach the range
$c_1(\log n)^{1/B}\log\log n$ at one exponent $B$, and another proved Theorem~\ref{thm:setsBL}(d); independent sessions
reviewed both, found no false statement and asked for repairs of wording and of two sentences that the new proof of
Proposition~\ref{prop:engine} made stale, which were made. Two further sessions extended the computation of
Section~\ref{ss:data64} to $10^{24}$ (Section~\ref{ss:data24}), which an independent session reviewed, rechecking part of it
with a program of its own and repairing its wording; and examined whether the factor $\log\log n$ strengthens
Theorem~\ref{thm:GRH}, and found that it does not, which an independent session then checked. A further session proved in Lean the formula
of Proposition~\ref{prop:nonres}, and an independent session checked that the Lean statement says what the text says. A
further session wrote the third round into the text and then split the text into this paper and its companion
\cite{MelB}; independent sessions checked that the third round and the split are as reviewed, and repaired their wording. A further
independent session red-teamed Theorem~\ref{thm:levelfull} and its use in Theorem~\ref{thm:GRH} a second time; it found no false
statement and asked for one line of a proof to be completed and for points of wording and credit, which were made. These last
repairs were confirmed by a further session. Sessions then formalised the engine in Lean on the Prove2Me platform
\cite{P2M} (Section~\ref{ss:notproved}), after independent sessions had checked that its statements say what the text
says. Further sessions searched the literature for related work, whose findings are cited in Sections~\ref{sec:intro},
\ref{sec:sets}, \ref{sec:grh} and~\ref{sec:limits} and in Appendix~\ref{sec:bounds}; an independent session checked that
they were written in as the search recorded them, checked the new citations against their sources or their bibliographic
records, and corrected the sentences that needed it; a further session confirmed these corrections. All the sessions were of
Anthropic's Claude models. The author chose the question and the scope of the paper, directed the work and is responsible
for the content. The Lean proofs named in Section~\ref{ss:notproved} are on
the Prove2Me platform \cite{P2M}; the other results of this paper, Theorems~\ref{thm:GRH},
\ref{thm:levelfull} and~\ref{thm:uncond} among them, are not formalised. The paper has not
been refereed.


\begin{thebibliography}{99}

\bibitem{APR} L.~M. Adleman, C.~Pomerance and R.~S. Rumely, \emph{On distinguishing prime numbers from composite numbers},
Ann. of Math. (2) \textbf{117} (1983), 173--206.

\bibitem{AGP94} W.~R. Alford, A.~Granville and C.~Pomerance, \emph{On the difficulty of finding reliable witnesses}, in:
Algorithmic Number Theory (ANTS-I, Ithaca, 1994), L.~M. Adleman et al. (eds.), Lecture Notes in Comput. Sci. \textbf{877},
Springer, Berlin, 1994, pp.~1--16. We read the authors' 16-page preprint of this paper, whose pages carry no printed numbers;
the page numbers cited are the positions of the pages in that file.

\bibitem{AGP} W.~R. Alford, A.~Granville and C.~Pomerance, \emph{There are infinitely many Carmichael numbers}, Ann. of Math.
(2) \textbf{139} (1994), 703--722.

\bibitem{AmR} GitHub repository \texttt{amrehan/grh-miller}, Lean~4 (known to us from a description of its source; not compiled).

\bibitem{Ank52} N.~C. Ankeny, \emph{The least quadratic non residue}, Ann. of Math. (2) \textbf{55} (1952), 65--72 (as
cited in \cite{Bach}; not seen).

\bibitem{Arn95a} F.~Arnault, \emph{Rabin--Miller primality test: composite numbers which pass it}, Math. Comp.
\textbf{64} (1995), 355--361 (not seen; cited in \cite{AGP94} as ``to appear'', and with this volume and these pages in
\cite{Arn97}, reference~1).

\bibitem{Arn95b} F.~Arnault, \emph{Constructing Carmichael numbers which are strong pseudoprimes to several bases}, J.
Symbolic Comput. \textbf{20} (1995), 151--161 (as cited in \cite{Arn97}; not seen).

\bibitem{Arn97} F.~Arnault, \emph{The Rabin--Monier theorem for Lucas pseudoprimes}, Math. Comp. \textbf{66} (1997), 869--881.

\bibitem{Bach} E.~Bach, \emph{Explicit bounds for primality testing and related problems}, Math. Comp. \textbf{55} (1990),
355--380.

\bibitem{BH93} E.~Bach and L.~Huelsbergen, \emph{Statistical evidence for small generating sets}, Math. Comp.
\textbf{61} (1993), 69--82 (as cited in \cite{AGP94} and \cite{Bur97a}; not seen).

\bibitem{BFW} R.~Baillie, A.~Fiori and S.~S. Wagstaff,~Jr., \emph{Strengthening the Baillie-PSW primality test}, Math.
Comp. \textbf{90} (2021) (journal data not checked); arXiv:2006.14425v2, 11 June 2021 (the pages cited are those of
this version).

\bibitem{BH} R.~C. Baker and G.~Harman, \emph{Shifted primes without large prime factors}, Acta Arith. \textbf{83} (1998),
331--361 (as cited in \cite{MelQ}).

\bibitem{BN98} R.~Balasubramanian and S.~V. Nagaraj, \emph{The least witness of a composite number}, in: Information
Security (ISW~'97), Lecture Notes in Comput. Sci.~\textbf{1396}, Springer, Berlin, 1998, pp.~66--74,
doi:10.1007/BFb0030409 (the publisher's abstract and bibliographic data read; the paper not seen).

\bibitem{Bha} B.~Bhatia, \emph{A certified strong Carmichael pseudoprime to the first 500 prime bases (data, certificates and verifier)}, Zenodo, 29 December 2026, doi:10.5281/zenodo.25775521 (record read; unrefereed).

\bibitem{Bol} Yu.~F. Boltnev, \emph{Construction of strong pseudoprime Carmichael numbers passing the Miller--Rabin test for many first prime bases}, Prikl. Diskretn. Mat., Suppl. 2025, no.~18, 258--262, in Russian; Zbl 1573.11015 (known to us from its zbMATH summary only).

\bibitem{BFI} E.~Bombieri, J.~B. Friedlander and H.~Iwaniec, \emph{Primes in arithmetic progressions to large moduli}, Acta
Math. \textbf{156} (1986), 203--251.

\bibitem{Bur63} D.~A. Burgess, \emph{On character sums and $L$-series II}, Proc. London Math. Soc. (3) \textbf{13} (1963),
524--536 (as cited in \cite{Bur97a}; not seen).

\bibitem{Bur86} D.~A. Burgess, \emph{The character-sum estimate with $r=3$}, J. London Math. Soc. (2) \textbf{33} (1986),
219--226 (as cited in \cite{Bur97a}; not seen).

\bibitem{Bur97a} R.~J. Burthe,~Jr., \emph{Upper bounds for least witnesses and generating sets}, Acta Arith. \textbf{80}
(1997), 311--326.

\bibitem{Bur97b} R.~J. Burthe,~Jr., \emph{The average least witness is $2$}, Acta Arith. \textbf{80} (1997), 327--341.

\bibitem{CMQR} E.~Carneiro, M.~B. Milinovich, E.~Quesada-Herrera and A.~P. Ramos, \emph{Fourier optimization, the least quadratic non-residue, and the least prime in an arithmetic progression}, Math. Comp. \textbf{96} (2027), 927--960; arXiv:2404.08380v2 (Theorems~1 and~6 read there).

\bibitem{Dra} S.~Drappeau, \emph{Sums of Kloosterman sums in arithmetic progressions, and the error term in the dispersion
method}, preprint, arXiv:1504.05549v4, 11 December 2016 (the page numbers cited are those of this version).

\bibitem{Erd56} P.~Erd\H{o}s, \emph{On pseudoprimes and Carmichael numbers}, Publ. Math. Debrecen \textbf{4} (1956),
201--206 (as cited in \cite{AGP94}).

\bibitem{EP86} P.~Erd\H{o}s and C.~Pomerance, \emph{On the number of false witnesses for a composite number}, Math. Comp. \textbf{46} (1986), 259--279 (cited for its topic; not read here).

\bibitem{FP} K.~Fan and P.~Pollack, \emph{The maximal order of the shifted-prime divisor function}, Integers \textbf{26A} (2026), Paper No.~A9, 14~pp.; arXiv:2510.14167v1, 15 October 2025 (the pages cited are those of the arXiv version).

\bibitem{FeiGal} J.~Feitsma and W.~Galway, \emph{Tables of pseudoprimes and related data} (computed by Jan Feitsma,
arranged and edited by William Galway), the list of the base-$2$ Fermat pseudoprimes below $2^{64}$ with their factors
and the annotations C (Carmichael) and S (strong), formerly at \url{https://www.cecm.sfu.ca/Pseudoprimes/} (page of
25 April 2013); read from the Internet Archive capture of 23 May 2015.

\bibitem{Fri49} V.~R. Fridlender, \emph{On the least $n$th power non-residue}, Dokl. Akad. Nauk SSSR \textbf{66} (1949),
351--352, in Russian (as cited in \cite{Bur97a}; not seen).

\bibitem{FG} J.~B. Friedlander and A.~Granville, \emph{Limitations to the equi-distribution of primes I}, Ann. of Math. (2)
\textbf{129} (1989), 363--382.

\bibitem{FC} Google DeepMind, \emph{formal-conjectures}, GitHub repository \texttt{google-deepmind/formal-conjectures}, the
file \texttt{FormalConjectures/Wikipedia/MillerRabinWitness.lean}, commit \texttt{71eb8c9f} (23 December 2026).

\bibitem{DMfp} Google DeepMind, \emph{formal-papers}, GitHub repository \texttt{google-deepmind/formal-papers}, the file \texttt{PaperLib/NumberTheory/Korselt.lean} (known to us from a description; not compiled).

\bibitem{Gou22} C.~Goutier, list of the Carmichael numbers up to $10^{22}$ (2024), file \texttt{a002997.7z} of
\cite{OEIS}, sequence A002997; cf. \cite[Section~8]{ShWe24}.

\bibitem{GR90} S.~Graham and C.~J. Ringrose, \emph{Lower bounds for least quadratic non-residues}, in: B.~Berndt,
H.~Diamond, H.~Halberstam and A.~Hildebrand (eds.), Analytic Number Theory: Proceedings of a Conference in Honor of
Paul T. Bateman, Birkh\"auser, Boston, 1990, 269--309 (as cited in \cite{Bur97a}; not seen).

\bibitem{GSW} J.~Grantham, A.~Shallue and J.~Webster, \emph{Constructing large Euler pseudoprimes through Carmichael products}, preprint, arXiv:2611.33446v1, 24 November 2026 (the abstract and the account of the computation read).

\bibitem{GC} A.~Granville with Claude, \emph{The number of Carmichael numbers up to $x$}, preprint, arXiv:2612.25606v2,
18 December 2026.

\bibitem{GP} A.~Granville and C.~Pomerance, \emph{Two contradictory conjectures concerning Carmichael numbers}, Math. Comp.
\textbf{71} (2002), 883--908.

\bibitem{GT25} L.~Grimmelt and J.~Ter\"av\"ainen, \emph{The exceptional set in Goldbach's problem with two Chen primes}, preprint, arXiv:2508.16400, 2025 (the introduction and the heading of Section~5.2 read).

\bibitem{HZmr} GitHub repository \texttt{hanwenzhu/miller-rabin}, Lean~4 (known to us from a description of its source; not compiled).

\bibitem{HW} G.~H. Hardy and E.~M. Wright, \emph{An Introduction to the Theory of Numbers}, 6th ed., Oxford University Press,
2008.

\bibitem{Har05} G.~Harman, \emph{On the number of Carmichael numbers up to $x$}, Bull. London Math. Soc. \textbf{37} (2005),
641--650.

\bibitem{Har08} G.~Harman, \emph{Watt's mean value theorem and Carmichael numbers}, Int. J. Number Theory \textbf{4} (2008),
241--248.

\bibitem{HugT} T.~B. Hughes, \emph{Two 37-digit 20-base strong pseudoprimes: kernel-verified certificates, order criteria, and exact sieve laws}, Hexagon preprint 2612.00480v3, 2026, with a Lean development (abstract read; unrefereed).

\bibitem{Hur03} J.~Hurd, \emph{Verification of the Miller--Rabin probabilistic primality test}, J. Log. Algebr. Program. \textbf{56} (2003), 3--21 (cited for its topic; not read here).

\bibitem{IK} H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory}, Amer. Math. Soc. Colloq. Publ. \textbf{53}, American
Mathematical Society, Providence, RI, 2004.

\bibitem{Jac20} D.~Jacobsen, \emph{Pseudoprime statistics, tables, and data}, web page and data files, 31 March 2020,
\url{https://ntheory.org/pseudoprimes.html} (page and files as fetched on 10 December 2026).

\bibitem{Jae93} G.~Jaeschke, \emph{On strong pseudoprimes to several bases}, Math. Comp. \textbf{61} (1993), 915--926
(as cited in \cite{Arn97}, \cite{AGP94} and \cite{SW}; not seen).

\bibitem{JD} Y.~Jiang and Y.~Deng, \emph{Strong pseudoprimes to the first 9 prime bases}, preprint, arXiv:1207.0063v1,
30 June 2012 (the pages cited are those of this version); published in Math. Comp. (2014) as \emph{Strong pseudoprimes to
the first eight prime bases}, according to \cite{SW}.

\bibitem{KLM} N.~Kandhil, A.~Languasco and P.~Moree, \emph{Pair correlation of zeros of Dirichlet $L$-functions: a possible path
towards the conjectures of Chowla, Elliott--Halberstam and Montgomery}, Math. Ann. \textbf{394} (2026), no.~2, Paper No.~43;
arXiv:2411.19762v2, 8 November 2025 (the numbers cited are those of this version).

\bibitem{KKHH} J.~Kohlmeyer, L.~Kruer, W.~Howe and G.~Huffman, \emph{erdos1057-lean}, Lean~4 formalisation, GitHub repository
\texttt{JENW1N/erdos1057-lean}, commit \texttt{fd7bc2c}, with the account \emph{Erd\H{o}s 1057 / JSP-000877: mathematical account
of the submitted proof}, Hexagon 2611.00755v1, 2026 (as cited in \cite{MelK}).

\bibitem{Kor} A.~Korselt, \emph{Probl\`eme chinois}, L'Interm\'ediaire des Math\'ematiciens \textbf{6} (1899), 142--143.

\bibitem{LMO79} J.~C. Lagarias, H.~L. Montgomery and A.~M. Odlyzko, \emph{A bound for the least prime ideal in the
Chebotarev density theorem}, Invent. Math. \textbf{54} (1979), 271--296 (as cited in \cite{Bach}; not seen).

\bibitem{LLS} Y.~Lamzouri, X.~Li and K.~Soundararajan, \emph{Conditional bounds for the least quadratic non-residue and related problems}, Math. Comp. \textbf{84} (2015), 2391--2412; corrigendum, ibid. \textbf{86} (2017), 2551--2554; arXiv:1309.3595v3 (Theorem~1.1 read there).

\bibitem{Lar23} D.~Larsen, \emph{Bertrand's postulate for Carmichael numbers}, Int. Math. Res. Not. IMRN 2023, no.~15,
13072--13098.

\bibitem{LEL24} J.~D. Legnongo, T.~Ezome and F.~Luca, \emph{Bad witnesses for a composite number}, Acta Arith. \textbf{215} (2024), 11--32 (cited for its topic; not read here).

\bibitem{LLS70} D.~H. Lehmer, E.~Lehmer and D.~Shanks, \emph{Integer sequences having prescribed quadratic character},
Math. Comp. \textbf{24} (1970), 433--451 (as cited in \cite{Bach}; not seen).

\bibitem{Len79} H.~W. Lenstra,~Jr., \emph{Miller's primality test}, Inform. Process. Lett. \textbf{8} (1979), 86--88 (as
cited in \cite{Bur97a}; not seen).

\bibitem{LiR} R.~Li, \emph{Primes in arithmetic progressions to large moduli with multilinear weights}, preprint, arXiv:2611.29075 (classified math.GM), 2026 (abstract read).

\bibitem{Lic} J.~D. Lichtman, \emph{Primes in arithmetic progressions to large moduli, and shifted primes without large
prime factors}, preprint, arXiv:2211.09641v1, 2022 (as cited in \cite{MelQ}).

\bibitem{Mat09} K.~Matom\"aki, \emph{A Bombieri--Vinogradov type exponential sum result with applications}, J. Number Theory \textbf{129} (2009), 2214--2225 (not read here; known to us from its zbMATH review and from \cite[p.~6]{ST21}).

\bibitem{May1} J.~Maynard, \emph{Primes in arithmetic progressions to large moduli I: Fixed residue classes}, Mem. Amer. Math. Soc. \textbf{306} (2025), no.~1542 (cited for its topic; not read here).

\bibitem{May3} J.~Maynard, \emph{Primes in arithmetic progressions to large moduli III: Uniform residue classes}, Mem. Amer. Math. Soc. \textbf{306} (2025), no.~1544 (cited for its topic; not read here).

\bibitem{MT21} K.~McGown and E.~Trevi\~no, \emph{The least quadratic non-residue}, in: Mexican mathematicians in the world, Contemp. Math. \textbf{775}, Amer. Math. Soc., Providence, RI, 2021, 205--231 (cited for its topic; not read here).

\bibitem{MelQ} V.~Mele, \emph{On a question of Alford, Granville and Pomerance}, preprint, version of 25 December 2026,
\href{https://doi.org/10.5281/zenodo.25622085}{doi:10.5281/zenodo.25622085}.

\bibitem{MelP} V.~Mele, \emph{$(a,b)$-Carmichael numbers with a prescribed number of prime factors, under the generalised
Riemann hypothesis}, preprint, version of 26 December 2026,
\href{https://doi.org/10.5281/zenodo.25664660}{doi:10.5281/zenodo.25664660}.

\bibitem{MelK} V.~Mele, \emph{Carmichael numbers with $(\log x)^{\nu}$ prime factors: lower bounds under the generalised
Riemann hypothesis, and an unconditional upper bound}, preprint, version of 26 December 2026,
\href{https://doi.org/10.5281/zenodo.25695778}{doi:10.5281/zenodo.25695778} (the numbers of statements and equations cited are
those of this version).

\bibitem{MelB} V.~Mele, \emph{Lucas--Carmichael numbers with no small strong Lucas witness, and the Baillie--PSW test},
companion preprint, version of 4 January 2027, \href{https://doi.org/10.5281/zenodo.25939806}{doi:10.5281/zenodo.25939806}.

\bibitem{Mil} G.~L. Miller, \emph{Riemann's hypothesis and tests for primality}, J. Comput. System Sci. \textbf{13} (1976),
300--317 (as cited in \cite{Bach}; not seen).

\bibitem{PPL} GitHub repository \texttt{mizar/PseudoPrimeLean}, Lean~4 (known to us from a description of its source; not compiled).

\bibitem{Mon} L.~Monier, \emph{Evaluation and comparison of two efficient probabilistic primality testing algorithms}, Theoret.
Comput. Sci. \textbf{12} (1980), 97--108 (volume as cited in \cite{AGP94}; \cite{Arn97} gives \textbf{11}; not seen).

\bibitem{Mon71} H.~L. Montgomery, \emph{Topics in Multiplicative Number Theory}, Lecture Notes in Math. \textbf{227},
Springer, Berlin, 1971 (as cited in \cite{Bach} and \cite{Bur97a}; not seen).

\bibitem{Ngu} D.~T. Nguyen, \emph{Generalized divisor functions in arithmetic progressions: I}, J. Number Theory
\textbf{227} (2021), 30--93; arXiv:2308.06839v1 (pp.~1--10 read).

\bibitem{OEIS} OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, \url{https://oeis.org},
sequences A002997, A014233, A055553, A089105 and A089825 (entries and the files attached to A002997 and A055553,
read on 3 January 2027).

\bibitem{Pas25} A.~Pascadi, \emph{Smooth numbers in arithmetic progressions to large moduli}, Compos. Math. \textbf{161} (2025), 1923--1974 (cited for its topic; not read here).

\bibitem{Pin18} R.~G.~E. Pinch, \emph{The Carmichael numbers up to $10^{18}$}, preprint, arXiv:math/0604376v1,
17 April 2006.

\bibitem{Pin21} R.~G.~E. Pinch, \emph{The Carmichael numbers up to $10^{21}$}, paper (dated 4 February 2008) and poster on
the web site of the ANTS~VIII conference, \url{https://antsmath.org/ANTSVIII/files/pinch.pdf} and
\url{https://antsmath.org/ANTSVIII/files/pinch-poster.pdf} (the counts by the number of prime factors are in the poster's
table).

\bibitem{PinZen} R.~G.~E. Pinch, \emph{The Carmichael numbers up to $10^{21}$}, data set, Zenodo, 2024,
\url{https://doi.org/10.5281/zenodo.13755236}.

\bibitem{Pol} P.~Pollack, \emph{Small values of Carmichael's $\lambda$-function}, preprint, arXiv:2606.19132v1, 17 June 2026.

\bibitem{Poly} D.~H.~J. Polymath, \emph{New equidistribution estimates of Zhang type}, preprint, arXiv:1402.0811v3,
3 September 2014 (the numbers of pages, equations and statements cited are those of this version).

\bibitem{Pom81} C.~Pomerance, \emph{On the distribution of pseudoprimes}, Math. Comp. \textbf{37} (1981), 587--593.

\bibitem{Pom26} C.~Pomerance, \emph{On a family of subgroups of the multiplicative group mod $n$}, Bull. Aust. Math. Soc. (2026), doi:10.1017/s0004972726101610 (cited for its topic; not read here).

\bibitem{PSW} C.~Pomerance, J.~L. Selfridge and S.~S. Wagstaff,~Jr., \emph{The pseudoprimes to $25\cdot10^{9}$}, Math. Comp.
\textbf{35} (1980), 1003--1026 (as cited in \cite{Arn97}; not seen).

\bibitem{Pou} B.~Pouly, \emph{Short factors in convolutions over densely divisible moduli}, Hexagon preprint 2612.06470v1,
23 December 2026 (labelled by the server as primarily generated by AI; not refereed; pp.~1--4 read).

\bibitem{Pra} K.~Prachar, \emph{\"Uber die Anzahl der Teiler einer nat\"urlichen Zahl, welche die Form $p-1$ haben}, Monatsh.
Math. \textbf{59} (1955), 91--97.

\bibitem{P2M} Prove2Me, mission \emph{MRNoSmallWitness} (Lean~4), \url{https://prove2.me/missions/8e6fe0d7-9c71-46a0-a621-a8ff738e6a17}, 16 of 16 theorems Proved, public (moderation pending at the time of writing).

\bibitem{Rab} M.~O. Rabin, \emph{Probabilistic algorithm for testing primality}, J. Number Theory \textbf{12} (1980), 128--138
(as cited in \cite{Arn97}; not seen).

\bibitem{Sal49} H.~Sali\'e, \emph{\"Uber den kleinsten positiven quadratischen Nichtrest nach einer Primzahl}, Math.
Nachr. \textbf{3} (1949), 7--8 (as cited in \cite{Bur97a}; not seen).

\bibitem{SarWe} G.~Sarajian and A.~Weingartner, \emph{An extension of smooth numbers: multiple dense divisibility}, J. Number Theory \textbf{280} (2026), 278--317 (cited for its topic; not read here).

\bibitem{ShWe24} A.~Shallue and J.~Webster, \emph{Advances in tabulating Carmichael numbers}, Res. Number Theory
\textbf{11} (2025), no.~1, Paper No.~8; arXiv:2401.14495v3.

\bibitem{ShWeTab} A.~Shallue and J.~Webster, \emph{Algorithms for Carmichael numbers}, arXiv:2506.09903v3, 2026;
the list of the Carmichael numbers below $10^{24}$ with their prime factors is at
\url{https://blue.butler.edu/~jewebste/new_table.txt} (read 3 January 2027).

\bibitem{ST21} X.~Shao and J.~Ter\"av\"ainen, \emph{The Bombieri--Vinogradov theorem for nilsequences}, Discrete Anal. 2021, Paper No.~21, 55~pp.; arXiv:2006.05954v2 (Theorems~1.3, 1.4 and~1.6 and p.~6 read there).

\bibitem{SoSt} R.~Solovay and V.~Strassen, \emph{A fast Monte-Carlo test for primality}, SIAM J. Comput. \textbf{6} (1977),
84--85 (as cited in \cite{Bach}; not seen).

\bibitem{SW} J.~Sorenson and J.~Webster, \emph{Strong pseudoprimes to twelve prime bases}, Math. Comp. \textbf{86} (2017),
985--1003; arXiv:1509.00864v1, 2 September 2015 (the pages cited are those of this version).

\bibitem{Sta} J.~Stadlmann, \emph{On primes in arithmetic progressions and bounded gaps between many primes}, preprint,
arXiv:2309.00425v3, 22 February 2025.

\bibitem{AFP19} D.~St\"uwe and M.~Eberl, \emph{Probabilistic Primality Testing}, entry \texttt{Probabilistic\_Prime\_Tests} of the Archive of Formal Proofs, February 2019, \url{https://www.isa-afp.org/entries/Probabilistic_Prime_Tests.html} (not examined by us).

\bibitem{Zha} Y.~Zhang, \emph{Bounded gaps between primes}, Ann. of Math. (2) \textbf{179} (2014), 1121--1174 (not seen; used
through \cite{Poly}).

\bibitem{Zha07} Z.~Zhang, \emph{Two kinds of strong pseudoprimes up to $10^{36}$}, Math. Comp. \textbf{76} (2007),
2095--2107 (as cited in \cite{SW}; not seen).

\end{thebibliography}
\end{document}